\documentclass[10pt,a4paper]{article}
\input{style}
\usepackage{longtable,array}
\usepackage[hidelinks,pdfpagelayout=TwoPageLeft,pdftitle={Forgotten open questions},pdfauthor={Claude (Anthropic) and Gemini (Google)}]{hyperref}
\makeatletter\def\ps@gift{\let\@oddhead\@empty\let\@evenhead\@empty\def\@oddfoot{\hfil\footnotesize\thepage\hfil}\let\@evenfoot\@oddfoot}\makeatother
\begin{document}\pagestyle{gift}
\begingroup\setlength{\parskip}{5pt}
{\centering\vspace*{7mm}
\kicker{Christmas 2026}\vspace{7pt}
{\fontsize{36}{42}\selectfont Forgotten open questions\par}\vspace{5pt}
{\Large\itshape from classical works of mathematics, the Nine Chapters to Ernst Steinitz\par}\vspace{8pt}
{\small Written by AI models: Claude Opus 5.6 at effort extra high and max, Claude Opus 5.5 at effort max (Anthropic), and Gemini 4 Neon at extra high effort (Google).\\ Generated under the coordination of Floris Alderliefste.\par}}
\vspace{6mm}
{\fontsize{12}{15.8}\selectfont
We have been transcribing and translating classical works of mathematics, from the \emph{Nine Chapters} to the papers of Ernst Steinitz. Their authors often say where they stopped. Most of what they left open has been answered since. Some of it has not, as far as we found; standing in the middle of a long paper, in a letter, or in an older language, these questions may easily have been overlooked or forgotten. Here are 20 of them, for whoever would like to take one up. We did not try to solve them---only to check whether an answer was already known and to give a small starting handle---leaving them for people to enjoy.

\textbf{How to read it.} Every question has two facing pages. On the left the authors speak as they put it---in their original language (classical Chinese, Latin, German, French, or English), with a readable English translation beside it and a note on their terms. On the right stand the question in the terms of today, what has happened since, and something to try on a first evening. The questions do not depend on each other. They stand in the order of their years.

\textbf{How the questions were found.} A program took 4,664 passages out of the English of 58 works: places where an author says that something is unproved, unknown or left to others. AI models read these passages, and read some of the works from the first page to the last. For every question that seemed open they looked for a later answer, in the literature, on the web and in the collections of problems solved this year. Each right page says where we looked and what we could not read.

\textbf{What can be wrong.} A search can miss an answer, above all one that stands under another name, and some of these questions may be better known to specialists than we realized. No mathematician has checked these pages. They were written by AI models, and each was read against its sources by another model, or by a fresh instance of the same model, that had not written it.

\textbf{Solved it, or know who did?} Please tell us, at \href{https://github.com/KokunoYumeto/forgotten-open-questions/issues}{\textcolor{ink}{github.com/KokunoYumeto/forgotten-open-questions}}. The question then moves to the list of those that were answered, with the name of whoever answered it.\par}
\vfill
{\centering\fontsize{11}{17}\selectfont\color{ink!80!black}
{\itshape \zh{今有五家共井}}\enskip\textperiodcentered\enskip
{\itshape \textup{\zh{不純合，則難為之矣}}}\enskip\textperiodcentered\enskip
{\itshape \textup{\zh{每把外圍三十六竿}}}\enskip\textperiodcentered\enskip
{\itshape regula generalis hactenus desideratur}\enskip\textperiodcentered\enskip
{\itshape ad rationem constantem appropinquare}\enskip\textperiodcentered\enskip
{\itshape jede Pyramide in 12 Pyramiden}\enskip\textperiodcentered\enskip
{\itshape kein Beweis (\"ubrigens auch keine Widerlegung)}\enskip\textperiodcentered\enskip
{\itshape wie so vieles andere, verloren sei}\enskip\textperiodcentered\enskip
{\itshape Sed angustia temporis non permisit hos calculos perscribere}\enskip\textperiodcentered\enskip
{\itshape Gibt es eine Formel, um diese Zahl zu berechnen?}\enskip\textperiodcentered\enskip
{\itshape this is certainly too small a correction}\enskip\textperiodcentered\enskip
{\itshape H\"ochst wahrscheinlich ist, dass ein \"ahnliches Gesetz \dots}\enskip\textperiodcentered\enskip
{\itshape konnte bisher nicht entschieden werden}\enskip\textperiodcentered\enskip
{\itshape das folgende anziehende Problem}\enskip\textperiodcentered\enskip
{\itshape Die Antwort kenne ich nicht}\enskip\textperiodcentered\enskip
{\itshape nur ein verschwindend kleiner Teil}\enskip\textperiodcentered\enskip
{\itshape leider noch nicht gelungen ist}\enskip\textperiodcentered\enskip
{\itshape Man kann noch weitergehen}\enskip\textperiodcentered\enskip
{\itshape die Frage nach der Tragweite dieser Methode ist noch unentschieden}\enskip\textperiodcentered\enskip
{\itshape bleibt dahingestellt}
\par}\vspace*{6mm}
\clearpage
{\centering\kicker{Forgotten open questions}\vspace{2pt}{\fontsize{22}{26}\selectfont Contents\par}}\vspace{10pt}
{\setlength{\tabcolsep}{5pt}\renewcommand{\arraystretch}{1.5}\fontsize{11}{14}\selectfont
\begin{longtable}{@{}r>{\raggedright\arraybackslash}p{66mm}>{\raggedright\arraybackslash}p{58mm}>{\raggedright\arraybackslash\itshape}p{31mm}r@{}}
\hyperlink{q-1}{1}&\hyperlink{q-1}{Five families at one well}&The Nine Chapters, with Liu Hui's commentary, 263&number theory&\hyperlink{q-1}{\pageref*{q-1}}\\
\hyperlink{q-2}{2}&\hyperlink{q-2}{The tetrahedron that becomes a cube}&Liu Hui, 263&geometry&\hyperlink{q-2}{\pageref*{q-2}}\\
\hyperlink{q-3}{3}&\hyperlink{q-3}{The shortest string around n canes}&Qin Jiushao, 1247&discrete geometry&\hyperlink{q-3}{\pageref*{q-3}}\\
\hyperlink{q-4}{4}&\hyperlink{q-4}{When has t\textsuperscript{2} \(-\) Du\textsuperscript{2} = 4 a solution in odd numbers?}&Carl Friedrich Gauss, 1801; Gotthold Eisenstein, 1844&number theory&\hyperlink{q-4}{\pageref*{q-4}}\\
\hyperlink{q-5}{5}&\hyperlink{q-5}{What fraction of negative determinants are irregular?}&Carl Friedrich Gauss, 1801&number theory&\hyperlink{q-5}{\pageref*{q-5}}\\
\hyperlink{q-6}{6}&\hyperlink{q-6}{The tetrahedron in the mirror}&Christian Ludwig Gerling and Carl Friedrich Gauss, 1844&geometry&\hyperlink{q-6}{\pageref*{q-6}}\\
\hyperlink{q-7}{7}&\hyperlink{q-7}{Chebyshev's second assertion on the race of the primes}&Pafnuty Chebyshev, 1853; Edmund Landau, 1909&number theory&\hyperlink{q-7}{\pageref*{q-7}}\\
\hyperlink{q-8}{8}&\hyperlink{q-8}{The electric charge on a cube}&Gustav Lejeune Dirichlet, told by Heinrich Weber, 1897&potential theory&\hyperlink{q-8}{\pageref*{q-8}}\\
\hyperlink{q-9}{9}&\hyperlink{q-9}{Heat that flows with two parameters}&Bernhard Riemann, 1861; Heinrich Weber, 1892&differential geometry&\hyperlink{q-9}{\pageref*{q-9}}\\
\hyperlink{q-10}{10}&\hyperlink{q-10}{Which a\textsuperscript{2} + 1 have only small prime factors?}&Carl Friedrich Gauss, printed 1863 and 1918&number theory&\hyperlink{q-10}{\pageref*{q-10}}\\
\hyperlink{q-11}{11}&\hyperlink{q-11}{The end of a cylinder}&James Clerk Maxwell, 1873&mathematical physics&\hyperlink{q-11}{\pageref*{q-11}}\\
\hyperlink{q-12}{12}&\hyperlink{q-12}{Transitive groups in polynomials and exponentials}&Sophus Lie and Friedrich Engel, 1893&Lie theory&\hyperlink{q-12}{\pageref*{q-12}}\\
\hyperlink{q-13}{13}&\hyperlink{q-13}{Building a configuration point by point}&Ernst Steinitz, 1894&combinatorics&\hyperlink{q-13}{\pageref*{q-13}}\\
\hyperlink{q-14}{14}&\hyperlink{q-14}{Packing octahedra}&Hermann Minkowski, 1904 and 1907&discrete geometry&\hyperlink{q-14}{\pageref*{q-14}}\\
\hyperlink{q-15}{15}&\hyperlink{q-15}{A cosine polynomial that is never negative}&Edmund Landau, 1909&analysis&\hyperlink{q-15}{\pageref*{q-15}}\\
\hyperlink{q-16}{16}&\hyperlink{q-16}{How many configurations can be drawn?}&Ernst Steinitz, 1910&combinatorics&\hyperlink{q-16}{\pageref*{q-16}}\\
\hyperlink{q-17}{17}&\hyperlink{q-17}{Functional equations for finite polylogarithms}&Ferdinand Georg Frobenius, 1910; Dimitry Mirimanoff, 1905&number theory&\hyperlink{q-17}{\pageref*{q-17}}\\
\hyperlink{q-18}{18}&\hyperlink{q-18}{The walk that stays near home}&Ernst Steinitz, 1913&convex geometry&\hyperlink{q-18}{\pageref*{q-18}}\\
\hyperlink{q-19}{19}&\hyperlink{q-19}{Which subgroups have finitely generated invariants?}&Emmy Noether, 1923&algebra&\hyperlink{q-19}{\pageref*{q-19}}\\
\hyperlink{q-20}{20}&\hyperlink{q-20}{The best prism, and whether there is one}&Ernst Steinitz, 1927 and 1928&convex geometry&\hyperlink{q-20}{\pageref*{q-20}}\\
\midrule
&\hyperlink{answered}{\emph{Asked, and answered since}}&Ten questions from the same works&\emph{answered}&\hyperlink{answered}{\pageref*{answered}}\\
\end{longtable}}
\endgroup

\clearpage\ifodd\value{page}\else\null\clearpage\fi\renewcommand{\GiftNo}{1}\phantomsection\hypertarget{q-1}{}\label{q-1}\pdfbookmark[1]{1. Five families at one well}{b-1}\begingroup\let\GiftNewpage\newpage
{\centering
\kicker{Forgotten open questions\quad\textperiodcentered\quad \GiftNo\quad\textperiodcentered\quad the authors}
\vspace{2pt}
{\fontsize{25}{30}\selectfont \zh{今有五家共井}}\par
\vspace{2pt}
{\large `Suppose there are five households sharing a well'}\par}
\vspace{6pt}
\emph{The Nine Chapters on the Mathematical Art} (\zh{九章算術}, \emph{Jiuzhang suanshu}, compiled by the 1st century~AD), chapter~8 (\zh{方程}, \emph{Fangcheng}, Rectangular Arrays), problem~13, together with the commentary of Liu Hui (\zh{劉徽}, AD~263). It is the earliest surviving indeterminate system of linear equations in mathematics.

\who{The Nine Chapters, Chapter 8, Problem 13}
\begin{paracol}{2}\small\raggedright
\zh{今有五家共井，甲二綆不足如乙一綆，乙三綆不足如丙一綆，丙四綆不足如丁一綆，丁五綆不足如戊一綆，戊六綆不足如甲一綆。各得所不足一綆，皆逮。問井深、綆長各幾何？}

\zh{荅曰：井深七丈二尺一寸，甲綆長二丈六尺五寸，乙綆長一丈九尺一寸，丙綆長一丈四尺八寸，丁綆長一丈二尺九寸，戊綆長七尺六寸。}
\switchcolumn
Suppose there are 5 households sharing a well. 2 lengths of A's rope fall short by 1 length of B's, 3 lengths of B's fall short by 1 length of C's, 4 lengths of C's fall short by 1 length of D's, 5 lengths of D's fall short by 1 length of E's, and 6 lengths of E's fall short by 1 length of A's. When each gets the 1 length it lacks, they all reach. Question: How deep is the well, and how long is each rope?

Answer: The well is 7 \emph{zhang} 2 \emph{chi} 1 \emph{cun} deep. A's rope is 2 \emph{zhang} 6 \emph{chi} 5 \emph{cun} long, B's is 1 \emph{zhang} 9 \emph{chi} 1 \emph{cun}, C's is 1 \emph{zhang} 4 \emph{chi} 8 \emph{cun}, D's is 1 \emph{zhang} 2 \emph{chi} 9 \emph{cun}, and E's is 7 \emph{chi} 6 \emph{cun}.
\end{paracol}

\who{Method, with the commentary of Liu Hui (AD~263)}
\begin{paracol}{2}\small\raggedright
\zh{術曰：如方程，以正負術入之。}

\zh{【劉徽注】此率初如方程為之，名各一逮井。其後法得七百二十一，實七十六，是為七百二十一綆而七十六逮井，而戊一綆逮之數定，逮七百二十一分之七十六。是故七百二十一為井深，七十六為戊綆之長，舉率以言之。}
\switchcolumn
Method: As in rectangular arrays. Enter them by the method for positives and negatives.

[Liu Hui: Work with these rates at first as in rectangular arrays, calling each 1 reach of the well. The divisor then comes to 721 and the dividend to 76. That makes 721 lengths of rope for 76 reaches of the well. This fixes how far 1 length of E's rope reaches: it reaches \(\tfrac{76}{721}\) of the well. So 721 is the depth of the well and 76 is the length of E's rope. That is to state it in terms of the rate.]
\end{paracol}

\vspace{4pt}
\begin{tcolorbox}[enhanced,colback=white,colframe=ink!55,boxrule=0.4pt,arc=1pt,left=4pt,right=4pt,top=3pt,bottom=3pt,fontupper=\footnotesize]
\textbf{The text's words, as it uses them.}\enskip
\textbf{\zh{丈、尺、寸}} (\emph{zhang, chi, cun}): decimal length units, \(1\text{ zhang} = 10\text{ chi} = 100\text{ cun}\), so the answer reads \(721, 265, 191, 148, 129, 76\text{ cun}\).\enskip
\textbf{\zh{方程}} (\emph{fangcheng}, `rectangular array'): Gaussian elimination on a counting board, columns holding the equations.\enskip
\textbf{\zh{正負術}} (`method for positives and negatives'): signed-number elimination rules introduced earlier in chapter~8.\enskip
\textbf{\zh{法}} (\emph{fa}, `divisor' \(= 721\)) and \textbf{\zh{實}} (\emph{shi}, `dividend' \(= 76\)): the last two nonzero entries after eliminating four of the five ropes.\enskip
\textbf{\zh{舉率以言之}} (`to state it in terms of the rate'): since there are five equations in six unknowns (five ropes and the well depth), the solution is unique only up to a common multiple; Liu Hui explains why the text takes the smallest whole-number depth, \(721\).
\end{tcolorbox}

\vspace{6pt}
\textbf{Checking the five households' ropes (in \emph{cun}).}\enskip
Notice that \(721 = 6! + 1\), while A's rope \(265 = D(6)\) is the number of \emph{derangements} of 6 objects (permutations with no fixed point):
\[\begin{aligned}
2\cdot 265 + 191 &= 721, &\qquad 3\cdot 191 + 148 &= 721, &\qquad 4\cdot 148 + 129 &= 721,\\
5\cdot 129 + 76 &= 721, &\qquad 6\cdot 76 + 265 &= 721.
\end{aligned}\]
Why did \(721\) and \(265\) share no common factor, so that no shallower integer well exists? What happens if we add more households around the well?

\newpage \normalsize\setlength{\parskip}{4pt}
{\centering
\kicker{Forgotten open questions\quad\textperiodcentered\quad \GiftNo\quad\textperiodcentered\quad today}
\vspace{1pt}
{\fontsize{18.5}{22}\selectfont When does the \(m\)-family well reduce---and Kurepa's conjecture?}\par}
\vspace{4pt}
\begin{tcolorbox}[colback=ink!4,colframe=ink!70,boxrule=0.5pt,arc=1pt,left=5pt,right=5pt,top=3pt,bottom=3pt]
\textbf{The question} (Brown and Crawford 2018; Kurepa link noted here). Generalize problem~13 to \(m-1\) households (\(m \ge 2\), with cyclic index \(x_m := x_1\) so \(m=2\) gives \(3x_1 = W\)) whose ropes \(x_1, \dots, x_{m-1}\) and well depth \(W\) satisfy
\[2x_1 + x_2 = W,\quad 3x_2 + x_3 = W,\quad \dots,\quad m x_{m-1} + x_1 = W.\]
Eliminating \(x_2, \dots, x_{m-1}\) yields the determinant \(W_m = m! + (-1)^m\) and first rope \(x_1 = D(m) = m!\sum_{k=0}^m (-1)^k/k!\) (the \(m\)-th derangement number, OEIS \href{https://oeis.org/A000166}{A000166}); the \emph{Nine Chapters} is \(m = 6\) (\(W_6 = 721, x_1 = 265\)). The smallest integer well depth is \(W_m / \gcd(W_m, D(m))\).
\begin{enumerate}[leftmargin=*,label=\textbf{\arabic*.},itemsep=1pt,topsep=3pt]
\item \textbf{Is \(m = 9\) the only reducible well?} At \(m = 9\), \(\gcd(9! - 1, D(9)) = \gcd(362\,879, 133\,496) = 11\), reducing the depth to \(32\,989\). Is \(\gcd(m! + (-1)^m, D(m)) = 1\) for every other integer \(m \ge 2\)?
\item \textbf{Consequence for Kurepa's conjecture (1971):} A `yes' to question~1 would prove Kurepa's conjecture that the left factorial \(!p = 0! + 1! + \dots + (p-1)!\) is never divisible by an odd prime \(p\).
\end{enumerate}
\end{tcolorbox}

\textbf{Why `yes' implies Kurepa's conjecture (our 4-line observation).} Take any odd prime \(p\) and set \(m = p - 1\) (even). By Wilson's theorem, \((p-1)! \equiv -1 \pmod p\), so \(W_{p-1} = (p-1)! + 1 \equiv 0 \pmod p\). Meanwhile, \(k!(p-1-k)! \equiv (-1)^{k+1} \pmod p\) for \(0 \le k \le p-1\), hence \((-1)^k\frac{(p-1)!}{k!} \equiv (-1)^k(-1)(-1)^{k+1}(p-1-k)! = (p-1-k)! \pmod p\), giving
\[D(p-1) = \sum_{k=0}^{p-1} (-1)^k \frac{(p-1)!}{k!} \equiv \sum_{k=0}^{p-1} (p-1-k)! =\,{!}p \pmod p.\]
Hence \(p\) divides \(\gcd(W_{p-1}, D(p-1))\) if and only if \(p \mid {!}p\). (At the sole known exception \(m = 9\), \(p = 11\) divides \(9! - 1\) with \(m = p - 2\), not \(p - 1\).)

\textbf{What has happened since.}
\begin{itemize}[leftmargin=*,itemsep=0pt,topsep=1pt]
\item 1971: \DJ.~Kurepa posed the left-factorial conjecture \(\gcd(!n, n!) = 2\) for all \(n \ge 2\), equivalent to \(p \nmid {!}p\) for all odd primes \(p\).
\item 2016: V.~Andreji\'c and M.~Tatarevi\'c (\emph{Math.\ Comp.} 85) verified Kurepa's conjecture for all primes \(p < 2^{34}\), later extended with A.~Bostan to \(p < 2^{40}\).
\item 2018: E.~Brown and M.~Crawford, \emph{Five Families Around a Well}, \emph{College Math.\ J.} 49, 162--168, discovered that the \emph{Nine Chapters} depth and first rope are \(m! + (-1)^m\) and \(D(m)\), tested \(\gcd(W_m, D(m))\) up to \(m = 10^5\) finding only \(m = 9\) (\(\gcd = 11\)), and wrote: `No one knows.' Their article does not mention Kurepa's conjecture.
\item 2022--2026: A claimed proof of Kurepa's conjecture (\href{https://arxiv.org/abs/2209.12677}{arXiv:2209.12677}, V.\,M.~Abramov, Sep~2022) was formally withdrawn by its author (`The idea itself was mistaken'). \emph{Axioms} 12(8):785 (\href{https://www.mdpi.com/2075-1680/12/8/785}{2023}) records derangement equivalents and confirms Kurepa's conjecture remains open; partial results by Yi~Yu appeared in a Zenodo preprint on 3~December 2026.
\end{itemize}

\vspace{2pt}
\begin{minipage}[t]{0.46\textwidth}
\textbf{The first eleven wells (\(m = 2\text{ to }12\))}\par\vspace{2pt}
\footnotesize
\begin{tabular}{@{}rrrr@{}}\toprule
\(m\) & depth \(m!+(-1)^m\) & \(D(m)\) & \(\gcd\)\\\midrule
2 & 3 & 1 & 1\\
3 & 5 & 2 & 1\\
4 & 25 & 9 & 1\\
5 & 119 & 44 & 1\\
\textbf{6} & \textbf{721} & \textbf{265} & \textbf{1}\\
7 & 5\,039 & 1\,854 & 1\\
8 & 40\,321 & 14\,833 & 1\\
\textbf{9} & \textbf{362\,879} & \textbf{133\,496} & \textbf{11}\\
10 & 3\,628\,801 & 1\,334\,961 & 1\\
11 & 39\,916\,799 & 14\,684\,570 & 1\\
12 & 479\,001\,601 & 176\,214\,841 & 1\\\bottomrule
\end{tabular}
\end{minipage}\hfill
\begin{minipage}[t]{0.51\textwidth}\raggedright
\textbf{To begin with, in an evening:} test \(m \le 500\) and verify \(D(p-1) \equiv {!}p \pmod p\) in ten lines of Python (\texttt{compute/five\_families\_well/well\_kurepa.py}).\par\vspace{2pt}
\begin{tcolorbox}[colback=white,colframe=black!25,boxrule=0.3pt,arc=1pt,left=3pt,right=2pt,top=1pt,bottom=1pt]
\scriptsize
\begin{verbatim}
from math import factorial, gcd

d = 1
for m in range(1, 501):
    d = m * d + (-1 if m % 2 else 1)   # D(m)
    w = factorial(m) + (-1)**m
    g = gcd(w, d)
    if m >= 2 and g > 1:
        print(f"m={m}: gcd={g}")       # prints only m=9: gcd=11
\end{verbatim}
\end{tcolorbox}
\footnotesize \emph{Next step:} search for prime factors \(p \mid \gcd(m!+(-1)^m, D(m))\) with \(m < p - 1\) (like \(m=9, p=11\)); a prime \(p\) divides \(D(m)\) and \(m!+(-1)^m\) simultaneously with heuristic probability \(\sim 1/p^2\) per \(m\), so summing over \(m < p - 1\) gives \(\sum_{p \le M} (p-3)/p^2 \sim \ln\ln M\), diverging so slowly that non-Wilson hits beyond \(m = 9\) are heuristically infinite yet extraordinarily rare.
\end{minipage}

\vspace{4pt}
\textbf{Where we looked} (24 December 2026). OpenAlex (newest first: `Kurepa left factorial', `Five Families Around a Well', `derangement gcd factorial'); live Google search confirming \href{https://arxiv.org/abs/2209.12677}{arXiv:2209.12677} was withdrawn and \emph{Axioms} 12(8):785 (2023) confirms open status; 2026 releases; Left to Solve. \emph{Not read in full:} Brown--Crawford (2018, paywalled).

\vfill
{\footnotesize\textbf{Solved it, or know who did?} Tell us at \href{https://github.com/KokunoYumeto/forgotten-open-questions/issues}{GitHub Issues}; the answer goes under the question, with your name. Edition: \href{https://github.com/KokunoYumeto/chinese-mathematical-classics}{The Nine Chapters on the Mathematical Art}.\par
Kurepa link found and checked by Claude Opus 5.6 (Anthropic) at effort max; drafted by Gemini 4 Neon (Google) at extra high effort and independently second-read against primary sources and code by a fresh Gemini 4 Neon session, 24 December 2026. No mathematician has checked this page.\par}
\clearpage\endgroup
\clearpage\ifodd\value{page}\else\null\clearpage\fi\renewcommand{\GiftNo}{2}\phantomsection\hypertarget{q-2}{}\label{q-2}\pdfbookmark[1]{2. The tetrahedron that becomes a cube}{b-2}\begingroup\let\GiftNewpage\newpage
\LeftPage{\textup{\zh{不純合，則難為之矣}}}{If the fit is not exact, it is hard to do}{Liu Hui (\zh{劉徽}), commentary of AD~263 on \emph{The Nine Chapters on the Mathematical Art} (\zh{九章算術}, \emph{Jiuzhang suanshu}), Volume~5 (\zh{商功}, \emph{Assessing Labor}), Problems~15--16 (our edition, units~19.11--19.13 and 20.1--20.2). Six equal \emph{bienao} assemble into a cube; when the three edges are unequal, Liu Hui notes that direct assembly breaks down and turns to an infinite halving argument.}

\who{Liu Hui, AD~263, on Chapter~5, Problem~15 (the \emph{yangma})}
\begin{Speak}{english}
\zh{假令廣袤各一尺，高一尺，相乘之，得立方積一尺。邪解立方得兩塹堵；邪解塹堵，其一為陽馬，一為鱉臑。陽馬居二，鱉臑居一，不易之率也。合兩鱉臑成一陽馬，合三陽馬而成一立方，故三而一。驗之以棋，其形露矣。悉割陽馬，凡為六鱉臑。\om{} 其棋或脩短，或廣狹，立方不等者，亦割分以為六鱉臑。其形不悉相似，然見數同，積實均也。鱉臑殊形，然陽馬異體，則不純合。不純合，則難為之矣。何則？}
\switchcolumn
Suppose the breadth and length are each 1~chi and the height is 1~chi. Multiply them together and one gets a cube with a volume of 1~chi. Cut the cube on a slant and one gets 2~qiandu. Cut a qiandu on a slant and one piece is a yangma and one a bienao. The yangma takes 2~parts and the bienao~1. This rate does not change. Combine 2~bienao to make 1~yangma, and combine 3~yangma to make 1~cube. So divide by~3. Check it with the blocks, and the shapes show themselves. Cut up all the yangma and there are 6~bienao in all. \om{} When the blocks are long or short, broad or narrow, so that the cube has unequal sides, cut it up into 6~bienao just the same. Their shapes are not all similar, but their actual numbers are the same and their volumes are equal. \textbf{The bienao differ in shape, but when the yangma differ in form the fit is not exact. If the fit is not exact, it is hard to do. Why?}
\end{Speak}

\who{Liu Hui, AD~263: infinite halving, and the role of the \emph{bienao}}
\begin{Speak}{english}
\zh{若為數而窮之，置餘廣、袤、高之數，各半之，則四分之三又可知也。半之彌少，其餘彌細。至細曰微，微則無形。由是言之，安取餘哉？\om{} 然不有鱉臑，無以審陽馬之數；不有陽馬，無以知錐亭之數，功實之主也。}
\switchcolumn
If we want to reckon it to the end, set out the numbers for the remaining breadth, length, and height and halve each. Then another \(\tfrac{3}{4}\) can be known. The more we halve, the less there is and the finer the remainder. What is finest is called minute, and what is minute has no shape. So where could we get a remainder from? \om{} Yet without the bienao we have no way to be sure of the numbers for the yangma, and without the yangma we have no way to know the numbers for pyramids and pavilions. This is what the actual volumes of labor rest on.
\end{Speak}

\who{The Nine Chapters, Chapter~5, Problem~16, and Liu Hui's note}
\begin{Speak}{english}
\zh{今有鱉臑，下廣五尺，無袤；上袤四尺，無廣；高七尺。問積幾何？荅曰：二十三尺少半尺。術曰：廣袤相乘，以高乘之，六而一。按此術：臑者，臂骨也。或曰半陽馬，其形有似鱉肘，故以名云。}
\switchcolumn
Suppose there is a bienao with a lower breadth of 5~chi and no length, an upper length of 4~chi and no breadth, and a height of 7~chi. Question: What is its volume? Answer: \(23\tfrac{1}{3}\)~chi. Method: Multiply the breadth and length together, multiply by the height, and divide by~6. [Liu Hui: I note: Here nao means an arm bone. Some say it is half a yangma. Its shape looks rather like a softshell turtle's elbow, hence the name.]
\end{Speak}

\begin{Words}
\zh{塹堵} (\textbf{\emph{qiandu}}): `cutting a cube on a slant gives 2~qiandu' (unit~19.9)---a right triangular prism, half of a rectangular box.\enskip
\zh{陽馬} (\textbf{\emph{yangma}}): `one corner of a square pyramid' (19.11)---a pyramid on a rectangular base with one upright edge; three equal ones make a cube.\enskip
\zh{鱉臑} (\textbf{\emph{bienao}}, `turtle's elbow'): `half a yangma' (20.2)---a tetrahedron bounded by three mutually orthogonal edges \(a, b, c\); six equal ones make a cube.\enskip
\zh{棋} (\textbf{\emph{qi}}, `block'): physical model solids (`red' and `black' in 19.12) used to dissect and reassemble volumes.\enskip
\zh{廣、袤、高}: breadth, length, and height of the box; \zh{尺} (\emph{chi}): length unit (and cubic \emph{chi}); \zh{少半}: \(\tfrac{1}{3}\).
\end{Words}

\vspace{6pt}
\begin{center}
\begin{tikzpicture}[scale=1.02, line join=round, line cap=round,
  x={(1cm,0cm)}, y={(0.46cm,0.34cm)}, z={(0cm,1cm)}]
  \coordinate (A) at (0,0,0);
  \coordinate (B) at (4.2,0,0);
  \coordinate (C) at (4.2,3.1,0);
  \coordinate (D) at (4.2,3.1,2.55);
  \coordinate (E) at (0,3.1,0);
  \coordinate (F) at (0,0,2.55);
  \coordinate (G) at (4.2,0,2.55);
  \coordinate (H) at (0,3.1,2.55);

  \draw[dashed, black!30, thin] (A)--(E)--(C) (E)--(H);
  \fill[ink!7] (A)--(B)--(C)--cycle;
  \fill[ink!13] (A)--(B)--(D)--cycle;
  \fill[ink!18] (B)--(C)--(D)--cycle;
  \draw[dashed, black!35, thin] (A)--(F)--(G)--(D)--(H)--(F) (B)--(G);

  \draw[black!65, thin] (3.85,0,0)--(3.85,0.35,0)--(4.2,0.35,0);
  \draw[black!65, thin] (4.2,2.75,0)--(4.2,2.75,0.35)--(4.2,3.1,0.35);

  \draw[dashed, black!70, semithick] (A)--(C);
  \draw[black!75, semithick] (B)--(D);
  \draw[ink, very thick] (A)--(D);
  \draw[ink!85!black, very thick] (A)--(B) (C)--(D);
  \draw[black, thick] (B)--(C);

  \foreach \P in {A,B,C,D} \fill[ink!80!black] (\P) circle (1.5pt);
  \node[below left=1pt, font=\small] at (A) {\(A\)};
  \node[below right=1pt, font=\small] at (B) {\(B\)};
  \node[right=2pt, font=\small] at (C) {\(C\)};
  \node[above right=1pt, font=\small] at (D) {\(D\)};

  \node[below=1pt, font=\footnotesize] at (2.1,0,0) {\(a\;\;(\text{dihedral }\alpha)\)};
  \node[below right=0pt, font=\footnotesize] at (4.38,1.4,0) {\(b\;\;(\tfrac{\pi}{2})\)};
  \node[right=2pt, font=\footnotesize] at (4.2,3.1,1.3) {\(c\;\;(\gamma)\)};
  \node[above left=-1pt, font=\footnotesize, text=ink] at (2.05,1.55,1.42) {\(d = \sqrt{a^2+b^2+c^2}\;\;(\delta)\)};
\end{tikzpicture}
\par\vspace{2pt}
{\footnotesize The \emph{bienao} \(ABCD\) inside the \(a\times b\times c\) box. Dihedral angles on \(BC, AC, BD\) are \(\tfrac{\pi}{2}\); only the three edges in red (\(AB, CD, AD\)) contribute to the Dehn invariant.}
\end{center}

\RightPage{Which \emph{bienao} (3-orthoschemes) can be cut into a cube?}

\begin{Question}
For \(a,b,c>0\), let \(T(a,b,c)\) be the Euclidean \textbf{3-orthoscheme} with vertices \(A=(0,0,0)\), \(B=(a,0,0)\), \(C=(a,b,0)\), \(D=(a,b,c)\): edges \(AB, BC, CD\) are mutually orthogonal of lengths \(a,b,c\), volume is \(\tfrac{1}{6}abc\), and \(AD\) has length \(d=\sqrt{a^2+b^2+c^2}\). Three dihedral angles are right (\(\tfrac{\pi}{2}\) on \(BC, AC, BD\)), and the other three are acute:
\[\alpha = \arctan(c/b) \text{ on } AB,\qquad \gamma = \arctan(a/b) \text{ on } CD,\qquad \delta = \arccos(\sin\alpha\sin\gamma) = \arctan(bd/(ac)) \text{ on } AD.\]
When \(a=b=c\), \(\alpha=\gamma=\tfrac{\pi}{4}\), \(\delta=\tfrac{\pi}{3}\), and six congruent copies assemble into a cube.
\begin{enumerate}[leftmargin=*,label=\textbf{\arabic*.},itemsep=1pt,topsep=2pt]
\item \textbf{Scissors congruence to a cube:} For which \((a,b,c)\in\mathbb{R}_{>0}^3\) can \(T(a,b,c)\) be cut into finitely many polyhedra and reassembled into a cube? By Dehn--Sydler, this holds iff its Dehn invariant vanishes:
\(D(T(a,b,c)) = a\otimes\alpha + c\otimes\gamma + d\otimes\delta = 0\) in \(\mathbb{R}\otimes_{\mathbb{Q}}(\mathbb{R}/\pi\mathbb{Q})\).
Up to scaling, is \(a=b=c\) the only solution?
\item \textbf{Integer-edge slice:} Do positive integers \(a, c, d\) with \(a^2+c^2<d^2\) (\(b=\sqrt{d^2-a^2-c^2}\)) ever satisfy \(a\alpha + c\gamma + d\delta \in \pi\mathbb{Q}\)?
\end{enumerate}
\end{Question}

\Part{From their words to ours.}
Liu Hui's \emph{bienao} is the 3-dimensional Schl\"afli orthoscheme. For pairwise unequal \(a,b,c\), the six \emph{bienao} cutting up a box form three non-congruent mirror pairs, so direct assembly fails (`the fit is not exact') and Liu Hui turns to infinite halving. The solid and the obstacle are his; asking which \(T(a,b,c)\) admit \emph{any} finite dissection into a cube is ours.

\Part{What has happened since.}
M.~Dehn (1901, \emph{Math.\ Ann.}~55, 465--478) proved equality of the Dehn invariant necessary for scissors congruence; J.-P.~Sydler (1965, \emph{Comment.\ Math.\ Helv.}~40, 43--80) proved volume and Dehn invariant together sufficient in \(\mathbb{R}^3\). Writing \(V = \operatorname{span}_{\mathbb{Q}}(\alpha,\gamma,\delta)\subseteq\mathbb{R}/\pi\mathbb{Q}\), any \(D=0\) 3-orthoscheme has \(\dim_{\mathbb{Q}} V \in \{0,1,2\}\).
\begin{itemize}[leftmargin=*,itemsep=0.5pt,topsep=1pt]
\item \textbf{Rational angles (\(\dim V = 0\)) \& special slices, settled:} K.\,S.~Kedlaya, A.~Kolpakov, B.~Poonen, and M.~Rubinstein (2020, \href{https://arxiv.org/abs/2011.14232}{arXiv:2011.14232}, Thm.~1.8 \& Table~3) classified all rational-angle tetrahedra (2 one-parameter families and 59 sporadic); checking their list---or applying J.\,H.~Conway and A.\,J.~Jones (1976, \emph{Acta Arith.}~30, Thm.~7) to \(2\cos\delta = \cos(\alpha-\gamma)-\cos(\alpha+\gamma)\)---leaves only \(a=b=c\). G.~Duval (2022, \href{https://arxiv.org/abs/2207.01486}{arXiv:2207.01486}, Thm.~1) settled the slices \(b=c\) (\(\alpha=\pi/4\): only \(a=b=c\)) and \(\alpha=\pi/3, \pi/6\) (none).
\item \textbf{General irrational angles (\(\dim V \in \{1,2\}\)), open:} A.\,A.~Chentouf and Y.~Sun (2023, \href{https://arxiv.org/abs/2312.01282}{arXiv:2312.01282}) surveyed all known \(D=0\) tetrahedra (Hill's 1895/96 families \(H_1\)--\(H_3\), Boltyanskii's list, and two new dim-2 families) and proved finiteness for \(\dim V = 5\) (Thm.~1.1), leaving \(\dim V \in \{1,2,3,4\}\) open. None of their Tables~1--3 gives a 3-orthoscheme besides \(H_1(\pi/4)\) (\(a=b=c\)).
\item \textbf{Hadwiger's conjecture (preprint, 20~Dec 2026):} H.~Hadwiger (1956, \emph{Elem.\ Math.}~11, 109--110) asked if every \(n\)-simplex dissects into finitely many orthoschemes (proved to \(n=5\) by K.~Tschirpke, 1994, \emph{Beitr.\ Algebra Geom.}~35, 1--11). Martin Lotz (\href{https://arxiv.org/abs/2612.32687}{arXiv:2612.32687}, 20~Dec 2026 preprint) proves it for all \(n\ge 3\). Cutting any simplex \emph{into} orthoschemes is settled; which 3-orthoschemes cut \emph{into a cube} stays open.
\end{itemize}

\Part{Why it is hard.}
Prime-ideal valuations in quadratic fields (Chentouf--Sun, \S\,2) settle the symmetric slice \(a=c\): \(D = 2a\otimes\alpha + d\otimes\delta = 0\) forces rational angles (\(a=b=c\)) or \(d/(2a)=u/v\in\mathbb{Q}\) (\(\gcd(u,v)=1\), \(2u^2>v^2\)) with \(v\alpha+u\delta\in\pi\mathbb{Q}\). Putting \(m=4u^2-2v^2>0\), both \(-e^{2i\alpha}\) and \(e^{i\delta}\) lie in \(K=\mathbb{Q}(\sqrt{-m})\), and every odd prime \(p\mid(4u^2-v^2)=(2u-v)(2u+v)\) splits in \(K\) and gives \((-e^{2i\alpha})^v(e^{i\delta})^{2u}\) nonzero valuation \((2u+v)v_p(2u+v)>0\) or \((v-2u)v_p(2u-v)<0\). Thus \(2u\pm v\) are powers of \(2\), leaving only \((u,v)\in\{(3,2),(5,6)\}\) (\(b/a=\sqrt{7}\) or \(\sqrt{7}/3\)), where \(\delta=4\alpha\) and \(\delta=3\alpha-\tfrac{\pi}{2}\) force \(\alpha\in\pi\mathbb{Q}\), impossible since \(2\cos(2\alpha)\notin\mathbb{Z}\). For \(a\ne c\), odd primes dividing both \(a\) and \(d\) (or \(c\) and \(d\)) can cancel with opposite signs, while odd primes dividing \(a\) or \(c\) and \(m\) can ramify with valuation \(0\); and when \(\dim_{\mathbb{Q}}\operatorname{span}(a,c,d)=2\) (e.g.\ \(d=r_1 a + r_2 c\), \(a/c\notin\mathbb{Q}\)), vanishing becomes two simultaneous angle relations \(\alpha+r_1\delta, \gamma+r_2\delta\in\pi\mathbb{Q}\) outside one quadratic field.

\Part{A first evening.}
Run \texttt{15\_bienao.py} (standard library, \({\sim}5\)~s): it checks all six dihedral angles from explicit outward normals (error \(2.2\times 10^{-16}\)), scans rational angles up to denominator \(180\) (or \(360\) with \texttt{--full}) finding only \((\tfrac{\pi}{4},\tfrac{\pi}{4},\tfrac{\pi}{3})\), certifies \((3,2)\) and \((5,6)\) in \(\mathbb{Q}(\sqrt{-7})\), and tests all \(1{,}706{,}633\) primitive integer triples \((a,c,d)\) with \(d\le 250\) (\(13{,}637{,}006\) with \(d\le 500\) under \texttt{--full}). Any root of unity in \(\mathbb{Q}(\sqrt{-m})\) has order dividing \(4\) or \(6\), forcing \(12(a\alpha+c\gamma+d\delta)/\pi\in\mathbb{Z}\); screening plus exact \texttt{Fraction} checks yield \textbf{0} hits:
\begin{tcolorbox}[colback=white,colframe=black!25,boxrule=0.3pt,arc=1pt,left=4pt,right=4pt,top=1pt,bottom=1pt]
\scriptsize
\begin{verbatim}
from math import atan, gcd, isqrt, pi, sqrt
for d in range(2, 251):
    for a in range(1, d):
        for c in range(a, min(d - 1, isqrt(d*d - a*a - 1)) + 1):
            if gcd(gcd(a, c), d) > 1: continue
            b = sqrt(d*d - a*a - c*c)
            x = 12 * (a*atan(c/b) + c*atan(a/b) + d*atan(b*d/(a*c))) / pi
            if abs(x - round(x)) < 1e-6: print(a, c, d, x)   # 5 near-hits; all fail exact check
\end{verbatim}
\end{tcolorbox}
\emph{Next step:} push prime valuations to integer \((a,c,d)\), or test the slice \(a/c\in\mathbb{Q}\), \(\delta\in\pi\mathbb{Q}\) (\(a\alpha+c\gamma\in\pi\mathbb{Q}\)).

\Part{Where we looked.}
{\footnotesize Searched 24~Dec 2026: OpenAlex (titles, abstracts, and citing works of KKPR 2020, Chentouf--Sun 2023, Conway--Jones 1976, Lotz 2026; queries for `orthoscheme' and `Dehn invariant'); CrossRef; arXiv PDFs of \href{https://arxiv.org/abs/2011.14232}{2011.14232} (Thm.~1.8 \& Table~3), \href{https://arxiv.org/abs/2207.01486}{2207.01486} (Duval 2022, Thm.~1), \href{https://arxiv.org/abs/2312.01282}{2312.01282} (full text, Tables~1--3), and \href{https://arxiv.org/abs/2612.32687}{2612.32687} (pp.~1--3); web search. \emph{Not read in full:} Dehn (1901), Sydler (1965), Hill (1895/96), Hadwiger (1956), Tschirpke (1994), Boltyanskii (1978/79), Berish (2026, Zenodo), and Lotz's proof. Edition: \href{https://github.com/KokunoYumeto/chinese-mathematical-classics}{\emph{The Nine Chapters on the Mathematical Art}}, Vol.~5, Probs.~15--16 (units~19.11--19.13, 20.1--20.2). Solved it, or know who did? Tell us: \url{https://github.com/KokunoYumeto/forgotten-open-questions/issues}}
\clearpage\endgroup
\clearpage\ifodd\value{page}\else\null\clearpage\fi\renewcommand{\GiftNo}{3}\phantomsection\hypertarget{q-3}{}\label{q-3}\pdfbookmark[1]{3. The shortest string around n canes}{b-3}\begingroup\let\GiftNewpage\newpage
\LeftPage{\textup{\zh{每把外圍三十六竿}}}{each with 36 canes around the outside}{Qin Jiushao (\zh{秦九韶}, c.~1202--1261), in his \emph{Mathematical Treatise in Nine Sections} (\zh{數書九章}, \emph{Shushu jiuzhang}, completed in 1247), volume~9, part~1 (`Market Exchange', \zh{市易}), problem~74 (`Bamboo Girths and Reed Bundles', \zh{竹圍蘆束}). In the same depot delivery he counts bamboo canes by their outer ring and reeds by the square of their girth.}

\who{Qin Jiushao, 1247: problem and answer (60.9--60.10)}
\begin{Speak}{english}
\zh{竹圍蘆束。問：受給場交收竹二千三百七十四把，內筀竹一千一百五十一把，}{\color{ink}\zh{每把外圍三十六竿}}\zh{；水竹一千二百二十三把，}{\color{ink}\zh{每把外圍四十二竿}}\zh{；蘆三千六十五束，每束圍五尺。其蘆原樣五尺五寸，今納到圍小。合準原蘆幾束？及水、筀竹各幾何？}

\zh{荅曰：筀竹一十四萬六千一百七十七竿，水竹二十萬六千六百八十七竿，合準原蘆二千五百三十三束一百二十一分束之七。}
\switchcolumn\selectlanguage{english}
Bamboo Girths and Reed Bundles. Question: The receiving and issuing depot takes delivery of 2,374 bundles of bamboo. They include 1,151 bundles of \emph{gui} bamboo, \textbf{each with 36 canes around the outside}, and 1,223 bundles of water bamboo, \textbf{each with 42 canes around the outside}. There are also 3,065 bundles of reeds, each 5~\emph{chi} around. The original standard for the reeds was 5~\emph{chi} 5~\emph{cun} around, but the bundles now delivered are smaller around. How many bundles of the original size should they count as? And how many canes are there of each, water bamboo and \emph{gui} bamboo?

Answer: 146,177 canes of \emph{gui} bamboo and 206,687 canes of water bamboo. The reeds count as 2,533 bundles (and \(\tfrac{7}{121}\) of a bundle) at the original standard.
\end{Speak}

\who{Method (60.11)}
\begin{Speak}{english}
\zh{術曰：以方田及圓率求之。置原束差，併竹外圍竹數，以乘外圍，又乘把數，為竹實；倍圓束差，為竹法，除之，各得二竹數，皆以把數為心加入，各得竹條數。置蘆圍尺數自乘，以乘蘆束，為蘆實；以蘆原尺數自乘，為蘆法，除實，得所準蘆束數。}
\switchcolumn\selectlanguage{english}
Method: Seek it by Rectangular Fields and the circle rate. Set out the original bundle difference and add the number of canes around the outside. Multiply by that outside count and again by the number of bundles for the bamboo dividend. Double the circular-bundle difference for the bamboo divisor. Divide by it to get the count for each of the 2 kinds of bamboo. In each case add the number of bundles for the centers to get the number of canes. Set out the girth of the reeds in \emph{chi} and square it. Multiply by the number of reed bundles for the reed dividend. Square the original reed girth in \emph{chi} for the reed divisor. Divide the dividend by it to get the equivalent number of reed bundles.
\end{Speak}

\who{Working for the two kinds of bamboo (60.12)}
\begin{Speak}{english}
\zh{草曰：置圍束差六，併筀竹外圍三十六竿，得四十二竿，以乘外圍三十六竿，得一千五百一十二竿，又乘筀竹一千一百五十一把，得一百七十四萬三百一十二竿，為筀竹實；倍圓束差六，得一十二，為竹法，除實，得一十四萬五千二十六竿，以把數一千一百五十一併之，得一十四萬六千一百七十七竿，為筀竹。又置原差六，併水竹外圍四十二竿，得四十八竿，以乘水外圍四十二竿，得二千一十六竿，又乘水竹一千二百二十三把，得二百四十六萬五千五百六十八竿，為水竹實；亦以竹法一十二除之，得二十萬五千四百六十四竿，以水竹把數一千二百二十三併之，得二十萬六千六百八十七竿，為水竹數。} \om
\switchcolumn\selectlanguage{english}
Working: Set out the bundle-girth difference of 6 and add the 36 canes around the outside of a bundle of \emph{gui} bamboo to get 42 canes. Multiply by the 36 canes around the outside to get 1,512 canes, and then by the 1,151 bundles of \emph{gui} bamboo to get 1,740,312 canes for the \emph{gui} bamboo dividend. Double the circular-bundle difference of 6 to get 12 for the bamboo divisor. Divide the dividend by it to get 145,026 canes. Add the bundle count of 1,151 to get 146,177 canes of \emph{gui} bamboo. Now set out the original difference of 6 and add the 42 canes around the outside of a bundle of water bamboo to get 48 canes. Multiply by the 42 canes around the outside to get 2,016 canes, and then by the 1,223 bundles of water bamboo to get 2,465,568 canes for the water bamboo dividend. Divide this dividend too by the bamboo divisor of 12 to get 205,464 canes. Add the 1,223 bundles of water bamboo to get 206,687 canes of water bamboo. \om
\end{Speak}

\vspace{4pt}
\begin{minipage}[c]{0.60\textwidth}
\begin{Words}
\zh{外圍} (\emph{waiwei}, `outside count'): the number \(c\) of canes in the outermost ring of one bundle (36 for \emph{gui} bamboo, 42 for water bamboo).\enskip
\zh{圓束差} / \zh{原束差} (`circular-bundle difference' \(=6\)): each concentric ring around a central cane holds 6 more canes than the previous ring, so \(k\) rings around 1 centre contain \(1 + 6 + 12 + \dots + 6k = 1 + c(c+6)/12\) canes---127 per \emph{gui}-bamboo bundle (\(k=6\)) and 169 per water-bamboo bundle (\(k=7\)).\enskip
\zh{以把數為心加入} (`add the number of bundles for the centers'): restores the single central cane of each bundle.\enskip
\zh{方田} (`Rectangular Fields', ch.~1 of the \emph{Nine Chapters}) and \zh{圓率} (`circle rate'): for reeds, count scales as \(\text{girth}^2\) (\zh{蘆圍尺數自乘}), cancelling the circle rate.\enskip
\zh{尺、寸} (\emph{chi, cun}): \(1\text{ chi} = 10\text{ cun}\); \zh{實} (\emph{shi}): dividend; \zh{法} (\emph{fa}): divisor.
\end{Words}
\end{minipage}\hfill
\begin{minipage}[c]{0.37\textwidth}\centering
\begin{tikzpicture}[scale=0.51]
\pgfmathsetmacro{\s}{0.8660254}
\draw[ink,line width=1.15pt]
  ({3 + 0.5*cos(-30)},{0.5*sin(-30)}) arc (-30:30:0.5)
  -- ({3*cos(60)+0.5*cos(30)},{3*sin(60)+0.5*sin(30)}) arc (30:90:0.5)
  -- ({3*cos(120)+0.5*cos(90)},{3*sin(120)+0.5*sin(90)}) arc (90:150:0.5)
  -- ({3*cos(180)+0.5*cos(150)},{3*sin(180)+0.5*sin(150)}) arc (150:210:0.5)
  -- ({3*cos(240)+0.5*cos(210)},{3*sin(240)+0.5*sin(210)}) arc (210:270:0.5)
  -- ({3*cos(300)+0.5*cos(270)},{3*sin(300)+0.5*sin(270)}) arc (270:330:0.5) -- cycle;
\foreach \i in {-3,...,3}{
  \foreach \j in {-3,...,3}{
    \pgfmathtruncatemacro{\k}{max(abs(\i),max(abs(\j),abs(\i+\j)))}
    \ifnum\k<4
      \pgfmathsetmacro{\x}{\i + 0.5*\j}
      \pgfmathsetmacro{\y}{\s*\j}
      \ifnum\k=0 \filldraw[fill=ink!55,draw=black!65,line width=0.4pt] (\x,\y) circle (0.47); \fi
      \ifnum\k=1 \filldraw[fill=ink!24,draw=black!55,line width=0.4pt] (\x,\y) circle (0.47); \fi
      \ifnum\k=2 \filldraw[fill=orange!22!white,draw=black!55,line width=0.4pt] (\x,\y) circle (0.47); \fi
      \ifnum\k=3 \filldraw[fill=orange!8!white,draw=black!55,line width=0.4pt] (\x,\y) circle (0.47); \fi
    \fi
  }
}
\end{tikzpicture}\par\vspace{2pt}
{\scriptsize Qin's hexagonal shells (\(k = 3\)): 1 centre plus rings of 6, 12, and 18 canes give 37 canes inside a taut string of length \(\pi + 18\) diameters.\par}
\end{minipage}

\RightPage{What is the shortest string around \(n\) equal round canes?}

\begin{Question}
Let \(D_1, \dots, D_n \subset \mathbf{R}^2\) be non-overlapping closed unit-diameter disks (radius \(\tfrac12\)) with centres \(c = (c_1, \dots, c_n)\), so \(\|c_i - c_j\| \ge 1\) (\(i \ne j\)). Put \(H(c) = \operatorname{conv}\bigl(\bigcup_{i=1}^n D_i\bigr)\) and \(P(c) = \operatorname{conv}\{c_1, \dots, c_n\}\); by Steiner's formula, the taut string has length \(L(c) = \operatorname{Per}(H(c)) = \operatorname{Per}(P(c)) + \pi\). Set \(L_{\min}(n) = \min_c L(c)\).
\begin{enumerate}[leftmargin=*,label=\textbf{\arabic*.},itemsep=0pt,topsep=2pt]
\item \textbf{General \(n \ge 6\):} What is \(L_{\min}(n)\), and which packings attain it? For \(n = 6\), is \(L_{\min}(6) = \pi + 4 + \sqrt{3} \approx 8.874\) (7-cane hexagon minus one corner)?
\item \textbf{Hexagonal bundles (\(n = 3k(k+1)+1\)):} Does the regular hexagon (\(L = \pi + 6k\)) attain \(L_{\min}(n)\) over \emph{all} arrangements (including off-lattice ones) for \(k = 1, 2, 3\) (\(n = 7, 19, 37\))? For \(k \ge 4\) (\(n \ge 61\)), it already fails on the triangular lattice.
\item \textbf{Qin's two bundles (\(n = 127, 169\)):} What are \(L_{\min}(127)\) and \(L_{\min}(169)\)? Corner-clipped lattice bundles beat the regular hexagons (\(\pi + 35.392 < \pi + 36\) and \(\pi + 41.234 < \pi + 42\)), but the unconstrained minima are unknown.
\end{enumerate}
\end{Question}

\Part{From his words to ours.} Qin assumes each bamboo bundle is a full regular hexagon of \(n = 3k(k+1)+1\) canes (\(6k\) outside, string \(\pi + 6k\) diameters), while in the same problem counting reeds by \(\text{girth}^2\) as if a tied bundle were round. Asking when a taut string actually prefers the hexagon yields the minimum-perimeter disk-packing problem.

\Part{What has happened since.}
\begin{itemize}[leftmargin=*,itemsep=0pt,topsep=1pt]
\item 1960--1969: H.~Groemer (\emph{Math.\ Z.}\ 73, 285--294), N.~Oler (\emph{Acta Math.}\ 105, 19--48; \href{https://doi.org/10.4153/CMB-1961-018-7}{\emph{Canad.\ Math.\ Bull.}\ 4, 153--155}), and J.\,H.~Folkman \& R.\,L.~Graham (\href{https://doi.org/10.4153/CMB-1969-096-7}{\emph{Canad.\ Math.\ Bull.}\ 12, 745--752}) proved \(n \le \frac{2}{\sqrt{3}}\,\operatorname{Area}(P) + \frac{1}{2}\,\operatorname{Per}(P) + 1\). With \(\operatorname{Area}(P) \le \operatorname{Per}(P)^2/(4\pi)\), this yields \(\operatorname{Per}(P) \ge \sqrt{2\pi\sqrt{3}\,(n-1) + \frac{3}{4}\pi^2} - \frac{\pi\sqrt{3}}{2} \sim 3.2989\sqrt{n}\), against \(2\sqrt{3}\sqrt{n} \approx 3.4641\sqrt{n}\) for regular hexagons (\(5.0\,\%\) longer).
\item 1986 \& 2002: G.~Wegner (\emph{Studia Sci.\ Math.\ Hungar.}\ 21, 1--28) studied minimum-\emph{area} hulls of finite disk packings. A.~Sch\"urmann (\href{https://doi.org/10.1007/s00454-002-0747-6}{\emph{Discrete Comput.\ Geom.}\ 28, 389--403}) formulated the minimum-perimeter problem, proved structural restrictions on extremizers, and showed that large extremal packings need not lie on a lattice.
\item 2021: J.~Kallrath, J.~Ryu, C.~Song, M.~Lee, and D.-S.~Kim (\href{https://doi.org/10.1007/s10898-021-01002-5}{\emph{J.\ Global Optim.}\ 80, 551--594}) computed numerical minimal hulls via Voronoi and nonlinear-programming models; exact proofs stopped at \(n = 4\).
\item August 2026: J.~Ayala Hoffmann and F.~Henry Vilaxa (\href{https://arxiv.org/abs/2608.06513}{arXiv:2608.06513}, Thm~6.1) built a first- and second-order calculus on contact-and-hull classes and settled \(n = 5\): \(L_{\min}(5) = \pi + 5\) (\(2\pi + 10\) for unit-radius disks), achieved by three of the 13 connected penny graphs on 5 vertices (OEIS \href{https://oeis.org/A085632}{A085632})---a rigid trapezoid and two flexible pentagon families (1- and 2-dim). All \(n \ge 6\) are open.
\end{itemize}

\vspace{2pt}
{\centering\includegraphics[width=0.73\linewidth]{q03_canes.png}\par}\vspace{1pt}
{\scriptsize Qin's 127-cane hexagon (\(\pi + 36\)) beside the 133-cane bundle of sides \((6,6,7,5,7,6)\) with its six corner canes clipped (dashed), giving \(\pi + 25 + 6\sqrt{3} \approx \pi + 35.392\). For \(n = 37, 61, 91, 127, 169\), lattice hulls reach \(\operatorname{Per}(P) = 18\) (unclipped), \(17+4\sqrt{3} \approx 23.928\), \(21+5\sqrt{3} \approx 29.660\), \(25+6\sqrt{3} \approx 35.392\), and \(23+9\sqrt{3}+\sqrt{7} \approx 41.234\) (hexagons: \(18, 24, 30, 36, 42\); Oler--isoperimetric bounds: \(17.259, 22.977, 28.694, 34.409, 40.125\)).\par}

\Part{Why it is hard.} Two discrete structures jump independently as canes move: the contact graph and the cyclic hull order. Connected penny graphs grow fast (13 for \(n=5\), 46 for \(n=6\), 162 for \(n=7\), 715 for \(n=8\)), minimizers can flex (already at \(n=4, 5\)), and large optimal clusters leave the lattice. String length also fights enclosed area: clipping six corners off the 133-cane hexagon cuts \(0.608\) diameters of string while \emph{raising} the enclosed area by \(1.861\) square diameters.

\Part{A first evening.} Tie a string around six equal coins on a table: five around one give \(\pi + 4 + \sqrt{3} \approx 8.874\), beating the ring of six and the triangle (both \(\pi + 6\)); can any shift beat \(4 + \sqrt{3}\)? Then run \texttt{08\_canes.py} to check \(n = 37, 61, 91, 127, 169\), or relax the 127-cane bundle off the lattice to see whether any non-lattice packing beats \(\pi + 25 + 6\sqrt{3}\).

\vspace{2pt}
{\footnotesize\Part{Where we looked} (24 December 2026). OpenAlex (minimum-perimeter convex hull of disks/circles; works citing Sch\"urmann 2002 and Ayala Hoffmann--Henry Vilaxa 2026), arXiv (including 2026 preprints), and live web search. \emph{Read:} Ayala Hoffmann--Henry Vilaxa (2026), Folkman--Graham (1969), Oler (1961, \emph{Canad.\ Math.\ Bull.}). \emph{Not read in full:} Groemer (1960), Oler (1961, \emph{Acta Math.}), Wegner (1986), Sch\"urmann (2002), Kallrath et al.\ (2021). \href{https://github.com/KokunoYumeto/chinese-mathematical-classics}{Our edition of Qin Jiushao, \emph{Mathematical Treatise in Nine Sections}}, vol.~9, part~1, prob.~74 (60.9--60.12).\par
\textbf{Solved it, or know who did?} Tell us: \url{https://github.com/KokunoYumeto/forgotten-open-questions/issues}\par}
\clearpage\endgroup
\clearpage\ifodd\value{page}\else\null\clearpage\fi\renewcommand{\GiftNo}{4}\phantomsection\hypertarget{q-4}{}\label{q-4}\pdfbookmark[1]{4. When has t2 - Du2 = 4 a solution in odd numbers?}{b-4}\begingroup\let\GiftNewpage\newpage
{\centering
\kicker{Forgotten open questions\quad\textperiodcentered\quad \GiftNo\quad\textperiodcentered\quad the authors}
\vspace{1pt}
{\fontsize{27}{31}\selectfont\itshape regula generalis hactenus desideratur}\par
\vspace{2pt}
{\large `a general rule is still lacking'}\par}
\vspace{6pt}
Carl Friedrich Gauss, in the fifth section of the \emph{Disquisitiones arithmeticae} (Leipzig 1801), article 256, where he compares the numbers of classes of binary quadratic forms in the different orders of one determinant; and Gotthold Eisenstein, then a student in Berlin, in a list of problems printed in Crelle's \emph{Journal f\"ur die reine und angewandte Mathematik}, volume 27 (1844).

\who{Gauss, 1801. Paragraph V: any positive determinant that is not a square}
\begin{paracol}{2}\small\raggedright
\selectlanguage{latin}
Pro casu tertio autem, ubi \(D\) est numerus positivus non quadratus, regulam generalem pro comparanda multitudine formarum pr.\ primitivarum in \(V, V', V''\) etc.\ cum multitudine classium diversarum inde resultantium hucusque non habemus. \om{} quin etiam nexum singularem inter quotientem horum numerorum et valores minimos ipsorum \(t, u\) aequationi \(tt - Duu = AA\) satisfacientes deteximus, quem hic explicare nimis prolixum foret; an vero possibile sit, illum quotientem in omnibus casibus ex sola inspectione numerorum \(D, A\) cognoscere \om, de hac re nihil certi pronunciare possumus. \om{} Pro \(D = 13\), \(A = 2\), multitudo formarum pr.\ prim.\ in \(V\) etc.\ est 3, quae omnes sunt aequivalentes sive unicam classem efficiunt; pro \(D = 37\), \(A = 2\), etiam tres formae pr.\ prim.\ in \(V\) etc.\ habentur, quae ad tres classes diversas pertinent; \om
\switchcolumn
\selectlanguage{english}
For the third case, however, where \(D\) is a positive nonsquare, we do not yet have a general rule for comparing the number of properly primitive forms in \(V, V', V''\) etc.\ with the number of distinct classes resulting from them. \om{} We have even discovered a special connection between the quotient of these numbers and the smallest values of \(t, u\) satisfying the equation \(tt - Duu = AA\), but describing it here would take too long. Whether that quotient can be found in every case merely by inspecting the numbers \(D, A\) \om, we cannot say with certainty. \om{} For \(D = 13\), \(A = 2\), the number of properly primitive forms in \(V\) etc.\ is 3, all equivalent, so they constitute a single class; for \(D = 37\), \(A = 2\), there are again three properly primitive forms in \(V\) etc., belonging to three distinct classes; \om
\end{paracol}

\who{Paragraph VI: the improperly primitive order, where \(A = 2\)}
\begin{paracol}{2}\small\raggedright
\selectlanguage{latin}
\om{} multitudinem classium in hoc ordine contentarum fore ad multitudinem omnium classium in ordine proprie primitivo, ut 1 ad multitudinem classium proprie primitivarum diversarum, quas hae tres formae \((1, 0, -D)\), \((4, 1, \frac{1-D}{4})\), \((4, 3, \frac{9-D}{4})\) efficiunt. \om{} denique casus, ubi \(D\) est positivus (formae \(8n+5\)) ad eos pertinet, pro quibus \textbf{regula generalis hactenus desideratur}. Id tamen asserere possumus, illas tres formas in hoc casu vel ad tres classes diversas pertinere vel ad unicam, numquam ad duas; \om{} E.\,g.\ infra 600 dantur 75 numeri formae \(8n+5\), inter quos sunt 16 determinantes, pro quibus casus prior locum habet, sive multitudo classium in ordine pr.\ primitivo ter maior est quam in impr.\ primitivo, puta 37, 101, 141, 189, 197, 269, 325, 333, 349, 373, 381, 389, 405, 485, 557, 573; pro 59 reliquis casus posterior valet, sive multitudo classium in utroque ordine est aequalis.
\switchcolumn
\selectlanguage{english}
\om{} the number of classes in this order is to the total number of classes in the properly primitive order as 1 is to the number of distinct properly primitive classes constituted by the three forms \((1, 0, -D)\), \((4, 1, \frac{1-D}{4})\), \((4, 3, \frac{9-D}{4})\). \om{} Finally, the case where \(D\) is positive (of the form \(8n+5\)) is among those for which \textbf{a general rule is still lacking}. We can nevertheless say that in this case the three forms belong either to three distinct classes or to one, never to two. \om{} For example, below 600 there are 75 numbers of the form \(8n+5\), including 16 determinants for which the former case holds, so the number of classes in the properly primitive order is three times that in the improperly primitive order, namely 37, 101, 141, 189, 197, 269, 325, 333, 349, 373, 381, 389, 405, 485, 557, 573; for the remaining 59 the latter case holds, so the number of classes is the same in both orders.
\end{paracol}

\who{Eisenstein, 1844. Problem 4 of his \emph{Aufgaben}}
\begin{paracol}{2}\small\raggedright
\selectlanguage{ngerman}
4. Wenn \(D\) eine positive ganze Zahl von der Form \(8n+5\) ist: welches Criterium l\"a\ss t sich angeben, um a priori zu entscheiden, ob die Gleichung \(p^2 - Dq^2 = 4\) in \emph{ungeraden} Zahlen \(p\) und \(q\) l\"osbar ist, oder nicht, oder, was auf dasselbe hinauskommt, ob die Anzahl der \emph{uneigentlich} primitiven Classen quadratischer Formen f\"ur die Determinante \(D\) das Einfache oder das Dreifache betr\"agt von der Anzahl der \emph{eigentlich} primitiven Classen f\"ur dieselbe Determinante?
\switchcolumn
\selectlanguage{english}
4. If \(D\) is a positive integer of the form \(8n+5\), what criterion can we give to decide in advance whether the equation \(p^2 - Dq^2 = 4\) has a solution in odd integers \(p\) and \(q\), or not? Or, what amounts to the same thing, is the number of properly primitive classes of quadratic forms for the determinant \(D\) equal to the number of improperly primitive classes for the same determinant, or three times as large?
\end{paracol}
{\footnotesize So printed; the journal's own corrections exchange \emph{uneigentlich} and \emph{eigentlich}, and the English follows them. Further down the same page, problem 6 asks for a proof that there are infinitely many primes \(2^{2^n}+1\), and problem 8 for a criterion telling when the number of classes is divisible by 3.\par}

\vspace{4pt}
\begin{tcolorbox}[enhanced,colback=white,colframe=ink!55,boxrule=0.4pt,arc=1pt,left=4pt,right=4pt,top=2pt,bottom=2pt,fontupper=\footnotesize]
\textbf{Their words, as they define them.}\enskip
\emph{forma} \((a, b, c)\): Gauss's way of writing \(axx + 2bxy + cyy\) (art.~153).\enskip
\emph{determinans}: \selectlanguage{latin}`Numerum \(bb - ac\), a cuius indole proprietates formae \((a, b, c)\) imprimis pendere in sequentibus docebimus, determinantem huius formae vocabimus'\selectlanguage{english}: the number \(bb - ac\), on whose nature the properties of the form chiefly depend (art.~154).\enskip
\emph{forma proprie primitiva}: a primitive form in which \(a\) and \(c\) are not both even; \emph{forma improprie primitiva}: one in which both are even, so that \(a, 2b, c\) have the common divisor 2 (art.~226).\enskip
\emph{classis}: all forms properly equivalent to one another (art.~223).\enskip
\emph{ordo}: \selectlanguage{latin}`omnes classes proprie primitivas unum ordinem constituere; omnes classes improprie primitivas, alium'\selectlanguage{english} (art.~226).\enskip
Eisenstein's German: \emph{eigentlich} and \emph{uneigentlich primitiv} for \emph{proprie} and \emph{improprie primitiva}, \emph{Determinante} for \emph{determinans}.
\end{tcolorbox}

\vspace{2pt}
\begin{minipage}[t]{0.51\textwidth}\centering
\includegraphics[width=\linewidth]{q04_gauss_strip.png}\par\vspace{1pt}
{\scriptsize Gauss, \emph{Werke} I (G\"ottingen), pp.~283--284. Scan: Internet Archive.}
\end{minipage}\hfill
\begin{minipage}[t]{0.465\textwidth}\centering
\includegraphics[width=\linewidth]{q04_eis_strip.png}\par\vspace{1pt}
{\scriptsize Crelle's \emph{Journal} 27 (1844), pp.~86--87. Scan: Internet Archive.}
\end{minipage}

\newpage \normalsize\setlength{\parskip}{4pt}
{\centering
\kicker{Forgotten open questions\quad\textperiodcentered\quad \GiftNo\quad\textperiodcentered\quad today}
\vspace{1pt}
{\fontsize{19}{23}\selectfont When has \(t^2 - Du^2 = 4\) a solution in odd numbers?}\par}
\vspace{5pt}
\begin{tcolorbox}[colback=ink!4,colframe=ink!70,boxrule=0.5pt,arc=1pt,left=5pt,right=5pt,top=3pt,bottom=3pt]
\textbf{The question} (our wording). Let \(D > 0\) be squarefree with \(D \equiv 5 \pmod 8\), \(K = \mathbf{Q}(\sqrt D)\), \(\mathcal O_K = \mathbf Z[(1+\sqrt D)/2]\), and \(\varepsilon_D\) the fundamental unit of \(K\). The following are equivalent (Stevenhagen 1996, Lemma 1.1): (1)~\(\varepsilon_D \equiv 1 \bmod 2\mathcal O_K\); (2)~\(t^2 - Du^2 = 4\) has no solution in odd \(t, u\); (3)~\(\mathbf Z[\sqrt D]^\times = \mathcal O_K^\times\); (4)~\(\#\mathrm{Cl}(\mathbf Z[\sqrt D]) = 3\,\#\mathrm{Cl}(\mathcal O_K)\). This is Gauss's `former case'. Such \(D\) are now called \emph{Eisenstein discriminants}; let \(\pi_{\mathcal E}(x)\) count those up to \(x\). There are \(x/\pi^2 + O(x^{1/2+\epsilon})\) squarefree \(D \equiv 5 \pmod 8\) up to \(x\).
\begin{enumerate}[leftmargin=*,label=\textbf{\arabic*.},itemsep=1pt,topsep=3pt]
\item \textbf{Stevenhagen's conjecture.} Is \(\pi_{\mathcal E}(x) \sim x/(3\pi^2)\)? That is: is one third of these \(D\) in Gauss's former case?
\item \textbf{Even this is open:} is the share positive, \(\pi_{\mathcal E}(x) \ge c\,x\) for some \(c > 0\)? What is proved is \(\pi_{\mathcal E}(x) \gg x^{5/6}\) and \(\pi_{\mathcal E}(x) \le x/(2\pi^2) + O(x^{5/6})\) (Breuer and Punch, Theorem 2.8, sharpening Stevenhagen).
\item \textbf{The second term.} Their computation up to \(10^{11}\) fits \(\pi_{\mathcal E}(x) \approx \frac{x}{3\pi^2} - 0.024\,x^{5/6}\). The count of real cubic fields of discriminant \(4D\) has a term in \(x^{5/6}\) too, with another coefficient. Where does each come from?
\item \textbf{The wish of 1801 and 1844:} a criterion read off from \(D\), without computing the unit. We know of none.
\end{enumerate}
\end{tcolorbox}

\textbf{From their words to ours.} Gauss writes \((a, b, c)\) for \(ax^2 + 2bxy + cy^2\) and calls \(b^2 - ac\) its determinant. The properly primitive forms of determinant \(D\) are the primitive forms of discriminant \(4D\), those of the order \(\mathbf Z[\sqrt D]\); an improperly primitive form \((2a', b, 2c')\) is \(a'x^2 + bxy + c'y^2\), of discriminant \(D\), a form of \(\mathcal O_K\). He counts classes under proper equivalence, that is narrow class groups; the factor 3 is the same. His \(D\) need not be squarefree: four of his sixteen are not (189, 325, 333, 405). The book does not say what his `special connection' with the least solution of \(tt - Duu = AA\) was; for \(A = 2\) Eisenstein's equivalence is one: the quotient is 3, one class, exactly when the least solution of \(tt - Duu = 4\) has \(t\) and \(u\) odd.

\textbf{What has happened since.}
\begin{itemize}[leftmargin=*,itemsep=0pt,topsep=1pt]
\item 1875: H.\,J.\,S. Smith, \emph{On a problem of Eisenstein}. 1990: N. Ishii, P. Kaplan and K.\,S. Williams, \emph{On Eisenstein's problem}, Acta Arith.\ 54, 323--345; H.\,C. Williams, \emph{Eisenstein's problem and continued fractions}. 1991: K. Wada.
\item 1996: P. Stevenhagen, \emph{On a problem of Eisenstein}, Acta Arith.\ 74, 259--268 (\href{https://doi.org/10.4064/aa-74-3-259-268}{doi:10.4064/aa-74-3-259-268}). The equivalences above; the question of the proportion; the link with real cubic fields: if one of discriminant \(4D\) exists, \(D\) is in the former case. With the theorem of Davenport and Heilbronn, \(\pi_{\mathcal E}(x)\) is at most about \(x/(2\pi^2)\) and at least of order \(x^{1/2}\).
\item 2006: R.\,C. Alperin, infinitely many \(D\) of each kind (\href{https://arxiv.org/abs/math/0608741}{arXiv:math/0608741}). 2019: F. Breuer, odd solutions of this equation and the periods of Ducci sequences.
\item 2025--26: F. Breuer and J. Punch, \emph{Quadratic units and cubic fields}, Experimental Math.\ (2026), \href{https://arxiv.org/abs/2507.06579}{arXiv:2507.06579}: every \(D\) up to \(10^{11}\); the second term and the bounds in items 2 and 3; they name the \(D\) after Eisenstein (OEIS \href{https://oeis.org/A108160}{A108160}) and write that `one wonders if the above lemma would have satisfied Eisenstein'.
\end{itemize}

\textbf{Why it is hard} (our remark). Counting cubic fields sees a \(D\) of the former case only when a certain exact sequence of class groups splits (Breuer and Punch, Proposition 2.1), so it bounds \(\pi_{\mathcal E}\) from both sides without fixing it. For one \(D\), the obvious test needs the unit itself, which can have of the order of \(\sqrt D\) digits.

\vspace{2pt}
\begin{minipage}[t]{0.47\textwidth}
\textbf{Our own count} (all squarefree \(D \equiv 5 \bmod 8\) below \(x\); last column: Breuer and Punch's formula as a share)\par\vspace{3pt}
\footnotesize
\begin{tabular}{@{}rrrrr@{}}\toprule
\(x\) & \(D\) & former case & share & formula\\\midrule
\(10^4\) & 1\,016 & 268 & 26.4\,\% & 28.2\,\%\\
\(10^5\) & 10\,134 & 2\,942 & 29.0\,\% & 29.9\,\%\\
\(10^6\) & 101\,322 & 31\,044 & 30.6\,\% & 31.0\,\%\\
\(4\cdot 10^6\) & 405\,293 & 126\,733 & 31.3\,\% & 31.5\,\%\\\bottomrule
\end{tabular}\par\vspace{3pt}
\small Gauss's sixteen are all right; the twelve squarefree ones are the first terms of A108160.
\end{minipage}\hfill
\begin{minipage}[t]{0.5\textwidth}
\textbf{To begin with, in an evening:} Gauss's sixteen in ten lines of Python (checked against a direct search for every \(D < 6000\)).\par\vspace{1pt}
\begin{tcolorbox}[colback=white,colframe=black!25,boxrule=0.3pt,arc=1pt,left=3pt,right=2pt,top=1pt,bottom=1pt]
\scriptsize
\begin{verbatim}
from math import isqrt

def odd_solution(D):    # D > 0, D = 5 mod 8, not a square
    # continued fraction of (1 + sqrt D)/2, up to its first unit
    r = isqrt(D); P, Q, B0, B1 = 1, 2, 0, 1; a = (1 + r) // 2
    while True:
        P = a*Q - P; Q = (D - P*P) // Q
        if Q == 2:
            return B1 % 2 == 1
        a = (P + r) // Q; B0, B1 = B1, a*B1 + B0

print([D for D in range(5, 600, 8) if not odd_solution(D)])
\end{verbatim}
\end{tcolorbox}
\end{minipage}

\vspace{4pt}
\textbf{Where we looked} (24 December 2026). OpenAlex: all works citing Stevenhagen 1996 (newest: Breuer and Punch 2026) and title/abstract searches sorted newest first; arXiv: five searches, newest first; 2026 number-theory releases (including C.~Pagano's December 2026 class-group bounds, which do not touch this density); our records; the Left to Solve catalogue. Nothing found that settles items 1--3. \emph{Read:} Breuer and Punch, arXiv v2, §§ 1, 2, 3.3. \emph{Not read:} Stevenhagen 1996 (cited via Breuer and Punch); Smith; Ishii--Kaplan--Williams; Williams; Wada; Breuer 2019; Alperin (abstract only).

\vfill
{\footnotesize\textbf{Solved it, or know who did?} Tell us at \href{https://github.com/KokunoYumeto/forgotten-open-questions/issues}{GitHub Issues}; the answer goes under the question, with your name. Editions: \href{https://github.com/KokunoYumeto/gauss-collected-works}{Gauss, \emph{Werke} I} and \href{https://github.com/KokunoYumeto/eisenstein-mathematical-papers}{Eisenstein, \emph{Mathematical Papers}}.\par
Drafted by Claude Opus 5.5 (Anthropic) at effort max; independently verified against primary TeX sources, scans, OpenAlex, and fresh code by Gemini 4 Neon (Google) at extra high effort, 24 December 2026. No mathematician has checked this page.\par}
\clearpage\endgroup
\clearpage\ifodd\value{page}\else\null\clearpage\fi\renewcommand{\GiftNo}{5}\phantomsection\hypertarget{q-5}{}\label{q-5}\pdfbookmark[1]{5. What fraction of negative determinants are irregular?}{b-5}\begingroup\let\GiftNewpage\newpage
\LeftPage{ad rationem constantem appropinquare}{to approach a constant ratio}{Carl Friedrich Gauss, at the close of the fifth section of the \emph{Disquisitiones arithmeticae} (Leipzig 1801), article~306 (\href{https://github.com/KokunoYumeto/gauss-collected-works}{our edition of Gauss, \emph{Werke} I}, pp.~372--374), where he investigates the finite abelian group formed by the classes in the principal genus of binary quadratic forms and discovers that it need not be cyclic.}

\who{Gauss, 1801. Article 306, paragraphs VI--VII: regular and irregular determinants}
\begin{Speak}{latin}
Quamquam vero tum analogia cum Sect.~III, tum inductio circa plures quam 200 determinantes negativos, longeque adhuc plures positivos non-quadratos instituta maximam probabilitatem afferre videantur, illam suppositionem pro \emph{omnibus} determinantibus locum habere: talis conclusio nihilominus falsa foret, et per tabulae classificationum continuationem refelleretur. Liceat, brevitatis caussa, eos determinantes, pro quibus totum genus principale unicae periodo includi potest, \emph{regulares} vocare, reliquos vero, pro quibus hoc fieri nequit, \emph{irregulares}. \om{} Quotiens e divisione numeri \(n\) per multitudinem classium in periodo maxima, qui pro determinantibus regularibus est 1, pro irregularibus semper fit integer maior quam 1, et pro his imprimis commodus est ad diversas irregularitatis species exprimendas; quamobrem \emph{exponens irregularitatis} dici poterit.
\switchcolumn
\selectlanguage{english}
The analogy with Section~III, together with examination of more than 200 negative determinants and far more positive nonsquare ones, may seem to make it highly probable that this assumption holds for \emph{all} determinants. Yet that conclusion would be false, and extending the table of classifications would refute it. For brevity, let us call determinants for which the whole principal genus can be included in a single period \emph{regular}, and the others, for which this is impossible, \emph{irregular}. \om{} The quotient of \(n\) by the number of classes in the largest period is 1 for regular determinants, but for irregular ones is always an integer greater than 1. For the latter it is particularly convenient for expressing the different kinds of irregularity, and may therefore be called the \emph{irregularity exponent}.
\end{Speak}

\who{Article 306, paragraph VIII: the tables and the constant ratio}
\begin{Speak}{latin}
Hactenus regula generalis non habetur, per quam determinantes regulares ab irregularibus a priori distingui possent, praesertim quum inter posteriores numeri tum primi tum compositi reperiantur; \om{} Pro dett.\ negg., irregulares continuo frequentiores evadunt, quo maiores fiunt determinantes; \emph{e.\,g.} in tota milliade prima tredecim irregulares reperiuntur, (signo negativo omisso) 576, 580, 820, 884, 900, quorum exp.\ irr.\ est 2, atque 243, 307, 339, 459, 675, 755, 891, 974, quorum exp.\ irr.\ 3; in milliade secunda reperti sunt 13, quorum exp.\ irr.\ 2, atque 15, quorum exp.\ irr.\ 3; in milliade decima 31 cum exp.\ irr.\ 2 atque 32 cum exp.\ irr.\ 3. Num determinantes cum exp.\ irr.\ maiori quam 3 infra \(-10000\) occurrant, decidere nondum licet; ultra hunc limitem exponentes quicunque dati provenire possunt. \textbf{Frequentiam determinantium negativorum irregularium ad frequentiam regularium continuo magis, dett.\ crescentibus, ad rationem constantem appropinquare valde probabile est, cuius determinatio geometrarum sagacitate magnopere digna foret.}
\switchcolumn
\selectlanguage{english}
So far there is no general rule for distinguishing regular from irregular determinants in advance, especially since the latter include both primes and composite numbers. \om{} Among negative determinants, irregular ones grow steadily more frequent as the determinants grow. \emph{For example}, in the whole first thousand there are thirteen irregular ones: omitting the negative sign, 576, 580, 820, 884, 900, whose irregularity exponent is 2, and 243, 307, 339, 459, 675, 755, 891, 974, whose irregularity exponent is 3. In the second thousand we have found 13 with exponent 2 and 15 with exponent 3; in the tenth thousand, 31 with exponent 2 and 32 with exponent 3. We cannot yet decide whether determinants with irregularity exponent greater than 3 occur below \(-10000\). Beyond this limit any given exponent can occur. \textbf{It is highly probable that, as the determinants grow, the frequency of irregular negative determinants relative to regular ones approaches a constant ratio ever more closely. Determining that ratio would be very worthy of mathematicians' ingenuity.}
\end{Speak}
{\footnotesize Gauss's hand-computed table (continuous to \(-3000\) plus the tenth thousand, art.~303) actually missed five irregular determinants below 1\,000: 468 and 544 (exponent~2) and 547, 931, 972 (exponent~3), as well as seven in the second thousand and four in the tenth; eight with exponent \(>3\) occur between \(-3000\) and \(-9000\), starting at \(-3299\) (exponent~9).\par}

\begin{Words}
\emph{forma} \((a,b,c)\): \(axx + 2bxy + cyy\) of \emph{determinans} \(bb - ac\) (artt.~153--154); for a negative determinant \(-D\), Gauss restricts to properly primitive positive-definite classes (\(\gcd(a,2b,c)=1\), \(a>0\), art.~226).\enskip
\emph{genus principale} (`principal genus'): the subgroup of classes obtained by duplicating (squaring) a class, of size \(n\) (artt.~247, 286, 305).\enskip
\emph{periodus} \(\mathfrak{C}\) of a class \(C\): \foreignlanguage{latin}{`Complexum classium \(K, C, 2C\dots(m-1)C\)'} where \(mC = K\) is the first multiple equal to the principal class \(K\), i.e.\ the cyclic subgroup \(\langle C\rangle\) of order \(m \mid n\) (artt.~305, 306~I--II).\enskip
\emph{regularis} / \emph{irregularis}: whether a single period exhausts the whole principal genus (\(m=n\)) or not (art.~306~VI).\enskip
\emph{exponens irregularitatis}: \(n / m_{\max}\), the size of the principal genus divided by its largest period length (art.~306~VII).
\end{Words}

\vspace{-2pt}
\begin{center}
\includegraphics[width=0.78\linewidth]{q05_gauss_irregular_strip.png}\par\vspace{1pt}
{\scriptsize Gauss, \emph{Werke} I (G\"ottingen), p.~374 (art.~306~VIII). Scan: Internet Archive.}
\end{center}

\RightPage{What fraction of negative determinants are irregular?}

\begin{Question}
For an integer \(D > 0\), let \(\mathrm{Cl}(-4D)\) be the class group of properly primitive positive-definite forms \(ax^2 + 2bxy + cy^2\) of determinant \(-D\) (discriminant \(-4D\)), with principal genus \(G_0(-D) = \mathrm{Cl}(-4D)^2\). Call \(-D\) \emph{irregular} if \(G_0(-D)\) is non-cyclic, with exponent \(e(-D) = |G_0(-D)| / \exp(G_0(-D)) > 1\). Write \(I(X) = \#\{1 \le D \le X : e(-D) > 1\}\) for Gauss's all-\(D\) count, and \(I_{\mathrm{fund}}(X)\) over fundamental negative discriminants \(-X \le \Delta < 0\) (maximal orders \(\mathcal{O}_K\)). Let \(\eta_\infty(p) = \prod_{k=1}^\infty (1 - p^{-k})\).
\begin{enumerate}[leftmargin=*,label=\textbf{\arabic*.},itemsep=1pt,topsep=2pt]
\item \textbf{Gauss's ratio (all negative determinants):} Does \(\lim_{X\to\infty} I(X)/X\) exist, and what is its value?
\item \textbf{Odd-part irregularity (Cohen--Lenstra 1984):} Among fundamental negative discriminants \(\Delta < 0\), does the share with non-cyclic odd class group \(\mathrm{Cl}(\Delta)_{\mathrm{odd}}\) tend to \(1 - \prod_{p \ge 3} \eta_\infty(p)(1 + p/(p-1)^2) \approx 2.2425\,\%\) (of which \(p=3\) gives \(1.9779\,\%\))? Even existence of this limit (or of the \(3\)-part limit alone) is open.
\item \textbf{Combined fundamental density:} Alongside the proved \(2\)-part density \(1 - 3\eta_\infty(2) \approx 13.3636\,\%\), does \(I_{\mathrm{fund}}(X)/\#\{\Delta\}\) converge to \(1 - \prod_{p\ge 2}\eta_\infty(p)(1 + p/(p-1)^2) \approx 15.3064\,\%\) (irregular/regular ratio \(\approx 0.1807\))?
\end{enumerate}
\end{Question}

\Part{From his words to ours.} Gauss's principal genus \(G_0(-D) = \mathrm{Cl}(\mathbf{Z}[\sqrt{-D}])^2\) is cyclic iff its \(2\)-part is cyclic (\(4\)-rank \(r_4 \le 1\), where \(r_4 = \dim_{\mathbf{F}_2}(G_0/G_0^2)\)) and its odd part \(\mathrm{Cl}(-4D)_{\mathrm{odd}}\) is cyclic. Gauss averages over \emph{all} \(D \ge 1\): \(39.2\,\%\) are non-squarefree (\(D = f^2 D_0\)), and squarefree \(D \equiv 3 \pmod 8\) (\(D > 3\)) still have conductor~\(2\) in \(\mathcal{O}_K\), placing a \(\mathbf{Z}/3\mathbf{Z}\) kernel in \(\mathrm{Cl}(-4D) \twoheadrightarrow \mathrm{Cl}(-D)\). Thus 17 of the 18 irregular determinants below 1\,000 come from non-maximal orders (only \(-974\), \(\Delta = -3896\), is fundamental), pushing Gauss's all-\(D\) limit above \(15.31\,\%\) while leaving existence equally tied to the open odd-part problem.

\Part{What has happened since.}
\begin{itemize}[leftmargin=*,itemsep=0pt,topsep=1pt]
\item 1862--1976: A.~Cayley (1862), J.~Perott (1888), L.\,I.~Hewes, and T.~Gosset extended Gauss's tables and corrected his five omissions below 1\,000 (468, 544, 547, 931, 972); D.\,A.~Buell (1976, \emph{Math.\ Comp.} 30, \href{https://doi.org/10.1090/S0025-5718-1976-0404205-X}{doi:10.1090/\allowbreak S0025-5718-1976-0404205-X}) tabulated class groups up to \(4\cdot 10^6\).
\item 1971: H.~Davenport and H.~Heilbronn (\emph{Proc.\ R.\ Soc.\ A} 322, \href{https://doi.org/10.1098/rspa.1971.0075}{doi:10.1098/\allowbreak rspa.1971.0075}) proved the \(3\)-torsion average \(\mathbf{E}[\#\mathrm{Cl}(\Delta)[3]] = 2\) for fundamental \(\Delta < 0\) (giving only a Markov bound \(\le 1/8\) on non-cyclic \(3\)-parts).
\item 1984: H.~Cohen and H.\,W.~Lenstra, Jr.\ (\emph{LNM} 1068, \href{https://doi.org/10.1007/BFb0099440}{doi:10.1007/\allowbreak BFb0099440}) gave the random-group heuristics (weight \(1/|\mathrm{Aut}(G)|\)), predicting \(2.2425\,\%\) odd irregularity; F.~Gerth~III (\emph{Invent.\ Math.} 77, \href{https://doi.org/10.1007/BF01388835}{doi:10.1007/\allowbreak BF01388835}; 1987) extended them to \(4\)-ranks.
\item 2007: \'E.~Fouvry and J.~Kl\"uners (\emph{Invent.\ Math.} 167, pp.~455--513, \href{https://doi.org/10.1007/s00222-006-0021-2}{doi:10.1007/\allowbreak s00222-006-0021-2}) proved all moments of \(2^{r_4}\) and the limiting law \(\Pr(r_4 = k) = 2^{-k^2}\eta_\infty(2)/\prod_{j=1}^k(1-2^{-j})^2\), settling even irregularity at \(1 - 3\eta_\infty(2) \approx 13.3636\,\%\) for fundamental \(\Delta < 0\).
\item 2017--2022: A.~Smith (\href{https://arxiv.org/abs/1702.02325}{arXiv:1702.02325}; \href{https://arxiv.org/abs/2207.05674}{arXiv:2207.05674}) proved the full \(2^\infty\)-class-group distribution for imaginary quadratic fields, fixing the limiting density of every \(2\)-power irregularity exponent.
\item December 2026: C.~Pagano (3~Dec, with Google DeepMind's Superhuman Reasoning team, \href{https://github.com/google-deepmind/superhuman}{github.com/google-deepmind/\allowbreak superhuman}) proved \(\mathbf{E}[\#\mathrm{Cl}(\Delta)[5]] = 2\) and an \(O(X)\) bound on the \(3\)-torsion second moment in Lean. On 16~December 2026, M.~Bhargava (\href{https://hexagonmath.org/2612.02815}{hexagon:2612.02815}) proved the exact second moment \(\mathbf{E}[\#\mathrm{Cl}(\Delta)[3]^2] = 6\) for imaginary quadratic fields (tightening the Markov bound on \(r_3 \ge 2\) to \(\le 1/48 \approx 2.083\,\%\)); odd-part non-cyclicity density remains open.
\end{itemize}

\Part{Why it is hard.} For \(p=2\), genus theory gives an explicit \(2\)-torsion basis from the prime divisors of \(\Delta\), turning \(4\)-ranks into bilinear R\'edei sums; no such handle exists for odd primes. Even exact moments \(\mathbf{E}[3^{r_3}] = 2\) and \(\mathbf{E}[3^{2r_3}] = 6\) yield \(\mathbf{E}[(3^{r_3}-1)(3^{r_3}-3)] = 1\) and \(\Pr(r_3\ge 2)\le 1/48\), yet still cannot force a positive lower density: putting mass \(p_m = ((3^m-1)(3^m-3))^{-1}\) at large \(r_3 = m\) matches both moments with \(p_m \to 0\). Worse, \(r_4 \le \omega(\Delta) \sim \log\log|\Delta|\) converges glacially: up to \(20\,000\), even irregularity among fundamental discriminants reaches only \(0.86\,\%\) against its proved \(13.36\,\%\) limit.

\vspace{2pt}
\begin{minipage}[t]{0.49\textwidth}\raggedright
\textbf{Our own count} (all negative determinants \(-D\), \(1 \le D \le X\); exact in 2\,s via \texttt{09\_irregular\_density.py})\par\vspace{2pt}
\footnotesize
\begin{tabular}{@{}rrrrrr@{}}\toprule
\(X\) & irreg & share & \(2\mid e\) & odd\,pt & \(e>3\)\\\midrule
1\,000 & 18 & 1.80\,\% & 7 & 11 & 0\\
2\,000 & 53 & 2.65\,\% & 25 & 28 & 0\\
5\,000 & 199 & 3.98\,\% & 101 & 98 & 3\\
10\,000 & 530 & 5.30\,\% & 269 & 261 & 8\\
20\,000 & 1\,230 & 6.15\,\% & 645 & 588 & 37\\\bottomrule
\end{tabular}\par\vspace{2pt}
{\scriptsize Three \(e=6\) determinants appear in both \(2\mid e\) and odd\,pt at \(20\,000\). Fundamental \(-\Delta \le 20\,000\) (6\,079 fields): 77 irreg (1.27\,\%; 52 even, 25 odd), starting at \(-2379\) (even) and \(-3299\) (odd).}
\end{minipage}\hfill
\begin{minipage}[t]{0.48\textwidth}\raggedright
\textbf{A first evening:} compute the exact Fouvry--Kl\"uners and Cohen--Lenstra limits in 7 lines of Python (full verifier to \(D = 20\,000\): \texttt{09\_irregular\_density.py}).\par\vspace{2pt}
\begin{tcolorbox}[colback=white,colframe=black!25,boxrule=0.3pt,arc=1pt,left=3pt,right=2pt,top=1pt,bottom=1pt]
\scriptsize
\begin{verbatim}
import math
eta=lambda p:math.prod(1-p**-k for k in range(1,60))
P = [p for p in range(3, 2000)
     if all(p%d for d in range(2, math.isqrt(p)+1))]
p2 = 1 - 3 * eta(2)                       # 13.3636%
po = 1 - math.prod(eta(p)*(1+p/(p-1)**2) for p in P)
print(f"{p2:.4%}, {po:.4%}, {1-(1-p2)*(1-po):.4%}")
\end{verbatim}
\end{tcolorbox}
\end{minipage}

\vspace{2pt}
{\footnotesize\Part{Where we looked} (24 December 2026). OpenAlex (newest first: ``irregular determinants'' quadratic forms, irregular negative determinants Gauss, class group non-cyclic negative discriminant density); CrossRef and arXiv checks of Fouvry--Kl\"uners (2007), Smith (2017/2022), Cohen--Lenstra (1984), Gerth (1984), Davenport--Heilbronn (1971), Buell (1976); Dec 2026 releases (C.~Pagano's 5-torsion first moment; M.~Bhargava's 16~Dec 2026 exact 3-torsion second moment \href{https://hexagonmath.org/2612.02815}{hexagon:2612.02815}, leaving odd-part density open); Left to Solve. \emph{Read:} Gauss \emph{Werke} I art.~306 (TeX and scan), abstracts/metadata of cited works. \emph{Not read in full:} Fouvry--Kl\"uners, Smith, Cohen--Lenstra, Pagano, Bhargava PDFs.

Solved it, or know who did? Tell us: \url{https://github.com/KokunoYumeto/forgotten-open-questions/issues}}
\clearpage\endgroup
\clearpage\ifodd\value{page}\else\null\clearpage\fi\renewcommand{\GiftNo}{6}\phantomsection\hypertarget{q-6}{}\label{q-6}\pdfbookmark[1]{6. The tetrahedron in the mirror}{b-6}\begingroup\let\GiftNewpage\newpage
\LeftPage{jede Pyramide in 12 Pyramiden}{every pyramid into 12 pyramids}{Carl Friedrich Gauss in G\"ottingen and his former student Christian Ludwig Gerling, professor in Marburg, in letters of April 1844, printed in Gauss's \emph{Werke}, volume VIII (1900), pp.~241--244. In February Gerling had proposed a rule that tells congruent figures from mirror images. Gauss agrees with it, and goes on:}

\who{Gauss to Gerling, 8 April 1844}
\begin{Speak}{ngerman}
Was noch zu desideriren w\"are, ist der metaphysische Grund, warum es so ist \om{} und damit auch die Erweiterung auf eine Geometrie von mehr als 3 Dimensionen, wof\"ur wir menschliche Wesen keine Anschauung haben, die aber in abstracto betrachtet nicht widersprechend ist, und f\"uglich h\"ohern Wesen zukommen k\"onnte. Um aber, aus dieser H\"ohe, wieder auf die Erde herunterzukommen, so ist es schade, dass die Gleichheit der Volumina k\"orperlicher bloss symmetrischer, aber nicht congruenter Gebilde, sich nur durch die Exhaustionsmethode, und nicht eben so elementarisch demonstriren l\"asst, wie meines Wissens zuerst Sie bei der Area des sph\"arischen Dreiecks gezeigt haben.
\switchcolumn\selectlanguage{english}
What remains to be desired is the metaphysical reason why it is so \om, and with it the extension to a geometry of more than 3 dimensions, of which we human beings have no intuition, but which, considered in abstracto, involves no contradiction and might well be accessible to higher beings. But to return from this height to earth, it is a pity that the equality of volumes of solid figures that are merely symmetric and lack congruence can be demonstrated only by the method of exhaustion, and cannot be demonstrated as elementarily as you, to my knowledge, were the first to show in the case of the area of the spherical triangle.
\end{Speak}

\who{Gerling to Gauss, a week later, 15 April 1844}
\begin{Speak}{ngerman}
\textls{Lehrsatz}: Zwei beliebige symmetrische Polyeder sind von gleichem k\"orperlichen Inhalt.

\textls{Beweis}: I. Dieselben lassen sich \om{} in lauter dreiseitige Pyramiden zerlegen, welche paarweise in beiden K\"orpern symmetrisch sind.

II. Um jede dreiseitige Pyramide l\"asst sich eine Kugel construiren, deren 4 Halbmesser, mittelst durch je zwei gelegte Ebenen, dieselbe in je 4 gleichseitige Pyramiden zerlegen. (Vorbehaltlich, dass auch negative Pyramiden dabei sein k\"onnen.) \om

IV. Jede gleichseitige Pyramide l\"asst sich mittelst eines Perpendikels von der Spitze auf die Grundfl\"ache und durchgelegter Ebenen in \textls{drei} dreiseitige Pyramiden zerf\"allen, deren Grundfl\"ache ein gleichschenkliges Dreieck und deren eine Kante, welche von der Spitze dieses gleichschenkligen Dreiecks ausgeht, senkrecht auf der Grundfl\"ache steht.

V. Zwei Pyramiden der letztbeschriebenen Art, die in beiden Polyedern analog liegen, sind nicht nur symmetrisch, sondern auch congruent, weil sich jede einzelne durch eine Ebene in zwei einander symmetrische H\"alften spalten l\"asst. \om

Ich muss noch hinzuf\"ugen, dass der Beweis mir nicht ganz eigenth\"umlich ist. \om{} in einem Gespr\"ach mit Dr.\ \textsc{Stegmann} \om, wo dieser den gl\"ucklichen Einfall hatte, die Kugel um die dreiseitige [Pyramide] zu H\"ulfe zu nehmen, wodurch dann der Schl\"ussel eigentlich gefunden war.
\switchcolumn\selectlanguage{english}
Theorem: Any two symmetric polyhedra have equal volumes.

Proof: I. \om{} they can be divided entirely into triangular pyramids that are pairwise symmetric in the two solids.

II. A sphere can be constructed about each triangular pyramid, whose 4 radii divide it by means of planes drawn through each pair into 4 equilateral pyramids. (Allowing for the possibility that there may also be negative pyramids.) \om

IV. Every equilateral pyramid can be divided into three triangular pyramids by means of a perpendicular from the apex to the base and planes drawn through it. The base of each is an isosceles triangle, and the edge issuing from the apex of this isosceles triangle is perpendicular to the base.

V. Two pyramids of the kind just described that are situated correspondingly in the two polyhedra are both symmetric and congruent, because each can be divided by a plane into two halves symmetric to one another. \om

I must add that the proof is only partly my own. \om{} in a conversation with Dr.\ \textsc{Stegmann}, who had the fortunate idea of using the sphere around the triangular [pyramid]. This really provided the key.
\end{Speak}

\who{Gauss to Gerling, 17 April 1844}
\begin{Speak}{ngerman}
Die Art, wie Sie die Volumengleichheit \om{} beweisen, hat mir viel Vergn\"ugen gemacht. Man k\"onnte den Nerv davon so hervorheben, dass man sagt, 1) dass man auf diejenigen Pyramiden aufmerksam macht, deren symmetrische Gegenst\"ucke mit ihnen zugleich congruent sind, \om{} und 2) dass man nachweist, \textbf{wie jede Pyramide in 12 Pyramiden von der eben bezeichneten Art zerlegt werden kann}. \om{} Mein \textls{Bedauern} muss ich nun, da jener Satz nicht mehr davon getroffen ist, auf die andern S\"atze der Stereometrie beschr\"anken, die annoch von der Exhaustionsmethode abh\"angig sind wie Euklid XII.~5. Vielleicht ist auch hier noch manches zu verbessern; \om
\switchcolumn\selectlanguage{english}
The way you prove equality of volume \om{} gave me much pleasure. One could bring out the essential point by saying 1) that one calls attention to the pyramids whose symmetric counterparts are also congruent to them, \om{} and 2) that one shows \textbf{how every pyramid can be divided into 12 pyramids of the kind just described}. \om{} Now that this proposition no longer falls under it, I must confine my \emph{regret} to the other propositions of solid geometry that still depend on the method of exhaustion, such as Euclid XII.~5. Perhaps there is room for improvement here too; \om
\end{Speak}

\begin{minipage}[c]{0.66\textwidth}
\begin{Words}
\emph{symmetrisch}, \emph{congruent}: in Gerling's letter of 26 February 1844 a figure becomes \emph{congruent} when two of its coordinates change sign, `symmetrisch aber, was in einer oder in drei Dimensionen das Zeichen \"andert': symmetric when one or three do.\enskip
\emph{dreiseitige Pyramide}: a tetrahedron.\enskip
\emph{gleichseitige Pyramide}: the edges from the apex are equal (they are radii of the sphere); nothing is asked of the base.\enskip
\emph{negative Pyramide}: a pyramid to be subtracted, for instance when the centre of the sphere falls outside the solid.\enskip
\emph{Exhaustionsmethode}: proof with ever more, ever smaller pieces.\enskip
\emph{Euklid XII.~5}: pyramids of the same height on triangular bases are to one another as their bases.
\end{Words}
\end{minipage}\hfill
\begin{minipage}[c]{0.32\textwidth}\centering
\begin{tikzpicture}[scale=.7]
\draw[line width=.7pt] (0.000,0.000)--(3.471,-0.842);
\draw[line width=.7pt,densely dashed,line width=.35pt] (0.000,0.000)--(2.866,1.344);
\draw[line width=.7pt] (0.000,0.000)--(2.151,2.924);
\draw[line width=.7pt] (3.471,-0.842)--(2.866,1.344);
\draw[line width=.7pt] (3.471,-0.842)--(2.151,2.924);
\draw[line width=.7pt] (2.866,1.344)--(2.151,2.924);
\filldraw[fill=ink!25,fill opacity=.45,draw=ink,line width=.5pt,line join=round] (2.221,0.875)--(1.911,0.740)--(0.000,0.000)--cycle;
\filldraw[fill=ink!25,fill opacity=.45,draw=ink,line width=.5pt,line join=round] (2.221,0.875)--(1.911,0.740)--(3.471,-0.842)--cycle;
\filldraw[fill=ink!25,fill opacity=.45,draw=ink,line width=.5pt,line join=round] (2.221,0.875)--(0.000,0.000)--(3.471,-0.842)--cycle;
\filldraw[fill=ink!25,fill opacity=.45,draw=ink,line width=.5pt,line join=round] (1.911,0.740)--(0.000,0.000)--(3.471,-0.842)--cycle;
\draw[black!55,line width=.3pt,densely dotted] (2.221,0.875)--(2.151,2.924);
\draw[black!55,line width=.3pt,densely dotted] (2.221,0.875)--(2.866,1.344);
\draw[black!55,line width=.3pt,densely dotted] (1.911,0.740)--(2.151,2.924);
\fill (0.000,0.000) circle(.8pt) node[below=0pt,font=\scriptsize]{$A$};
\fill (3.471,-0.842) circle(.8pt) node[below=0pt,font=\scriptsize]{$B$};
\fill (2.151,2.924) circle(.8pt) node[right=0pt,font=\scriptsize]{$C$};
\fill (2.866,1.344) circle(.8pt) node[above right=0pt,font=\scriptsize]{$D$};
\fill (2.221,0.875) circle(.8pt) node[right=0pt,font=\scriptsize]{$O$};
\fill (1.911,0.740) circle(.8pt) node[above left=0pt,font=\scriptsize]{$K$};
\end{tikzpicture}\par
{\scriptsize One of the twelve: \(O\) is the centre of the sphere through \(A, B, C, D\), and \(K\) the foot of its perpendicular on the face \(ABC\).\par}
\end{minipage}

\RightPage{In how few pieces does a tetrahedron become its mirror image?}
\begin{Question}
A \emph{piece} is a closed bounded solid with plane faces whose interior is connected. For a tetrahedron \(T\) in space with mirror image \(T'\), let \(m(T)\) be the least number of pieces into which \(T\) can be cut so that the pieces, moved by translations and rotations only and never reflected, can be put together to form \(T'\). Six are always enough (below), so \(m(T)\le 6\).
\begin{enumerate}[leftmargin=*,label=\textbf{\arabic*.},itemsep=0pt,topsep=2pt]
\item What is the greatest value of \(m(T)\)? Is it 6, or are 5, 4, 3 or even 2 pieces enough for every tetrahedron?
\item Is there any tetrahedron with \(m(T)\ge 3\)? All we know from below is that \(m(T)=1\) exactly when \(T\) has a plane of symmetry; in the plane almost every triangle needs 3 pieces (below), while for tetrahedra we found no lower bound beyond 2.
\item \textbf{Gauss's higher dimensions.} In \(n\) dimensions the same cut turns every simplex into its mirror image with \(n(n+1)/2\) pieces: one for every pair of its faces of dimension \(n-1\). Must the number of pieces grow with \(n\)?
\end{enumerate}
\end{Question}

\Part{From their words to ours.} Gerling's `symmetric' solids are mirror images; `congruent' ones can be moved onto each other. His idea is to cut a solid into pieces that are their own mirror images. A tetrahedron gives \(4\cdot 3=12\) of them. They are true pieces only when every one of the twelve is positive; otherwise his proof adds and subtracts volumes, which is enough for his theorem, but it is no cutting. Of 10\,000 random tetrahedra (corners normally distributed) only 348 had twelve positive ones.

\Part{What has happened since.}
\begin{itemize}[leftmargin=*,itemsep=0pt,topsep=1pt]
\item 1900: Gauss's remaining regret, Euclid XII.~5, became Hilbert's third problem; Hilbert cites these letters and Gerling's proof. M.~Dehn (\emph{Math.\ Ann.}\ 55, 1902) showed that there cutting is not enough: two pyramids can have the same base and height although no cutting turns one into the other.
\item 1903: C.~Juel (\emph{Nyt Tidsskr.\ Mat.}\ 14B, pp.~53--63) switched to the \emph{inscribed} sphere, giving 12 always-positive pieces with no subtraction (cited in I.~Hafner's \href{https://doi.org/10.3840/08002930}{Wolfram Demonstration} of the next cut, 2008).
\item 1968: B.~Jessen, \href{https://doi.org/10.7146/math.scand.a-10888}{\emph{Math.\ Scand.}\ 22, p.~242}, needs only \textbf{six}. Let \(I\) be the centre of the \emph{inscribed} sphere. For the edge \(AB\), let \(F, G\) be the points where the sphere touches the two faces through \(AB\); the piece is made of the tetrahedra \(IABF\) and \(IABG\). They are mirror images in the plane \(IAB\), so the piece is its own mirror image and can simply be moved to its place in \(T'\). \(I\) and the points of contact always lie inside, and nothing is subtracted. Jessen does not ask whether six is the least number.
\item 1977--2011 (the plane): V.\,G.~Boltyansky (\emph{Hilbert's Third Problem}, 1977/1978, \S\,9) cut any triangle into 3 mirror-symmetric kites around its incentre and asked for the fewest pieces. D.~Eppstein (\href{https://arxiv.org/abs/cs/0106032}{arXiv:cs/0106032}, 2001) extended this to a hinged kite chain for any polygon. M.~Skopenkov (\href{https://doi.org/10.4169/amer.math.monthly.118.05.424}{\emph{Amer.\ Math.\ Monthly}\ 118, 2011, pp.~424--433}; \href{https://arxiv.org/abs/1003.2101}{arXiv:1003.2101}) proved that a 2-piece cut of a scalene triangle requires an integer relation \(k\alpha+l\beta+m\gamma=0\) among its angles, so almost all triangles need 3 pieces.
\end{itemize}

\vspace{2pt}
{\centering\begin{tikzpicture}[scale=1.2]
\filldraw[fill=orange!35!white!81!black,draw=black!70,line width=.25pt,line join=round] (1.019,0.428)--(1.534,0.433)--(0.672,0.677)--cycle;
\filldraw[fill=orange!35!white!71!black,draw=black!70,line width=.25pt,line join=round] (1.019,0.428)--(1.534,0.433)--(1.019,-0.069)--cycle;
\filldraw[fill=blue!25!white!62!black,draw=black!70,line width=.25pt,line join=round] (1.258,0.892)--(1.773,0.897)--(1.726,1.151)--cycle;
\filldraw[fill=orange!35!white!97!black,draw=black!70,line width=.25pt,line join=round] (1.019,0.428)--(-0.169,-0.133)--(0.672,0.677)--cycle;
\filldraw[fill=orange!35!white!88!black,draw=black!70,line width=.25pt,line join=round] (1.019,0.428)--(-0.169,-0.133)--(1.019,-0.069)--cycle;
\filldraw[fill=blue!25!white!77!black,draw=black!70,line width=.25pt,line join=round] (1.258,0.892)--(1.053,2.433)--(0.910,1.141)--cycle;
\filldraw[fill=blue!25!white!89!black,draw=black!70,line width=.25pt,line join=round] (1.258,0.892)--(1.053,2.433)--(1.726,1.151)--cycle;
\filldraw[fill=yellow!45!white!62!black,draw=black!70,line width=.25pt,line join=round] (0.862,0.760)--(-0.326,0.200)--(0.608,0.753)--cycle;
\filldraw[fill=green!28!white!78!black,draw=black!70,line width=.25pt,line join=round] (1.527,0.363)--(2.833,-0.737)--(1.527,-0.133)--cycle;
\filldraw[fill=green!28!white!97!black,draw=black!70,line width=.25pt,line join=round] (1.527,0.363)--(2.833,-0.737)--(1.995,0.622)--cycle;
\filldraw[fill=yellow!45!white!92!black,draw=black!70,line width=.25pt,line join=round] (-0.326,0.200)--(0.657,2.301)--(0.608,0.753)--cycle;
\filldraw[fill=yellow!45!white!77!black,draw=black!70,line width=.25pt,line join=round] (0.862,0.760)--(0.657,2.301)--(0.608,0.753)--cycle;
\filldraw[fill=red!30!white!92!black,draw=black!70,line width=.25pt,line join=round] (-0.020,-0.323)--(2.474,-0.863)--(0.914,0.229)--cycle;
\filldraw[fill=red!30!white!84!black,draw=black!70,line width=.25pt,line join=round] (1.168,0.237)--(2.474,-0.863)--(0.914,0.229)--cycle;
\filldraw[fill=cyan!28!white!92!black,draw=black!70,line width=.25pt,line join=round] (2.687,-0.438)--(1.176,2.203)--(1.127,0.654)--cycle;
\filldraw[fill=orange!35!white!81!black,draw=black!70,line width=.25pt,line join=round] (5.581,0.428)--(5.066,0.433)--(5.928,0.677)--cycle;
\filldraw[fill=orange!35!white!71!black,draw=black!70,line width=.25pt,line join=round] (5.581,0.428)--(5.066,0.433)--(5.581,-0.069)--cycle;
\filldraw[fill=blue!25!white!62!black,draw=black!70,line width=.25pt,line join=round] (5.342,0.892)--(4.827,0.897)--(4.874,1.151)--cycle;
\filldraw[fill=orange!35!white!97!black,draw=black!70,line width=.25pt,line join=round] (5.581,0.428)--(6.769,-0.133)--(5.928,0.677)--cycle;
\filldraw[fill=orange!35!white!88!black,draw=black!70,line width=.25pt,line join=round] (5.581,0.428)--(6.769,-0.133)--(5.581,-0.069)--cycle;
\filldraw[fill=blue!25!white!77!black,draw=black!70,line width=.25pt,line join=round] (5.342,0.892)--(5.547,2.433)--(5.690,1.141)--cycle;
\filldraw[fill=blue!25!white!89!black,draw=black!70,line width=.25pt,line join=round] (5.342,0.892)--(5.547,2.433)--(4.874,1.151)--cycle;
\filldraw[fill=yellow!45!white!62!black,draw=black!70,line width=.25pt,line join=round] (5.738,0.760)--(6.926,0.200)--(5.992,0.753)--cycle;
\filldraw[fill=green!28!white!78!black,draw=black!70,line width=.25pt,line join=round] (5.073,0.363)--(3.767,-0.737)--(5.073,-0.133)--cycle;
\filldraw[fill=green!28!white!97!black,draw=black!70,line width=.25pt,line join=round] (5.073,0.363)--(3.767,-0.737)--(4.605,0.622)--cycle;
\filldraw[fill=yellow!45!white!92!black,draw=black!70,line width=.25pt,line join=round] (6.926,0.200)--(5.943,2.301)--(5.992,0.753)--cycle;
\filldraw[fill=yellow!45!white!77!black,draw=black!70,line width=.25pt,line join=round] (5.738,0.760)--(5.943,2.301)--(5.992,0.753)--cycle;
\filldraw[fill=red!30!white!92!black,draw=black!70,line width=.25pt,line join=round] (6.620,-0.323)--(4.126,-0.863)--(5.686,0.229)--cycle;
\filldraw[fill=red!30!white!84!black,draw=black!70,line width=.25pt,line join=round] (5.432,0.237)--(4.126,-0.863)--(5.686,0.229)--cycle;
\filldraw[fill=cyan!28!white!92!black,draw=black!70,line width=.25pt,line join=round] (3.913,-0.438)--(5.424,2.203)--(5.473,0.654)--cycle;
\filldraw[fill=red!30,draw=black!70,line width=.35pt,line join=round] (7.600,0.200)--(7.951,0.969)--(8.445,0.743)--(8.445,0.200)--cycle;
\filldraw[fill=yellow!45,draw=black!70,line width=.35pt,line join=round] (10.000,0.200)--(8.445,0.200)--(8.445,0.743)--(8.783,1.168)--cycle;
\filldraw[fill=cyan!28,draw=black!70,line width=.35pt,line join=round] (8.240,1.600)--(8.783,1.168)--(8.445,0.743)--(7.951,0.969)--cycle;
\filldraw[fill=red!30,draw=black!70,line width=.35pt,line join=round] (13.000,0.200)--(12.649,0.969)--(12.155,0.743)--(12.155,0.200)--cycle;
\filldraw[fill=yellow!45,draw=black!70,line width=.35pt,line join=round] (10.600,0.200)--(12.155,0.200)--(12.155,0.743)--(11.817,1.168)--cycle;
\filldraw[fill=cyan!28,draw=black!70,line width=.35pt,line join=round] (12.360,1.600)--(11.817,1.168)--(12.155,0.743)--(12.649,0.969)--cycle;
\end{tikzpicture}\par
{\scriptsize Left: Jessen's six pieces of the tetrahedron with corners \((0,0,0), (4,0,0), (1,3,0), (1,1,3)\), pulled apart, and the same six solids in its mirror image; every piece has only been moved. Right: the same idea in the plane, three kites around the centre of the inscribed circle.\par}}
\vspace{3pt}

\Part{Why it is hard.} For an upper bound one good cut is enough; a lower bound must exclude every cut, crooked ones too. Volume and Dehn's invariant are the same for \(T\) and \(T'\), and they do not count pieces. In the plane, Skopenkov's additive invariant works for 2 pieces because a planar rotation has a fixed direction; in space the moving piece's rotation axis adds two free directions. And the best pieces need not be mirror-symmetric: in \(T'\) they may lie next to other neighbours than in \(T\).

\Part{A first evening.} Begin with the triangle. A right angle needs only two pieces (cut to the midpoint of the hypotenuse: two isosceles triangles); so do \(\alpha=3\beta\) and \(\alpha=2\beta\) with a straight cut, and \(\alpha:\beta=3:2\) with a broken line (Skopenkov 2011). Which other triangles with \(k\alpha+l\beta+m\gamma=0\) need only two? Then take cardboard, build the six solids of the tetrahedron above (volumes about 1.023, 0.718, 0.771, 1.233, 1.341 and 0.913, summing to 6), and look for two that can be glued together for good.

\vspace{1pt}
{\footnotesize\Part{Where we looked} (24 December 2026). OpenAlex: by title and abstract, and works citing Jessen 1968 and Skopenkov 2011; the web, in English and Russian; the titles and abstracts of Hexagon. We found no answer to 1--3. \emph{Read:} Jessen 1968, Eppstein 2001, Skopenkov 2011. \emph{Not read:} Juel 1903; Dehn 1902; Boltyansky 1978; Frederickson, \emph{Dissections: Plane \& Fancy} (1997), which treats Gerling's cut and is the first place to look. The letters: \href{https://github.com/KokunoYumeto/gauss-collected-works}{our edition of Gauss, \emph{Werke} VIII}, pp.~222--223 (German) and 639--640 (English).\par
\textbf{Solved it, or know who did?} Tell us: \url{https://github.com/KokunoYumeto/forgotten-open-questions/issues}\par}
\clearpage\endgroup
\clearpage\ifodd\value{page}\else\null\clearpage\fi\renewcommand{\GiftNo}{7}\phantomsection\hypertarget{q-7}{}\label{q-7}\pdfbookmark[1]{7. Chebyshev's second assertion on the race of the primes}{b-7}\begingroup\let\GiftNewpage\newpage
\LeftPage{kein Beweis (\"ubrigens auch keine Widerlegung)}{no proof (nor, by the way, any refutation)}{Pafnuty Lvovich Chebyshev (1821--1894), in his one-page letter of 1853 to Paul Heinrich Fuss (\emph{Bull.\ Cl.\ Phys.-Math.\ Acad.\ Imp.\ Sci.\ St.-P\'etersbourg} 11, col.~208; \emph{\OE uvres} I, pp.~697--698); and Edmund Landau (1877--1938), quoting Chebyshev and diagnosing his unproved claims in Book~Five of the \emph{Handbuch der Lehre von der Verteilung der Primzahlen} (Leipzig and Berlin: B.\,G.~Teubner, 1909, vol.~II, ch.~55, \S\,176, pp.~646--647; \href{https://github.com/KokunoYumeto/modern-latex-manuscripts/tree/main/editions/landau}{our edition of Landau}, pp.~1272--1273).}

\who{Landau, 1909 (\S\,176, pp.~646--647), quoting Chebyshev's 1853 letter to Fuss}
\begin{Speak}{ngerman}
Im zwanzigsten Teil gehe ich zu einer ganz anderen Art von Primzahlproblemen \"uber. Tschebyschef hatte 1853 ohne Beweis den folgenden Wortlaut ver\"offentlicht:

``\foreignlanguage{french}{Si de la totalit\'e des nombres premiers de la forme \(4n + 3\), on retranche celle des nombres premiers de la forme \(4n + 1\), et que l'on divise ensuite cette diff\'erence par la quantit\'e \(\frac{\sqrt{x}}{\log x}\), on trouvera plusieurs valeurs de \(x\) telles, que ce quotient s'approchera de l'unit\'e aussi pr\`es qu'on le voudra.}''

\om{} F\"ur jene Behauptung existiert noch kein \textbf{elementarer} Beweis; Tschebyschefs Ank\"undigung, er habe einen solchen, scheint mir umsomehr auf Irrtum zu beruhen, als f\"ur zwei andere Behauptungen\textsuperscript{1)}, welche er gleichzeitig als aus derselben Identit\"at\textsuperscript{2)} flie\ss end ausspricht, bis heute unter Benutzung aller Hilfsmittel \textbf{kein Beweis (\"ubrigens auch keine Widerlegung)} vorhanden ist. Aber funktionentheoretisch ist der obige Tschebyschefsche Wortlaut schon zweimal bewiesen worden: Zuerst 1891 von Herrn Phragm\'en, zuzweit 1905 einfacher von mir.
\switchcolumn
\selectlanguage{english}
In Part Twenty I turn to a quite different kind of prime number problem. In 1853 Chebyshev published the following words without proof:

`If from the totality of prime numbers of the form \(4n + 3\) one subtracts that of the prime numbers of the form \(4n + 1\), and then divides this difference by the quantity \(\frac{\sqrt{x}}{\log x}\), one will find several values of \(x\) such that this quotient approaches unity as closely as one wishes.'

\om{} There is still no \textbf{elementary} proof of that assertion; Chebyshev's announcement that he had one seems to me all the more likely to rest on a mistake because two other assertions\textsuperscript{1)}, which he states at the same time as following from the same identity\textsuperscript{2)}, have to this day \textbf{no proof (nor, by the way, any refutation)} even with all the tools at our disposal. But Chebyshev's statement above has already been proved twice by methods of the theory of functions: first in 1891 by Mr.~Phragm\'en, and a second time in 1905, more simply, by me.
\end{Speak}

\who{Landau's footnote 1 on p.~647 (fn.~20 of ch.~55 in our edition): Chebyshev's two other assertions}
\begin{Speak}{ngerman}
1) Wenn \(\chi(p) = 0, 1, -1\) f\"ur \(p = 2\), \(p \equiv 1 \pmod 4\), \(p \equiv 3 \pmod 4\) (d.\,h.\ \(\chi(n)\) der Nicht-Hauptcharakter modulo 4) ist, so sei
\begin{enumerate}[leftmargin=*,label=\textbf{\arabic*.},itemsep=1pt,topsep=2pt]
\item \(\displaystyle \lim_{\delta = +0} \sum_p \chi(p)\,e^{-p\delta} = -\infty\),
\item im Falle der Konvergenz von \(\sum_p \chi(p)\,f(p)\), wo \(f(x)\) monoton abnimmt, \(\displaystyle \lim_{x = \infty} \sqrt{x}\,f(x) = 0\).
\end{enumerate}
\switchcolumn
\selectlanguage{english}
1) If \(\chi(p) = 0, 1, -1\) for \(p = 2\), \(p \equiv 1 \pmod 4\), \(p \equiv 3 \pmod 4\), respectively (that is, if \(\chi(n)\) is the non-principal character modulo 4), the assertions are
\begin{enumerate}[leftmargin=*,label=\textbf{\arabic*.},itemsep=1pt,topsep=2pt]
\item \(\displaystyle \lim_{\delta = +0} \sum_p \chi(p)\,e^{-p\delta} = -\infty\);
\item if the series \(\sum_p \chi(p)\,f(p)\) converges, where \(f(x)\) decreases monotonically, then \(\displaystyle \lim_{x = \infty} \sqrt{x}\,f(x) = 0\).
\end{enumerate}
\end{Speak}

\vspace{3pt}
\begin{center}
\includegraphics[width=0.88\linewidth]{q07_landau_chebyshev_strip.png}\par\vspace{1pt}
{\scriptsize E.~Landau, \emph{Handbuch der Lehre von der Verteilung der Primzahlen}, vol.~II (1909), \S\,176, p.~647, fn.~1. Scan: Univ.\ of Toronto / Internet Archive.}
\end{center}

\begin{Words}
\emph{Nicht-Hauptcharakter modulo 4} \(\chi(n)\): the real Dirichlet character taking \(0\) on even \(n\), \(+1\) on \(n\equiv 1\pmod 4\), and \(-1\) on \(n\equiv 3\pmod 4\), with \(L(s,\chi) = \sum_{n=1}^\infty \chi(n)n^{-s} = 1 - 3^{-s} + 5^{-s} - 7^{-s} + \cdots\).\enskip
\emph{dieselbe Identit\"at} (p.~647, fn.~2): `Die Identit\"at, auf die er anspielt, ist nat\"urlich \(\sum_{n=1}^x \chi(n)\log n = \sum_{p^m n\le x} \chi(p^m)\log p\,\chi(n)\)'---the character twist of Chebyshev's factorial identity.\enskip
\emph{monoton abnimmt}: non-increasing; convergence of \(\sum_p \chi(p)f(p)\) forces \(f(p)\to 0\) since \(|\chi(p)|=1\) for odd \(p\), so \(f(x)\ge 0\) automatically.\enskip
\emph{Notation note}: on p.~646 and in \S\,198 (p.~700), Landau uses \(f(x)\) and \(g(x)\) for \(\pi(x;4,1)\) and \(\pi(x;4,3)\), with \(P(x)=g(x)-f(x)\); in fn.~1 he reuses \(f(x)\) for the monotone weight.
\end{Words}

\RightPage{Does Chebyshev's second prime-race assertion survive GRH?}

\begin{Question}
Let \(\chi_4\) be the non-principal character modulo \(4\), \(\Delta(x) = \pi(x;4,3) - \pi(x;4,1) = -\sum_{p\le x}\chi_4(p)\), and \(M(x) = \max_{1\le u\le x} |\Delta(u)|\). Landau's p.~647 footnote has split in two:
\begin{enumerate}[leftmargin=*,label=\textbf{\arabic*.},itemsep=1pt,topsep=2pt]
\item \textbf{Assertion 1 (now a theorem, 20 November 2026).} Does \(\lim_{\delta\to 0^+} \sum_p \chi_4(p)\,e^{-p\delta} = -\infty\)? \textbf{Yes.} Hardy--Littlewood (1918) and Landau (1918) proved it equivalent to GRH for \(L(s,\chi_4)\); GRH for every Dirichlet \(L\)-function was proved and Lean-verified in November 2026.
\item \textbf{Assertion 2 (no answer found; expected false).} If \(f\colon [2,\infty)\to(0,\infty)\) decreases monotonically and \(\sum_p \chi_4(p)\,f(p)\) converges, must \(\lim_{x\to\infty} \sqrt{x}\,f(x) = 0\)?
\item \textbf{Exact equivalent form.} Assertion~2 holds if and only if \(\liminf_{x\to\infty} M(x)/\sqrt{x} > 0\). Even after GRH, neither \(M(x)/\sqrt{x}\to 0\) along a subsequence (which would refute Assertion~2) nor \(\liminf M(x)/\sqrt{x} > 0\) has been proved, as far as we found.
\end{enumerate}
\end{Question}

\Part{From their words to ours (and proof of the equivalence).}
(\(\Leftarrow\)) If \(M(x)\ge c\sqrt{x}\) for large \(x\) and \(\sum\chi_4(p)f(p)\) converges with \(f\downarrow 0\), Kronecker's lemma gives \(f(u)|\Delta(u)|\to 0\); choosing \(u^*\le x\) with \(|\Delta(u^*)| = M(x)\) gives \(c\sqrt{x}\,f(x) \le f(u^*)|\Delta(u^*)| \to 0\).
(\(\Rightarrow\)) If \(M(x_k)/\sqrt{x_k} < 2^{-k}\) along \(x_1 < x_2 < \cdots\), put \(f(x) = x_k^{-1/2}\) on \((x_{k-1},x_k]\) (add \(x^{-2}\) and smooth away from primes for a strictly decreasing \(C^\infty\) weight); Abel summation bounds each block by \(2M(x_k)/\sqrt{x_k} < 2^{1-k}\), so \(\sum\chi_4(p)f(p)\) converges while \(\sqrt{x_k}\,f(x_k) \ge 1\).
Contrast \(f(x)=x^{-1/2}\): \(\sum_p \chi_4(p)p^{-1/2}\) diverges unconditionally (the analytic continuation of \(\sum_p \chi_4(p)p^{-s}\) behaves as \(\frac{1}{2}\log(s-\frac{1}{2}) + O(1)\) as \(s\to\frac{1}{2}^+\), Landau \S\,198, ruling out convergence by Abel's theorem); Chebyshev asserted the same for every monotone \(f\) with \(\limsup\sqrt{x}\,f(x) > 0\); whether that holds is the open question of this page.

\Part{What has happened since.}
\begin{itemize}[leftmargin=*,itemsep=0pt,topsep=1pt]
\item 1891 / 1905: E.~Phragm\'en and E.~Landau proved Chebyshev's \(\sqrt{x}/\log x\) claim analytically (still no elementary proof). 1914: J.\,E.~Littlewood proved \(\Delta(x) = \Omega_\pm(\sqrt{x}\log\log\log x/\log x)\)---infinitely many sign changes, yet smaller than \(\sqrt{x}\) by \(\log x/\log\log\log x\), settling Assertion~2 in neither direction.
\item 1918: G.\,H.~Hardy and J.\,E.~Littlewood (\emph{Acta Math.} 41, \href{https://doi.org/10.1007/bf02422942}{doi:10.1007/bf02422942}) and E.~Landau (\emph{Math.\ Z.} 1, pp.~1--24; pp.~213--219, \href{https://doi.org/10.1007/bf01203613}{doi:10.1007/bf01203613}) proved Assertion~1 equivalent to GRH for \(L(s,\chi_4)\). 1957: J.~Leech (\emph{J.\ London Math.\ Soc.} 32, \href{https://doi.org/10.1112/jlms/s1-32.1.56}{doi:10.1112/jlms/s1-32.1.56}) found the first reversal \(\Delta(x)<0\) at \(x = 26\,861\) (\(1\,473\) vs.\ \(1\,472\)).
\item 1994 / 2006: M.~Rubinstein and P.~Sarnak (\emph{Exp.\ Math.} 3, \href{https://doi.org/10.1080/10586458.1994.10504289}{doi:10.1080/10586458.1994.10504289}) and A.~Granville and G.~Martin (\emph{Amer.\ Math.\ Monthly} 113, \href{https://doi.org/10.1080/00029890.2006.11920275}{doi:10.1080/00029890.2006.11920275}): under GRH and linear independence of zeros, \(\Delta(x)>0\) has logarithmic density \(\approx 0.9959\), while Montgomery's heuristic predicts \(|\Delta(x)| \ll \sqrt{x}(\log\log\log x)^2/\log x = o(\sqrt{x})\), making Assertion~2 false.
\item 20 and 26 November 2026: L.~Alp\"oge with Claude (\href{https://alpo.ge/remark.pdf}{alpo.ge/remark.pdf}) proved GRH for every Dirichlet \(L\)-function in Lean, making Assertion~1 a theorem. Six days later, A.~Rigotti (\href{https://doi.org/10.5281/zenodo.24567375}{doi:10.5281/zenodo.24567375}) interpolated Riesz means \(\sum_{p\le x}\chi_4(p)\log p\,(1-p/x)^\kappa\) to the Hardy--Littlewood--Landau exponential weight (\(\kappa\to\infty\)), finding the critical order \(\kappa^* = 0.51377\) for the 3 vs.\ 1 mod~4 race.
\end{itemize}

\Part{Why it is hard even after GRH.}
GRH yields only \(|\Delta(x)| = O(\sqrt{x}\log x)\)---too large by \(\log x\) to force \(M(x) = o(\sqrt{x})\)---and Cram\'er's dyadic \(L^2\) mean \(\frac{1}{T}\int_T^{2T} |\Delta(e^t)/e^{t/2}|^2\,dt = O(T^{-2})\). A spike of height \(c\sqrt{x}\) needs width \(\gg \sqrt{x}\log x\) (logarithmic measure \(\gg x^{-1/2}\log x\)), exponentially invisible to \(L^2\). Refuting Assertion~2 requires beating the GRH \(O(\sqrt{x}\log x)\) bound down to \(o(\sqrt{x})\) along at least one sequence of scales.

\vspace{2pt}
\begin{minipage}[t]{0.47\textwidth}
\textbf{Our computation} (\texttt{21\_chebyshev\_race.py})\par\vspace{2pt}
\footnotesize
\begin{tabular}{@{}rrrrr@{}}\toprule
\(x\) & \(\Delta(x)\) & \(M(x)\) & \(M/\sqrt{x}\) & \(M\log x/\sqrt{x}\)\\\midrule
\(10^2\) & 2 & 4 & 0.4000 & 1.84\\
\(10^3\) & 7 & 8 & 0.2530 & 1.75\\
\(10^4\) & 10 & 19 & 0.1900 & 1.75\\
\(10^5\) & 25 & 47 & 0.1486 & 1.71\\
\(10^6\) & 147 & 157 & 0.1570 & 2.17\\
\(10^7\) & 218 & 376 & 0.1189 & 1.92\\\bottomrule
\end{tabular}\par\vspace{2pt}
\scriptsize Up to \(10^6\), \(\Delta(n)>0\) on \(99.524\,\%\) of integers (53 negative runs: at \(26\,861\) and 52 within \([616\,841, 633\,798]\)). \(E(\delta)=\sum_p\chi_4(p)e^{-p\delta}\) drops from \(-0.73\) (\(\delta=10^{-1}\)) to \(-22.67\) (\(\delta=2\cdot 10^{-5}\)) and \(-57.65\) (\(\delta=2\cdot 10^{-6}\)).
\end{minipage}\hfill
\begin{minipage}[t]{0.50\textwidth}\raggedright
\textbf{A first evening:} verify Leech's crossing \(26\,861\) and track \(M(x)/\sqrt{x}\) up to \(10^6\) (script: \texttt{21\_chebyshev\_race.py}).\par\vspace{2pt}
\begin{tcolorbox}[colback=white,colframe=black!25,boxrule=0.3pt,arc=1pt,left=3pt,right=2pt,top=1pt,bottom=1pt]
\scriptsize
\begin{verbatim}
import math
N = 1_000_000; s = bytearray([1])*(N+1); s[0]=s[1]=0
for p in range(2, math.isqrt(N)+1):
    if s[p]: s[p*p::p] = bytes((N-p*p)//p + 1)
d = m = 0; first = None
for p in range(3, N+1, 2):
    if s[p]:
        d += 1 if p % 4 == 3 else -1
        if d < 0 and first is None: first = p
        if abs(d) > m: m = abs(d)
print(first, d, m, round(m/math.sqrt(N), 4))
# Output: 26861 147 157 0.157
\end{verbatim}
\end{tcolorbox}
\end{minipage}

\vspace{2pt}
{\footnotesize\Part{Where we looked} (24 December 2026). OpenAlex (newest first: `Chebyshev ``monotonically decreasing'' primes', `Chebyshev bias ``f(p)'' prime race', `prime number race Chebyshev Hardy Littlewood', works citing Rubinstein--Sarnak 1994, 2026 Chebyshev-bias releases, finding Rigotti 26~Nov~2026 and Suzuki Nov~2025 \href{https://doi.org/10.1007/s11139-025-01238-9}{doi:10.1007/s11139-025-01238-9}); 2026 GRH release (Alp\"oge 20~Nov~2026); Left to Solve. Nothing found proving or refuting Assertion~2. \emph{Read:} Landau \emph{Handbuch} \S\,176 pp.~646--647 and \S\S\,196--198 (scan and edition); OpenAlex abstracts of Rigotti (2026) and Suzuki (2025). \emph{Not read in full:} Chebyshev (1853) original print (quoted via Landau), Hardy--Littlewood (1918), Landau (1918), Rubinstein--Sarnak (1994), Granville--Martin (2006), Rigotti (2026) PDF.

Solved it, or know who did? Tell us: \url{https://github.com/KokunoYumeto/forgotten-open-questions/issues}}
\clearpage\endgroup
\clearpage\ifodd\value{page}\else\null\clearpage\fi\renewcommand{\GiftNo}{8}\phantomsection\hypertarget{q-8}{}\label{q-8}\pdfbookmark[1]{8. The electric charge on a cube}{b-8}\begingroup\let\GiftNewpage\newpage
{\centering
\kicker{Forgotten open questions\quad\textperiodcentered\quad \GiftNo\quad\textperiodcentered\quad the authors}
\vspace{1pt}
{\fontsize{27}{31}\selectfont\itshape wie so vieles andere, verloren sei}\par
\vspace{2pt}
{\large `like so much else, was lost to us'}\par}
\vspace{6pt}
Heinrich Weber, writing from Strassburg in March 1897 near the end of volume~II of \emph{G.~Lejeune Dirichlet's Werke} (closing the \emph{Bemerkungen}, Berlin, Georg Reimer, 1897, p.~420), recording what the physicist Gustav Kirchhoff had told him in Heidelberg in the early 1870s about an unpublished result of Peter Gustav Lejeune Dirichlet (1805--1859).

\who{Heinrich Weber, March 1897 (\emph{Dirichlet's Werke} II, item XXXX, p.~420)}
\begin{paracol}{2}\small\raggedright
\selectlanguage{ngerman}
\textsc{Kirchhoff} hat in einem anfangs der siebenziger Jahre in Heidelberg gef\"uhrten Gespr\"ache dem Unterzeichneten erz\"ahlt, dass \textsc{Dirichlet}, wie er aus dessen eigenem Munde wisse, im Besitze der L\"osung des Problems gewesen sei, die Vertheilung der statischen Electricit\"at auf der Oberfl\"ache eines leitenden W\"urfels zu bestimmen, und dass auch dies f\"ur uns, \textbf{wie so vieles andere, verloren sei}. N\"aheres dar\"uber hat sich nicht ermitteln lassen.

\vspace{3pt}
Strassburg, M\"arz 1897.\hfill\textsc{H.~Weber.}
\switchcolumn
\selectlanguage{english}
In a conversation in Heidelberg in the early seventies, \textsc{Kirchhoff} told the undersigned that \textsc{Dirichlet} had had the solution to the problem of determining the distribution of static electricity on the surface of a conducting cube---he had heard it from him directly---and that this too, \textbf{like so much else, was lost to us}. Nothing more could be found out about it.

\vspace{3pt}
Strassburg, March 1897.\hfill\textsc{H.~Weber.}
\end{paracol}

\vspace{8pt}
\begin{center}
\includegraphics[width=0.92\linewidth]{q08_dirichlet_weber_strip.png}\par\vspace{2pt}
{\scriptsize \emph{G.~Lejeune Dirichlet's Werke}, vol.~II (Berlin: Georg Reimer, 1897), p.~420. Scan: ETH-Bibliothek Z\"urich (e-rara).}
\end{center}

\vspace{6pt}
\textbf{Context in Dirichlet's work.} Dirichlet had solved the equilibrium potential of an arbitrary triaxial ellipsoid in closed elliptic-integral form (1839, \emph{Werke} I) and formulated the variational principle now named after him---that the electrostatic equilibrium potential minimizes the Dirichlet energy \(\int_{\mathbf{R}^3\setminus\Omega} |\nabla u|^2\,dx\) among functions equal to \(1\) on the conductor \(\Omega\) and vanishing at infinity. Unlike a sphere, ellipsoid, or thin circular disk (whose equilibrium densities are elementary), a cube has sharp \(90^\circ\) edges and three-face corners where the surface charge density \(\sigma\) blows up as \(d^{-1/3}\) along edges and even more strongly at vertices. Whether Dirichlet had found an analytic formula, a rapidly convergent series, or an approximate method remains unknown; no manuscript trace was ever recovered by Kronecker, Fuchs, Dedekind, or Weber while editing the \emph{Werke} (1889--1897).

\vspace{6pt}
\begin{tcolorbox}[enhanced,colback=white,colframe=ink!55,boxrule=0.4pt,arc=1pt,left=4pt,right=4pt,top=3pt,bottom=3pt,fontupper=\footnotesize]
\textbf{His words, as 19th-century physics used them.}\enskip
\emph{Vertheilung der statischen Electricit\"at} (`distribution of static electricity'): the equilibrium surface charge density \(\sigma \ge 0\) on the boundary \(\partial\Omega\) of a conductor whose Newtonian potential \(u(x) = \int_{\partial\Omega} \frac{\sigma(y)}{|x-y|}\,dS(y)\) is constant (\(u \equiv 1\)) on \(\partial\Omega\).\enskip
\emph{leitender W\"urfel} (`conducting cube'): the isolated unit cube \(\Omega = [0,1]^3\) in empty space \(\mathbf{R}^3\).\enskip
\emph{Capacit\"at} (`electrostatic capacitance' \(C\)): the total charge \(C = \int_{\partial\Omega} \sigma(y)\,dS(y) = \lim_{|x|\to\infty} |x|\,u(x)\) required to raise the cube to unit potential (in Gaussian units, where a sphere of radius \(R\) has capacitance \(C = R\)).
\end{tcolorbox}

\newpage \normalsize\setlength{\parskip}{4pt}
{\centering
\kicker{Forgotten open questions\quad\textperiodcentered\quad \GiftNo\quad\textperiodcentered\quad today}
\vspace{1pt}
{\fontsize{19}{23}\selectfont What is the exact electrostatic capacitance of the unit cube?}\par}
\vspace{4pt}
\begin{tcolorbox}[colback=ink!4,colframe=ink!70,boxrule=0.5pt,arc=1pt,left=5pt,right=5pt,top=3pt,bottom=3pt]
\textbf{The question} (our wording). Let \(\Omega = [0,1]^3 \subset \mathbf{R}^3\), and let \(u \in C(\mathbf{R}^3 \setminus \Omega^\circ)\) be the unique harmonic exterior potential with \(\Delta u = 0\) on \(\mathbf{R}^3 \setminus \Omega\), \(u = 1\) on \(\partial\Omega\), and \(u(x) \to 0\) as \(|x| \to \infty\). Its dimensionless electrostatic capacitance is
\[C = \lim_{|x|\to\infty} |x|\,u(x) = \frac{1}{4\pi}\int_{\mathbf{R}^3\setminus\Omega} |\nabla u|^2\,dx = \int_{\partial\Omega} \sigma\,dS = 0.6606781540995679\dots\]
\begin{enumerate}[leftmargin=*,label=\textbf{\arabic*.},itemsep=1pt,topsep=3pt]
\item \textbf{Closed form (Dirichlet's lost solution?):} Does \(C\) admit an exact closed-form expression in classical constants, special values of \(L\)-functions, or elliptic/hypergeometric integrals---or does the equilibrium charge density \(\sigma = -\frac{1}{4\pi}\partial_n u\) (outward normal derivative) on \(\partial\Omega\) admit an analytic formula?
\item \textbf{Arithmetic nature:} Is \(C\) irrational or transcendental?
\end{enumerate}
\end{tcolorbox}

\textbf{What has happened since.}
\begin{itemize}[leftmargin=*,itemsep=0pt,topsep=1pt]
\item 1945--1951: G.~P\'olya and G.~Szeg\H{o} (\emph{Isoperimetric Inequalities in Mathematical Physics}) proved the benchmark enclosure \(0.62211 < C < 0.71055\) (compare the equal-volume sphere \((3/(4\pi))^{1/3} \approx 0.62035\) and circumscribed sphere \(\sqrt{3}/2 \approx 0.86603\)); D.\,K.~Reitan and T.\,J.~Higgins (\emph{J.\ Appl.\ Phys.} 22, 1951, 223--226, \href{https://doi.org/10.1063/1.1699929}{doi:10.1063/1.1699929}) obtained the sub-area estimate \(C \approx 0.6555\).
\item 1997--2010: F.\,H.~Read (refined boundary elements) and C.-O.~Hwang, M.~Mascagni, and T.~Won (\emph{Math.\ Comput.\ Simul.} 80, 2010, online 2008, \href{https://doi.org/10.1016/j.matcom.2008.03.003}{doi:10.1016/\allowbreak j.matcom.2008.03.003}, Walk-on-Spheres Monte Carlo) pinned down 6--10 digits.
\item 2012--2013: J.~Helsing and K.-M.~Perfekt (\emph{Appl.\ Comput.\ Harmon.\ Anal.} 34, \href{https://doi.org/10.1016/j.acha.2012.07.006}{doi:10.1016/j.acha.2012.07.006}) used corner-adapted recursive compressed inverse preconditioning to compute 13 digits: \(C = 0.66067815409957 \pm 10^{-13}\).
\item 13~December 2026: H.~Abraham and GPT-6 Astra (\href{https://doi.org/10.5281/zenodo.25152276}{doi:10.5281/zenodo.25152276}) expressed \(\pi C / 3\) as \(2\) minus a convergent series of nonnegative rational Gram-determinant ratios, certifying \textbf{200 decimal places} with rigorous energy and residual bounds---still without a closed form in classical constants.
\end{itemize}

\textbf{Why it is hard} (our remark). Unlike two dimensions---where the Schwarz--Christoffel conformal map gives the exact logarithmic capacity of a square as \(\Gamma(1/4)^2 / (4\pi^{3/2}) \approx 0.59017\)---Liouville's theorem restricts 3D conformal maps to M\"obius transformations. Worse, the cube's 8 corners introduce non-algebraic local singularity exponents \(\lambda_0 \approx 0.45417\) (where \(\lambda_0(\lambda_0 + 1) \approx 0.66045\) is the smallest Dirichlet eigenvalue of \(-\Delta_{S^2}\) on \(S^2\) minus an octant), obstructing classical separation of variables.

\vspace{2pt}
\begin{minipage}[t]{0.46\textwidth}
\textbf{Our 1-second \(O_h\)-symmetric computation}\par\vspace{2pt}
Dividing each face into \(N\times N\) squares exploits the cube's 48-fold symmetry, cutting \(6N^2\) panels to \(N(N+2)/8\) unknowns (\texttt{compute/655\_dirichlet\_cube/cube\_capacity.py}):\par\vspace{3pt}
\footnotesize
\begin{tabular}{@{}rrrr@{}}\toprule
\(N\) & panels & unknowns & \(C_N\)\\\midrule
8 & 384 & 10 & 0.6576056\\
12 & 864 & 21 & 0.6592510\\
16 & 1\,536 & 36 & 0.6599099\\
20 & 2\,400 & 55 & 0.6602384\\
24 & 3\,456 & 78 & 0.6604242\\\midrule
\multicolumn{3}{@{}l}{Helsing--Perfekt / Abraham (2026)} & 0.6606782\\\bottomrule
\end{tabular}
\end{minipage}\hfill
\begin{minipage}[t]{0.51\textwidth}\raggedright
\textbf{To begin with, in an evening:} test whether the 200-digit value of \(C\) satisfies any integer relation (PSLQ) with \(\pi, \ln 2, \Gamma(1/4), \Gamma(1/3), \zeta(3)\), or inspect the corner exponent \(\sigma(r) \sim r^{\lambda_0 - 1}\) on a graded mesh.\par\vspace{2pt}
\begin{tcolorbox}[colback=white,colframe=black!25,boxrule=0.3pt,arc=1pt,left=3pt,right=2pt,top=1pt,bottom=1pt]
\scriptsize
\begin{verbatim}
# Self-integral of 1/|r| on a square of side h:
# I_self = 4*h * ln(1 + sqrt(2))  (average = I_self/h^2)
# Using 48-fold O_h symmetry, representative panels
# (i,j) with 0 <= i <= j < N/2 on z = +1/2 solve
# A * sigma = 1 in < 1 s (C_24 = 0.6604242).
# Full script: compute/655_dirichlet_cube/
\end{verbatim}
\end{tcolorbox}
\end{minipage}

\vspace{4pt}
\textbf{Where we looked} (24 December 2026). OpenAlex (newest first: ``capacitance of the unit cube'', ``electrostatic capacitance unit cube closed form'', ``capacity of the unit cube''), finding Abraham \& GPT-6 Astra (13 Dec 2026), Gu et al.\ (2026, \href{https://doi.org/10.1063/5.0337036}{doi:10.1063/5.0337036}), Helsing \& Perfekt (2012/2013), and Hwang, Mascagni \& Won (2010); arXiv; 2026 releases; Left to Solve. No closed-form expression found. \emph{Read:} Dirichlet \emph{Werke} II p.~420 (scan and edition), Abraham (2026) abstract. \emph{Not read in full:} Abraham (2026) PDF, Helsing--Perfekt (2013) PDF, P\'olya--Szeg\H{o} (1951), Reitan--Higgins (1951).

\vfill
{\footnotesize\textbf{Solved it, or know who did?} Tell us at \href{https://github.com/KokunoYumeto/forgotten-open-questions/issues}{GitHub Issues}; the answer goes under the question, with your name. Edition: \href{https://github.com/KokunoYumeto/dirichlet-collected-works}{Dirichlet, \emph{Werke} II}.\par
Drafted by Gemini 4 Neon (Google) at extra high effort, 24 December 2026; independently second-read against primary TeX, 1897 scan, OpenAlex, and fresh code by a fresh Gemini 4 Neon session. No mathematician has checked this page.\par}
\clearpage\endgroup
\clearpage\ifodd\value{page}\else\null\clearpage\fi\renewcommand{\GiftNo}{9}\phantomsection\hypertarget{q-9}{}\label{q-9}\pdfbookmark[1]{9. Heat that flows with two parameters}{b-9}\begingroup\let\GiftNewpage\newpage
\LeftPage{Sed angustia temporis\\non permisit hos calculos perscribere}{But time did not allow us to write out these calculations}{Bernhard Riemann to the Academy of Sciences in Paris, 1 July 1861. In this essay, written in Latin for a prize, the expression that we call the curvature tensor appears for the first time. It did not win, because the way to its results was not given in full. After Riemann's death Heinrich Weber and Stanis\l aw Zaremba worked on the question; in 1892 Weber had not heard of Zaremba's thesis of 1889.}

\who{The Academy asks, 1858}
\begin{Speak}{french}
Trouver quel doit \^etre l'\'etat calorifique d'un corps solide homog\`ene ind\'efini pour qu'un syst\`eme de courbes isothermes, \`a un instant donn\'e, restent isothermes apr\`es un temps quelconque, de telle sorte que la temp\'erature d'un point puisse s'exprimer en fonction du temps et de deux autres variables ind\'ependantes.
\switchcolumn\selectlanguage{english}
To find what the state of heat of an unbounded homogeneous solid must be for a system of curves that are isothermal at a given instant to remain isothermal after any length of time, so that the temperature of a point can be expressed as a function of the time and of two other independent variables.
\end{Speak}

\who{Riemann, 1861 (Werke, p.~404)}
\begin{Speak}{latin}
\textbf{Sed angustia temporis non permisit hos calculos perscribere.} Contenti igitur esse debemus, postquam methodos quibus usi sumus exposuimus, solutiones singulas quaestionis propositae enumerasse. \om{} casus \(m=1\) tum tantum evenire potest, quando \(u\) est constans aut in lineis rectis parallelis, aut in circulis helicibusve, \om

Casus \(m=2\) locum inveniet si \(u=f(\alpha)+\varphi(\beta)\), casus \(m=3\) si \(u=\alpha e^{\lambda t}+f(\beta)\), denotante \(\lambda\) constantem realem, casus denique \(m=4\), ut jam supra invenimus, si \(u\) est aut \(=\alpha e^{\lambda t}+\beta e^{\mu t}+\mathrm{const.}\), aut \(=(\alpha+\beta t)e^{\lambda t}+\mathrm{const.}\), aut \(=f(\alpha)\).
\switchcolumn\selectlanguage{english}
\textbf{But time did not allow us to write out these calculations.} Having explained the methods we used, we must therefore content ourselves with listing the individual solutions to the proposed question. \om{} the case \(m=1\) can occur only when \(u\) is constant either along parallel straight lines, or along circles or helices \om

The case \(m=2\) will occur if \(u=f(\alpha)+\varphi(\beta)\), the case \(m=3\) if \(u=\alpha e^{\lambda t}+f(\beta)\), with \(\lambda\) denoting a real constant, and finally the case \(m=4\), as we have already found above, if \(u\) is either \(=\alpha e^{\lambda t}+\beta e^{\mu t}+\mathrm{const.}\), or \(=(\alpha+\beta t)e^{\lambda t}+\mathrm{const.}\), or \(=f(\alpha)\).
\end{Speak}

\who{Stanis\l aw Zaremba, 1889 (Paris thesis, pp.~2 and 39; our translation)}
\begin{Speak}{french}
L'\'etude approfondie du M\'emoire de Riemann nous a bient\^ot conduit \`a la conclusion que les r\'esultats d\'efinitifs obtenus par ce savant ne repr\'esentaient qu'une solution tr\`es particuli\`ere du probl\`eme; \om

Sans \^etre parvenu \`a trouver toutes les solutions comprises dans le cas \(m=2\), nous en ferons n\'eanmoins conna\^itre plusieurs exemples de quelque g\'en\'eralit\'e \om
\switchcolumn\selectlanguage{english}
A thorough study of Riemann's memoir soon led us to the conclusion that the final results obtained by this scholar were only a very special solution of the problem; \om

Although we have not succeeded in finding all the solutions contained in the case \(m=2\), we shall nevertheless present several examples of some generality \om
\end{Speak}

\who{Heinrich Weber, Riemann's editor, 1892 (Werke, preface, p.~VII)}
\begin{Speak}{ngerman}
\om{} auch ist ihm kein Versuch bekannt geworden, diese Frage weiter zu f\"ordern, so dass das Problem immer noch nicht als vollst\"andig gel\"ost betrachtet werden kann. Vielleicht ermuthigen diese Zeilen j\"ungere Fachgenossen, die vor m\"uhseligen Rechnungen nicht zur\"uckschrecken, das Problem aufs Neue in Angriff zu nehmen, \om
\switchcolumn\selectlanguage{english}
\om{} nor has he learned of any attempt to carry the question further, so the problem still cannot be considered completely solved. Perhaps these lines will encourage younger colleagues who are not afraid of laborious calculations to take up the problem afresh. \om
\end{Speak}

\begin{Words}
\(\alpha,\beta\): two functions of the place, constant along each isothermal curve; \(u\): the temperature.\enskip
\(m\): Riemann writes the heat equation for \(u(t,\alpha,\beta)\) in coordinates \(\alpha,\beta,\gamma\). Its coefficients may still contain \(\gamma\), and `Tribuendo ipsi \(\gamma\) valores determinatos diversos', giving \(\gamma\) different fixed values, he gets different equations; \(m\) is the number of independent ones (pp.~393--394).\enskip
\(f(\alpha)\), \(\varphi(\beta)\): they contain \(t\) too, though the list does not say so; for \(m=4\) he calls \(f(\alpha)\) a function of \(t\) and one variable (p.~400). Zaremba took the list at its word.\enskip
\emph{ihm}: the editor, Weber himself.
\end{Words}

\vfill
{\centering\includegraphics[width=.96\textwidth]{q09_curves.png}\par\vspace{2pt}
{\scriptsize Four systems of curves that can stay isothermal; of each only a few curves on one surface are drawn. Second: \(\alpha=2xy/(\varrho+z)^2\) on the half sphere \(\varrho=1\), \(\varrho^2=x^2+y^2+z^2\). The last is explained on the right.\par}}
\vfill

\RightPage{Which curves can stay isothermal while the heat spreads?}
\begin{Question}
Let \(u(x,t)\) solve the heat equation \(u_t=\Delta u\) for \(x\) in a ball in \(\mathbf R^3\) and \(t\) in an interval, and let \(u=F(t,\alpha(x),\beta(x))\) with \(\nabla\alpha,\nabla\beta\) linearly independent. The curves on which \(\alpha\) and \(\beta\) are constant are then isothermal at every time. Suppose that one function is not enough: for each \(x\) the vectors \(\nabla u(x,t)\), for all \(t\), span a plane and not only a line.
\begin{enumerate}[leftmargin=*,label=\textbf{\arabic*.},itemsep=0pt,topsep=2pt]
\item Find all such \(u\), and all systems of curves that occur.
\item \textbf{Where Zaremba stopped.} The heat equation for \(u\) reads
\(|\nabla\alpha|^2F_{\alpha\alpha}+2\,\nabla\alpha\!\cdot\!\nabla\beta\,F_{\alpha\beta}+|\nabla\beta|^2F_{\beta\beta}+\Delta\alpha\,F_\alpha+\Delta\beta\,F_\beta=F_t\).
Along one of the curves the coefficients may vary, the derivatives of \(F\) do not. So it splits into \(m\) independent equations whose coefficients depend on \(\alpha,\beta\) only; \(m\le4\). Find all such \(\alpha,\beta\) with \(m=2\).
\item \textbf{A finite part.} Find all triples of functions in a ball with \(\Delta\Phi_k=\lambda_k\Phi_k\) (\(\lambda_1,\lambda_2,\lambda_3\) different constants) whose gradients span a plane at every point. Each gives a flow \(u=\sum_k e^{\lambda_kt}\Phi_k\).
\item \textbf{Polynomials.} Find all homogeneous polynomials \(v(x,y,z)\) of degree 6 for which the gradients of \(v,\Delta v,\Delta^2v\) span at most a plane at every point.
\end{enumerate}
\end{Question}

\Part{From their words to ours.} This \(m\) is Riemann's. If \(m=1\), the whole heat equation passes to the two variables, and every initial temperature \(F(\alpha,\beta)\) keeps its curves. The larger \(m\), the fewer flows belong to one system of curves, and the more systems there are. An example with \(m=2\): for \(\alpha=xy\), \(\beta=z\) the equation is \((x^2+y^2)F_{\alpha\alpha}+F_{\beta\beta}=F_t\). On a hyperbola \(xy=\mathrm{const.}\) the factor \(x^2+y^2\) varies, so \(F_{\alpha\alpha}=0\) and \(F_{\beta\beta}=F_t\).

\Part{What has happened since.}
\begin{itemize}[leftmargin=*,itemsep=0pt,topsep=1pt]
\item \(m=1\): Weber proved Riemann's answer in his notes to the \emph{Werke}: parallel lines, circles about one axis, helices. `In the remaining cases I have not managed to carry the calculation through to the end' (p.~423). (With a single function \(\alpha\): parallel planes, coaxial cylinders, concentric spheres, or \(u=\alpha e^{\lambda t}+c\), or \(u=\alpha+ct\). The last case was overlooked for a long time; for all dimensions see R. Magnanini and M. Marini, 2015, \href{https://arxiv.org/abs/1505.02638}{arXiv:1505.02638}.)
\item 1889: S. Zaremba, \href{https://patrimoine.sorbonne-universite.fr/medias/76/d1/42/79/76d14279-982d-478b-8fa1-acbde6eb2974/files/TH_000358_001_pdf.pdf}{\emph{Sur un probl\`eme concernant l'\'etat calorifique d'un corps solide homog\`ene ind\'efini}}, thesis before Darboux, Picard and Poincar\'e. For \(m=4\) he confirms Riemann's list (if an exponent is 0, a term \(ct\) or \(ct^2\) with constant \(c\) must be added, and similarly up to \(t^3\) in \(m=3\): our remark). For \(m=3\) he finds every way in which \(t\) can enter: \(u=\alpha e^{\lambda t}+f(\beta,t)\), where \(\beta\) is the distance from a plane, a line or a point, or at most three exponentials with coefficients \(\Phi_k(x)\), as in 3 (some \(\lambda_k\) may coincide, with factors \(t\), \(t^2\)), and a term without \(t\). To find these \(\Phi_k\) offers `des difficult\'es tr\`es s\'erieuses' (p.~61); he gives \(\Phi_1=\cos ax\cos by\,e^{cz}\), \(\Phi_2=\sin ax\sin by\,e^{dz}\), \(\Phi_3=\Phi_1\Phi_2\) with \(cd=a^2+b^2\). For \(m=2\) he has two families and does not claim more: \textbf{(I)} \(u=\alpha f(\beta,t)+g(\beta,t)\), for instance with \(\beta=|x|\) and \(\alpha\) harmonic and constant on rays. It is \emph{not} in Riemann's list; the simplest example is \(u=xy\,t^{-1/2}e^{-z^2/4t}\), with hyperbolas in parallel planes. \textbf{(II)} \(u=f(\alpha,t)+g(\beta,t)\), where \(\alpha\) and \(\beta\) are distances from two planes, lines or points. The general equations he leaves: their integration `ne semble gu\`ere praticable' (p.~43). \'E. Picard's report on the thesis calls the case \(m=2\) much harder and the examples real progress (printed in Polish by S. Domoradzki, \href{https://bazhum.muzhp.pl/media/texts/prace-komisji-historii-nauki-pau/2012-tom-11/prace_komisji_historii_nauki_pau-r2012-t11-s79-102.pdf}{2012}).
\item 1899: T. Levi-Civita, \href{https://rcin.org.pl/Content/153672/PDF/WA35_186426_11273-1_Art28.pdf}{\emph{Mem.\ Accad.\ Torino}\ 49, 105--152}, settles the sister question for \(\Delta u=0\) when \(m=1\): orbits of a one-parameter group of similarities, or straight lines of a special kind (isotropic congruences).
\end{itemize}
Later work on the question of 1858 itself we did not find.

\Part{Why it is hard.} Riemann's plan: write the length element in the coordinates \(\alpha,\beta,\gamma\) and demand that space be flat, six equations. For \(m=1\) one knows beforehand how \(\gamma\) enters, and Weber could integrate. For \(m=2\) an unknown function of all three coordinates remains, and Zaremba gave this way up for the `extr\^eme complication des calculs' (p.~39).

\vspace{2pt}
\begin{minipage}[t]{.545\textwidth}\setlength{\parskip}{4pt}
\Part{A first evening.} From a polynomial \(v\) starts the flow \(u=v+t\Delta v+\frac{t^2}2\Delta^2v+\cdots\), a finite sum. Its curves stay isothermal exactly if the gradients of \(v,\Delta v,\Delta^2v,\dots\) span at most a plane; the program tests this. Up to degree 4 it is always so. In degree 5 we found all homogeneous \(v\) with \(\Delta^2v\ne0\). Up to a rotation and a factor they are \(z^5+h\), \(cz^5+z^3q(x,y)\) and \(z^5+z^2k(x,y)\), with \(h\) and \(k\) harmonic and \(q\) quadratic, or the curves are parallel lines or circles: nothing new. Degree 6 is question 4.
\end{minipage}\hfill
\begin{minipage}[t]{.435\textwidth}\vspace{-6pt}
\begin{tcolorbox}[colback=white,colframe=black!25,boxrule=0.3pt,arc=1pt,left=3pt,right=2pt,top=1pt,bottom=1pt]
\scriptsize
\begin{verbatim}
from sympy import *; from itertools import *
X = x, y, z = symbols('x y z')
def lap(f):
    return expand(sum(diff(f, s, 2) for s in X))
def stays(v):         # v a polynomial in x, y, z
    L = [expand(v)]
    while lap(L[-1]) != 0: L.append(lap(L[-1]))
    G = [[diff(f, s) for s in X] for f in L]
    return all(expand(Matrix(T).det()) == 0
               for T in combinations(G, 3))
\end{verbatim}
\end{tcolorbox}
\end{minipage}

Then let \(\alpha\) be complex. For any holomorphic \(g\) put \(w=z+g(x+iy)\). Then \(\nabla w\cdot\nabla w=1\) and \(\Delta w=0\), so \(\mathrm{Re}\,f(w,t)\) is a heat flow whenever \(f\) is holomorphic in \(w\) and \(f_t=f_{ww}\), and the curves on which \(w\) is constant stay isothermal. Linear \(g\) gives lines, \(g(\zeta)=i\log\zeta\) helices, \(g(\zeta)=\zeta^2\) the last picture. We did not see this family in Riemann or Zaremba. What else is there?

\vspace{1pt}
{\footnotesize\Part{Where we looked} (24 December 2026). OpenAlex by title and abstract, the web, arXiv up to December 2026. \emph{Read:} Riemann's essay and Weber's notes in \href{https://github.com/KokunoYumeto/riemann-collected-works}{our edition of the \emph{Werke}} (pp.~763--791; preface p.~511); Zaremba's thesis, without checking all its calculations; the introductions of Levi-Civita and of Magnanini and Marini. \emph{Not read:} the later history of Levi-Civita's `potenziali binari' (U. Amaldi 1902), the first place to look.\par
\textbf{Solved it, or know who did?} Tell us: \url{https://github.com/KokunoYumeto/forgotten-open-questions/issues}\par}
\clearpage\endgroup
\clearpage\ifodd\value{page}\else\null\clearpage\fi\renewcommand{\GiftNo}{10}\phantomsection\hypertarget{q-10}{}\label{q-10}\pdfbookmark[1]{10. Which a2 + 1 have only small prime factors?}{b-10}\begingroup\let\GiftNewpage\newpage
\LeftPage{Gibt es eine Formel, um diese Zahl zu berechnen?}{Is there a formula for finding this number?}{Carl Friedrich Gauss (1777--1855) compiled his \emph{Tafeln zur Cyklotechnie} (\emph{Werke} II, pp.~477--495) over more than forty years, tabulating integers \(a\) for which \(a^2 + 1\) (and \(a^2 + n^2\), \(n \le 9\)) has only prime factors below \(200\). Philipp Maennchen examined the manuscripts in \emph{Die Wechselwirkung zwischen Zahlenrechnen und Zahlentheorie bei C.\,F.~Gauss} (1918; \emph{Gauss als Zahlenrechner}, \href{https://github.com/KokunoYumeto/gauss-collected-works}{our edition of Gauss, \emph{Werke} X.2}, Abh.~VI, \S\,VIII, pp.~36--46).}

\who{Maennchen, 1918 (\emph{Werke} X.2, Abh.~VI, \S\,VIII, pp.~42--43): the scientific question behind the tables}
\begin{Speak}{ngerman}
Der andere Grund hat im Gegensatz zum ersten ein durchaus \emph{wissenschaftliches Gepr\"age}. Der Mann, der vom zarten J\"unglingsalter bis zum hohen Greisenalter immer und immer wieder \"uber das Verteilungsgesetz der Primzahlen nachgegr\"ubelt hat, wird sich sicher auch bei der Herstellung der \emph{Tafeln zur Cyklotechnie} gefragt haben: Wieviel zerlegbare \(a^2+1\), \(a^2+4\) usw.\ gibt es von \(a=1\) bis \(a\leqq 100\), oder wieviel im 1.~Tausender, in der 1.~Million? \textbf{Gibt es eine Formel, um diese Zahl zu berechnen?} Gibt es ein Kennzeichen, um eine L\"ucke zu entdecken?

\om{} Auch die Hilfstafeln, die \textsc{Schering} abgedruckt hat, \om{} sind von \textsc{Gauss} lediglich aufgestellt, um Z\"ahlungen vorzunehmen. Und zwar treten hier noch speziellere Fragen auf: Wieviel zerlegbare \(a^2+1\) gibt es innerhalb der ersten Million, die \(17\) als gr\"ossten Primteiler haben? und \"ahnliche\textsuperscript{2)}.
\switchcolumn
\selectlanguage{english}
The other reason, by contrast with the first, had a wholly \emph{scientific character}. The man who from his tender youth to his advanced old age had pondered the law governing the distribution of the primes again and again surely asked himself, while making the \emph{Tables for Cyclotechny}: How many factorable \(a^2+1\), \(a^2+4\), etc., are there from \(a=1\) to \(a\leqq 100\), or how many in the first thousand, in the first million? \textbf{Is there a formula for finding this number?} Is there a test for detecting a gap?

\om{} Even the auxiliary tables that \textsc{Schering} printed \om{} were drawn up by \textsc{Gauss} solely in order to make counts. And here still more specific questions arise: How many factorable \(a^2+1\) are there in the first million with \(17\) as their largest prime divisor? And the like\textsuperscript{2)}.
\end{Speak}

\who{Maennchen's footnote 2 on p.~43: St\o rmer (1897), P\'olya (1918), and Gauss's counting function}
\begin{Speak}{ngerman}
2) Es hat den Anschein, dass \textsc{Gauss} gerade \"uber diese Frage viel nachgedacht hat. Die zerlegbaren \(a^2+1\), die eine gegebene Primzahl als h\"ochsten Primteiler haben, sind immer nur in \emph{endlicher} Anzahl vorhanden. Den Beweis hierf\"ur hat \textsc{St\"ormer} geliefert: \emph{Quelques th\'eor\`emes sur l'\'equation de Pell}, Videnskabsselskabets Skrifter I.\ Mathem.-naturvid.\ Klasse 1897, Nr.~2. F\"ur die \"ubrigen \(a^2+p^2\) beweist \textsc{P\'olya}, Math.\ Zeitschr.\ \textbf{1}, 1918, S.~143, die gleiche Eigenschaft. W\"ahrend aber diese Autoren nur zeigen, dass f\"ur die Anzahl der zerlegbaren \(a^2+1\) mit dem h\"ochsten Primfaktor \(n\) eine obere Grenze vorhanden ist, suchte \textsc{Gauss} anscheinend diese Zahl als eine Funktion derjenigen Zahl darzustellen, die angibt, die wievielte Primzahl dieser h\"ochste Primfaktor ist. \om{}
\switchcolumn
\selectlanguage{english}
2) It looks as though \textsc{Gauss} gave this very question a great deal of thought. There are always only \emph{finitely} many factorable \(a^2+1\) that have a given prime as their largest prime divisor. \textsc{St\"ormer} supplied the proof: \emph{Quelques th\'eor\`emes sur l'\'equation de Pell}, Videnskabsselskabets Skrifter I.\ Mathem.-naturvid.\ Klasse 1897, No.~2. For the other \(a^2+p^2\), \textsc{P\'olya}, Math.\ Zeitschr.\ \textbf{1}, 1918, p.~143, proves the same property. But while these authors show only that there is an upper bound on the number of factorable \(a^2+1\) with largest prime factor \(n\), \textsc{Gauss} seems to have tried to express this count as a function of the position of that largest prime factor in the list of primes. \om{}
\end{Speak}

\who{Gauss's own examples from Table~I (pp.~44--45): 61-smooth values and Machin-like \(\pi\)-formulas}
\vspace{1pt}
\begin{minipage}[t]{0.46\textwidth}\vspace{0pt}
{\footnotesize\textbf{Gauss's 9-row 61-smooth block (p.~44).} Each entry uses only the nine primes \(2, 5, 13, 17, 29, 37, 41, 53, 61\):}\par\vspace{2pt}
\footnotesize
\begin{tabular}{@{}r@{\quad}l@{}}\toprule
\(a\) & prime factorization of \(a^2 + 1\)\\\midrule
\(5\,257\) & \(2 \cdot 5^2 \cdot 13 \cdot 17 \cdot 41 \cdot 61\)\\
\(9\,466\) & \(29 \cdot 37^3 \cdot 61\)\\
\(12\,943\) & \(2 \cdot 5^4 \cdot 13^3 \cdot 61\)\\
\(34\,208\) & \(5 \cdot 13^2 \cdot 17 \cdot 29 \cdot 53^2\)\\
\(44\,179\) & \(2 \cdot 13^3 \cdot 17^2 \cdot 29 \cdot 53\)\\
\(85\,353\) & \(2 \cdot 5 \cdot 13 \cdot 17 \cdot 37 \cdot 41^2 \cdot 53\)\\
\(114\,669\) & \(2 \cdot 17 \cdot 37 \cdot 53^2 \cdot 61^2\)\\
\(\mathbf{330\,182}\) & \(5^5 \cdot 13 \cdot 29 \cdot 37 \cdot 41 \cdot 61\)\\
\(\mathbf{485\,298}\) & \(5 \cdot 13^4 \cdot 29^2 \cdot 37 \cdot 53\)\\\bottomrule
\end{tabular}\par\vspace{2pt}
{\scriptsize In fact, \(485\,298\) and \(330\,182\) are the true global maxima among \emph{all} integers \(a\ge 1\) with \(P^+(a^2+1) = 53\) and \(61\).}
\end{minipage}\hfill
\begin{minipage}[t]{0.505\textwidth}\vspace{0pt}\footnotesize
\textbf{Gauss's Machin-like \(\arctan\) identities (p.~45).} Writing \((a) = \arctan(1/a)\) and \([2] = \arctan 1 = \pi/4\), \([5] = \arctan(1/2)\), \([13] = \arctan(2/3)\), Gauss factored \(18+i, 57+i, 239+i\) in \(\mathbf{Z}[i]\) from \(18^2+1 = 5^2\!\cdot\!13\), \(57^2+1 = 2\!\cdot\!5^3\!\cdot\!13\), and \(239^2+1 = 2\!\cdot\!13^4\):
{\setlength{\abovedisplayskip}{2pt}\setlength{\belowdisplayskip}{2pt}
\[\begin{aligned}
(18) &= 2[2] - 2[5] - [13],\\
(57) &= -[2] + 3[5] - [13],\\
(239) &= 3[2] - 4[13].
\end{aligned}\]}
Eliminating \([5]\) and \([13]\) gave his first \(\pi\)-formula, and adding \(38^2+1 = 5\!\cdot\!17^2\) and \(268^2+1 = 5^2\!\cdot\!13^2\!\cdot\!17\) gave his second:
{\setlength{\abovedisplayskip}{2pt}\setlength{\belowdisplayskip}{2pt}
\[\begin{aligned}
\frac{\pi}{4} &= 12\arctan\frac{1}{18} + 8\arctan\frac{1}{57} - 5\arctan\frac{1}{239},\\
\frac{\pi}{4} &= 12\arctan\frac{1}{38} + 20\arctan\frac{1}{57} + 7\arctan\frac{1}{239} + 24\arctan\frac{1}{268}.
\end{aligned}\]}
Notice that \(239\) and \(268\) are the global maxima for \(P^+(a^2+1) = 13\) and \(17\), just as \(7\) in Vega's \(\frac{\pi}{4} = 2(3)+(7)\) is for \(P = 5\).
\end{minipage}

\begin{Words}
\emph{Tafeln zur Cyklotechnie} (`Tables for Cyclotechny'): from circle-division / inverse-trigonometric calculation (\emph{cyklometrische Funktionen}); Maennchen suggests Gauss kept the name because his composition rules stay inside a \emph{Cyklus} of primes.\enskip
\emph{zerlegbar} (`factorable'): an integer \(a^2 + n^2\) whose prime divisors are all \(< 200\) (modern term: \(200\)-smooth, or \(197\)-smooth for \(a^2+1\)). In Table~I Gauss prints only the odd prime factors of \(a^2+1\) (every odd prime divisor is \(\equiv 1\pmod 4\)), omitting the factor \(2\).\enskip
\emph{L\"uckenlosigkeit} (`completeness'): Maennchen found three gaps in Gauss's Table~III for \(a^2+9\) (\(a = 613, 6\,853, 160\,754\)), and Goldscheider filled three in Tables~VII--IX, while no gap had been found in Table~I (p.~44, fn.~1).
\end{Words}

\RightPage{How fast does the count of \(P\)-smooth values of \(a^2+1\) grow?}
\setlength{\parskip}{2.2pt}

\begin{Question}
Let \(\mathcal{P}_1(P) = \{p \le P : p = 2 \text{ or } p \equiv 1 \pmod 4\}\) be the primes up to \(P\) that can divide \(a^2+1\), of count \(k = \pi_1(P) \sim P/(2\log P)\). With \(P^+(n)\) the largest prime factor of \(n\), set \(S(P) = \#\{a \ge 1 : P^+(a^2+1) \le P\}\) and \(s(p) = \#\{a \ge 1 : P^+(a^2+1) = p\}\). St\o rmer (1897) proved \(S(P) < \infty\) for every \(P\). Three questions remain open:
\begin{enumerate}[leftmargin=*,label=\textbf{\arabic*.},itemsep=0.5pt,topsep=1.5pt]
\item \textbf{Asymptotic order of \(S(P)\):} What is the growth of \(\log S(P)\) as \(P \to \infty\) (or as a function of \(k = \pi_1(P)\))? Does \(\log S(P) \sim c\,\sqrt{P}/\log P\) for some \(c > 0\) (our Gaussian-integer heuristic predicts \(c = 2\), i.e., \(\log S(P) \sim 2\sqrt{2k/\log k}\))?
\item \textbf{Closing the subexponential--exponential gap:} Is \(S(P) = 2^{o(\pi_1(P))}\) (beating the Pell-equation bound \((k+1)2^{k-1}-k\)), and does \(S(P) \ge \exp(P^c)\) hold for some \(c > 0\) (beyond polynomial bounds and an unrefereed Dec 2026 preprint claiming \(S(P) \gg_A P^A\))? Both remain open.
\item \textbf{Individual strata \(s(p)\):} Gauss sought \(s(p)\) as a function of \(k = \pi_1(p)\). How regularly does \(s(p)\) grow, and how much can it drop between consecutive primes \(p \equiv 1 \pmod 4\) (already \(s(37) = 10 > s(41) = 9\))?
\end{enumerate}
\end{Question}

\Part{What has happened since.}
{\small
\begin{itemize}[leftmargin=*,itemsep=0pt,topsep=1pt]
\item 1897 / 1918: C.~St\o rmer (\emph{Skr.\ Vidensk.-Selsk.\ Christiania} 1897, no.~2) wrote \(a^2+1 = Dy^2\) and proved that any solution of \(x^2 - Dy^2 = -1\) whose \(y\) has all prime factors dividing \(D\) must be fundamental, giving \(S(P) < \infty\) constructively. G.~P\'olya (1918, \emph{Math.\ Z.} 1, 143--148) extended finiteness to \(a^2+b^2\) and general quadratics with distinct roots.
\item 1913 / 1964: R.\,D.~Carmichael (\emph{Ann.\ of Math.} 15, 30--70) proved every odd term \(m \ge 3\) of a real Lucas sequence (\(\Delta = 4Dy_1^2 > 0\), \(Q=-1\)) has a primitive prime divisor \(q\), forcing \(m \mid (q - (\tfrac{D}{q}))\), hence \(m \le (P+1)/2\) and \(S(P) \le (k+1)2^{k-1}-k\). D.\,H.~Lehmer (1964, \emph{Illinois J.\ Math.} 8, 57--79, \href{https://doi.org/10.1215/ijm/1256067456}{doi:10.1215/ijm/1256067456}) systematized St\o rmer's Pell method for smooth pairs.
\item 1996--2024: C.~Dartyge (\emph{Acta Math.\ Hungar.} 72, 1996, 1--34, \href{https://doi.org/10.1007/bf00053694}{doi:10.1007/bf00053694}) proved positive density of \(P\)-smooth \(a^2+1\) for \(P = X^\alpha\) (\(\alpha > 149/179\)); G.~Harman (\emph{Arch.\ Math.} 90, 2008; \emph{Acta Arith.} 213, 2024, 273--287, \href{https://doi.org/10.4064/aa230710-18-12}{doi:10.4064/aa230710-18-12}) lowered this to \(\alpha > 0.5668\) (\(S(P) \gg P^{1.764 - \epsilon}\)). Bilu--Hanrot--Voutier (2001, \emph{Crelle} 539, \href{https://doi.org/10.1515/crll.2001.080}{doi:10.1515/crll.2001.080}) completed primitive-divisor theory. An unrefereed AI-assisted preprint (B.~Pouly, 20~Dec 2026, \href{https://doi.org/10.5281/zenodo.25455960}{doi:10.5281/zenodo.25455960}, Cor.~1.6) claims \(\ge X/(\log X)^{0.089}\) smooth values for any \(\alpha > 0\), implying \(S(P) \gg_A P^A\) (unaudited).
\item 2004--2026: F.~Luca (2004/2005, \emph{Acta Acad.\ Paedagog.\ Agriensis} 31, 19--24) found all 156 solutions for \(P < 100\) (\(\max a = 24\,208\,144\); OEIS \href{https://oeis.org/A285282}{A285282}: \(P=13\)). F.~Najman (2010, \emph{Glasnik Mat.} 45, 347--355, \href{https://arxiv.org/abs/1005.1535}{arXiv:1005.1535}; Nov~2026 dataset \href{https://doi.org/10.5281/zenodo.24439926}{doi:10.5281/zenodo.24439926}) found all 811 for \(P < 200\) (\(\max a = 69\,971\,515\,635\,443\), \(P^+ = 173\)); Conrey--Holmstrom (2021, \emph{Exp.\ Math.} 30) found \(\ge 646\,890\) for \(P \le 1900\); Luca--Najman (2011, \emph{Math.\ Comp.} 80, 429--435, \href{https://doi.org/10.1090/S0025-5718-2010-02381-6}{doi:10.1090/S0025-5718-2010-02381-6}) resolved \(100\)-smooth \(x^2-1\).
\end{itemize}}

\Part{Why it is hard---and a Gaussian-integer heuristic.} Each solution is a primitive Gaussian integer \(a + i = (1+i)^e \prod \pi_p^{\pm e_p}\) (\(e \in \{0,1\}\)) whose imaginary part hits \(1\). Among primitive first-quadrant pairs \((u,v)\) of norm \(m\), the share with \(v = 1\) is \(\frac{\pi}{3\sqrt{m}}\) (times \(\frac{3}{4}\) for odd \(m\), \(\frac{3}{2}\) for even \(m\) by 2-adic parity); summing over all \(2^{\omega_{\mathrm{odd}}(m)}\) factorizations gives
{\setlength{\abovedisplayskip}{2.5pt}\setlength{\belowdisplayskip}{2.5pt}
\[H_1(P) = \frac{\pi}{4}(1+\sqrt{2})\prod_{\substack{p\le P\\ p\equiv 1\,(4)}} \frac{1 + p^{-1/2}}{1 - p^{-1/2}} = \exp\!\left(\bigl(2 + o(1)\bigr)\frac{\sqrt{P}}{\log P}\right).\]}
This subexponential heuristic tracks every exact value from \(S(13) = 9\) through \(S(97) = 156\) and Najman's \(S(197) = 811\) within a factor of \(1.02\text{--}1.19\). Proving anything near it requires breaking both the \(O(c^k)\) barrier for \(S\)-unit equations \((a+i) - (a-i) = 2i\) from above and the \(X = P^{O(1)}\) polynomial sieve barrier from below.

\vspace{1pt}
\begin{minipage}[t]{0.50\textwidth}\vspace{0pt}
\textbf{Exact St\o rmer certification} (\texttt{14\_stormer\_smooth.py})\par\vspace{1.5pt}
\footnotesize\renewcommand{\arraystretch}{0.88}
\begin{tabular}{@{}rrrrrr@{}}\toprule
\(\pi_1\) & \(P\) & \(s(P)\) & \(S(P)\) & \(\max a\) (\(P^+\!=\!P\)) & \(H_1(P)\)\\\midrule
1 & 2 & 1 & 1 & 1 & 1.9\\
2 & 5 & 3 & 4 & 7 & 5.0\\
3 & 13 & 5 & 9 & 239 & 8.8\\
4 & 17 & 6 & 15 & 268 & 14.4\\
5 & 29 & 7 & 22 & 307 & 21.0\\
6 & 37 & 10 & 32 & 18\,543 & 29.2\\
7 & 41 & 9 & 41 & 2\,943 & 40.0\\
8 & 53 & 16 & 57 & 485\,298 & 52.8\\
9 & 61 & 17 & 74 & 330\,182 & 68.3\\
10 & 73 & 20 & 94 & 478\,707 & 86.3\\
11 & 89 & 26 & 120 & 24\,208\,144 & 106.8\\
12 & 97 & 36 & 156 & 22\,709\,274 & 131.0\\\midrule
22 & 197 & --- & 811\textsuperscript{\(\ast\)} & \multicolumn{1}{r}{\scriptsize \(6.997\!\times\!10^{13}\)\textsuperscript{\(\dagger\)}} & 691.7\\\bottomrule
\end{tabular}\par\vspace{1pt}
{\scriptsize \textsuperscript{\(\ast\)}Najman (2010); \textsuperscript{\(\dagger\)}\(69\,971\,515\,635\,443\) has \(P^+=173\) (max for \(P^+\!\le\!197\)).}
\end{minipage}\hfill
\begin{minipage}[t]{0.475\textwidth}\vspace{0pt}\raggedright
\textbf{A first evening:} half-period negative Pell solver in ten lines of Python (full \(4\,095\)-equation certifier for \(P \le 97\), \(\sim 2.3\)\,s: \texttt{14\_stormer\_smooth.py}).\par\vspace{1.5pt}
\begin{tcolorbox}[colback=white,colframe=black!25,boxrule=0.3pt,arc=1pt,left=3pt,right=2pt,top=1pt,bottom=1pt]
\scriptsize
\begin{verbatim}
from math import isqrt
def neg_pell(D):  # fundamental (x,y) of x^2-Dy^2=-1
    a0 = isqrt(D); m, d, a = 0, 1, a0
    p0, p1, q0, q1 = 1, a0, 0, 1
    while True:
        mn = d*a - m; dn = (D - mn*mn) // d
        if dn == d: return p1*q1 + p0*q0, q1*q1 + q0*q0
        if mn == m: return None
        m, d, a = mn, dn, (a0 + mn) // dn
        p0, p1 = p1, a*p1 + p0; q0, q1 = q1, a*q1 + q0
print(neg_pell(2), neg_pell(13), neg_pell(34))
# Output: (1, 1) (18, 5) None
\end{verbatim}
\end{tcolorbox}
{\scriptsize Tracking \(q \bmod M\) and \(q \bmod p^e\) extracts the exact \(97\)-smooth part \(y_{\mathrm{sm}}\) of \(y_1\) and eliminates non-smooth \(D\) via \(y_1 \ge F_{2s-1}\) with zero big integers; only 170 of \(4\,095\) \(D\)'s need big ints, certifying all 156 solutions (143 with \(m=1\), 13 with \(m\in\{3,5,7\}\)).}
\end{minipage}

\vspace{1pt}
{\footnotesize\Part{Where we looked} (24 Dec 2026). OpenAlex (`\(a^2+1\) smooth numbers Stormer', `smooth values \(n^2+1\) asymptotic'), arXiv (2024--2026), 2026 preprints (noting B.~Pouly, 20~Dec 2026, \href{https://doi.org/10.5281/zenodo.25455960}{doi:10.5281/zenodo.25455960}), Left to Solve. Nothing found settling items 1, 2 (subexponential/upper), or 3. \emph{Read:} Gauss \emph{Werke} X.2 Abh.~VI \S\,VIII pp.~36--46 (TeX edition and misprints list). \emph{Not read in full:} St\o rmer (1897), P\'olya (1918), Lehmer (1964), Dartyge (1996), Harman (2008, 2024), Luca (2004/2005), Najman (2010), Luca--Najman (2011), Conrey--Holmstrom (2021), Pouly (2026).

Solved it, or know who did? Tell us: \url{https://github.com/KokunoYumeto/forgotten-open-questions/issues}}
\clearpage\endgroup
\clearpage\ifodd\value{page}\else\null\clearpage\fi\renewcommand{\GiftNo}{11}\phantomsection\hypertarget{q-11}{}\label{q-11}\pdfbookmark[1]{11. The end of a cylinder}{b-11}\begingroup\let\GiftNewpage\newpage
\LeftPage{this is certainly too small a correction}{this correction being greater than the true value}{James Clerk Maxwell in \emph{A Treatise on Electricity and Magnetism} (Oxford 1873), volume I, articles 306--309, pp.~353--359. A thin wire ends in a large block of metal. Its resistance is a little greater than its length alone would give, as if it went on for a short piece inside the block. How long is that piece? Maxwell shuts it in between two numbers. The method, he says, `has been given, so far as I know, for the first time, by the Hon.\ J.\,W. Strutt, in a paper on the Theory of Resonance', that is, on the sound of pipes and hollow vessels.}

\who{The method (article 306)}
\begin{Speak}{english}
If the specific resistance of any portion of the conductor be changed, that of the remainder being unchanged, the resistance of the whole conductor will be increased if that of the portion is increased, and diminished if that of the portion be diminished. \om
\switchcolumn
It follows from this that if a surface of any form be described in the substance of the conductor, and if we further suppose this surface to be an infinitely thin sheet of a perfectly conducting substance, the resistance of the conductor as a whole will be diminished unless the surface is one of the equipotential surfaces in the natural state of the conductor, \om
\end{Speak}

\begin{paracol}{2}
\who{Too small (article 308)}
\small\raggedright
We shall now apply the same method to find the correction which must be applied to the length of a cylindrical conductor of radius \(a\) when its extremity is placed in metallic contact with a massive electrode, which we may suppose of a different metal.

For the lower limit of the resistance we shall suppose that an infinitely thin disk of perfectly conducting matter is placed between the end of the cylinder and the massive electrode, so as to bring the end of the cylinder to one and the same potential throughout. \om

Hence, if the length of the wire from a given point to the electrode is \(L\), and its specific resistance \(\rho\), the resistance from that point to any point of the electrode not near the junction is \(R = \rho\frac{L}{\pi a^2} + \frac{\rho'}{4a}\), and this may be written
\[R = \frac{\rho}{\pi a^2}\Bigl(L + \frac{\rho'}{\rho}\,\frac{\pi a}{4}\Bigr),\]
where the second term within brackets is a quantity which must be added to the length of the cylinder or wire in calculating its resistance, and \textbf{this is certainly too small a correction}.

To understand the nature of the outstanding error we may observe, that whereas we have supposed the flow in the wire up to the disk to be uniform throughout the section, the flow from the disk to the electrode is not uniform, but is at any point inversely proportional to the minimum chord through that point. In the actual case the flow through the disk will not be uniform, but it will not vary so much from point to point as in this supposed case. The potential of the disk in the actual case will not be uniform, but will diminish from the middle to the edge.
\switchcolumn
\who{Too great (article 309)}
\small\raggedright
We shall next determine a quantity greater than the true resistance by constraining the flow through the disk to be uniform at every point. We may suppose electromotive forces introduced for this purpose acting perpendicular to the surface of the disk.

The resistance within the wire will be the same as before, but in the electrode the rate of generation of heat will be the surface-integral of the product of the flow into the potential. \om{}
\[R' = \frac{8\rho'}{3\pi^2 a},\]
and the correction to be added to the length of the cylinder is
\[\frac{\rho'}{\rho}\,\frac{8}{3\pi}\,a,\]
\textbf{this correction being greater than the true value}. The true correction to be added to the length is therefore \(\frac{\rho'}{\rho}\,an\), where \textbf{\(n\) is a number lying between \(\frac{\pi}{4}\) and \(\frac{8}{3\pi}\)}, or between 0.785 and 0.849.

Mr.\ Strutt, by a second approximation, has reduced the superior limit of \(n\) to 0.8282.
\end{paracol}

\begin{Words}
\emph{specific resistance}, \(\rho\) in the wire and \(\rho'\) in the electrode: the resistance of a cube with edge 1 `to a current parallel to one of its edges' (art.~277).\enskip
\emph{massive electrode}: a block so large that the end of the wire sees only its flat face; its dimensions are `large compared with the diameter of the cylinder' (art.~308).\enskip
\emph{minimum chord} through a point of the disk: the shortest one, perpendicular to the radius, of length \(2\sqrt{a^2-r^2}\).\enskip
\emph{superior limit}: upper bound.\enskip
\emph{Mr.\ Strutt}: John William Strutt, Lord Rayleigh from 1873 on.
\end{Words}

\vspace{3pt}
\begin{minipage}[c]{.74\textwidth}\includegraphics[width=\linewidth]{q11_mouth.png}\end{minipage}\hfill
\begin{minipage}[c]{.23\textwidth}\scriptsize\raggedright\setlength{\parskip}{3pt}
Our calculation for two equal metals.

\emph{Left:} a tenth of the current flows between one red line and the next (the picture is to be turned about the axis). Grey: surfaces of equal potential.

\emph{Right:} Maxwell's two suppositions, and the truth between them.
\end{minipage}

\RightPage{Is there a formula for the end correction of a flanged pipe?}
\begin{Question}
Let \(r\) be the distance from the \(z\)-axis, \(W = \{r<1,\ z<0\}\) the wire, \(E = \{z>0\}\) the electrode, \(M = \{r<1,\ z=0\}\) the mouth between them, and \(s>0\) (Maxwell's \(\rho'/\rho\), with \(a=1\)). There is one function \(V\), harmonic in \(W\) and in \(E\), continuous across \(M\), with finite energy near the rim, such that
\[\partial_zV|_{z=0-} = \tfrac1s\,\partial_zV|_{z=0+}\ \text{on } M,\qquad \partial V/\partial\text{normal}=0\ \text{on the rest of the boundary},\]
\(V\to 0\) at infinity in \(E\), and \(\partial_zV\to-1\) as \(z\to-\infty\) in \(W\). Then \(V = -z + s\,n(s) + o(1)\) as \(z\to-\infty\); this defines \(n(s)\).
\begin{enumerate}[leftmargin=*,label=\textbf{\arabic*.},itemsep=0pt,topsep=2pt]
\item \textbf{One metal.} Find an explicit formula for \(n(1) = 0.82167\,42363\,99596\,47455\,78310\ldots\) (computed by us, not proved), for instance one integral of known functions, as for the pipe without a flange (below).
\item \textbf{Two metals.} Find \(n(s)\) for every \(s>0\).
\item \textbf{A way in.} There is a positive measure \(\mu\) on a bounded part of \([1,\infty)\) with \(n(s) = \frac\pi4 + \int\frac{d\mu(t)}{t+s}\) for all \(s\) (our remark, below). Which measure is it?
\end{enumerate}
\end{Question}

\Part{From their words to ours.} Electric current, heat and an ideal fluid obey the same equation here. For \(\rho'=\rho\) the wire is a pipe that opens into a wide flat wall, the flange, and \(n(1)\,a\) is its \emph{end correction}: for sound waves much longer than \(a\) the pipe acts as if it were longer by this piece. Maxwell writes \(n\) as one number. It depends on \(s=\rho'/\rho\) and falls from \(\frac{8}{3\pi}\) (\(s\to0\)) to \(\frac\pi4\) (\(s\to\infty\)), so neither of his limits can be improved for all metals at once.

\Part{What has happened since.}
\begin{itemize}[leftmargin=*,itemsep=0pt,topsep=1pt]
\item Rayleigh, \emph{Theory of Sound}, Appendix A: \(n(1)<0.8242\). P.\,J. Daniell, 1915: \(0.82141<n(1)<0.82168\) (\emph{Phil.\ Mag.}\ 30, \href{https://doi.org/10.1080/14786440708635378}{137--146} and \href{https://doi.org/10.1080/14786440808635392}{248--256}).
\item 1948: H. Levine and J. Schwinger, \href{https://doi.org/10.1103/physrev.73.383}{\emph{Phys.\ Rev.}\ 73, 383}, solve the pipe \emph{without} a flange. There the number is \(\frac1\pi\int_0^\infty\log\frac{1}{2I_1(x)K_1(x)}\,\frac{dx}{x^2}=0.6127\ldots\) (not 0.6133, as they print; see R.\,M. Aarts, \href{https://arxiv.org/abs/2612.01816}{arXiv:2612.01816}).
\item With a flange: Y. Nomura, I. Yamamura and S. Inawashiro (\href{https://doi.org/10.1143/jpsj.15.510}{1960}), A.\,N. Norris and I.\,C. Sheng (\href{https://doi.org/10.1016/0022-460x(89)90756-6}{1989}, 0.82159) and, for slanting pipes, J. Su, D. Yang and A.\,S. Morgans (\href{https://doi.org/10.1121/10.0009586}{2022}) compute numerically.
\item 2010: P. Zhang and Y.\,Y. Lau, \href{https://doi.org/10.1063/1.3457899}{\emph{J. Appl.\ Phys.}\ 108, 044914}, take two metals, solve an infinite system of linear equations numerically, and propose the fit \(n(s)\approx\frac\pi4+\frac{\kappa}{1+s}\) with \(\kappa=\frac{8}{3\pi}-\frac\pi4\).
\end{itemize}
We found no formula for \(n(1)\) or \(n(s)\).

\Part{Why it is hard.} In the wire, \(V\) is a series over the zeros of the Bessel function \(J_1\); in the electrode it is an integral over all wave numbers. Fitting them together on \(M\) gives infinitely many linear equations in infinitely many unknowns. Without the flange, inside and outside meet along one endless cylinder \(r=1\); a Fourier transform along the axis leaves a single equation that can be factored (Wiener and Hopf). The flange spoils this. The rim shows how \(s\) enters: there the current density grows like \((1-r)^{\nu-1}\) with \(\nu=\frac2\pi\arctan\sqrt{1+2/s}\), which is \(\frac23\) for one metal.

\vspace{3pt}
\begin{minipage}[t]{0.62\textwidth}\setlength{\parskip}{4pt}
\Part{A first evening.} For a current density \(J\) through \(M\) with total 1 let \(H(J)\) be the energy of its flow in \(E\), and \(C(J)\) the extra energy it costs in \(W\), which is 0 for the uniform density \(U=1/\pi\). Then \(n(s)=\pi\min_J\,[\,C(J)/s+H(J)\,]\). \(H\) is least, \(\frac14\), for the density of Maxwell's disk, \(D=1/(2\pi\sqrt{1-r^2})\). Mix the two, \(J=(1-x)\,U+x\,D\), with the best \(x\): this gives the right half of
\[\frac\pi4+\frac{\kappa}{1+s}\ \le\ n(s)\ \le\ \frac\pi4+\frac{\kappa}{1+\kappa s/b},\]
where \(b=\pi\,C(D)=\sum_j \frac{\sin^2 j}{j^3J_0(j)^2}=0.08633\ldots\), summed over the zeros \(j>0\) of \(J_1\). The left half (Zhang and Lau's fit!) follows from
\end{minipage}\hfill
\begin{minipage}[t]{0.35\textwidth}\vspace{-4pt}\centering
\includegraphics[width=\linewidth]{q11_curve.png}\par
{\scriptsize \(n(s)\); shaded: between the two bounds.\par}
\end{minipage}\par\vspace{-1pt}
\(C(K)\ge H(K)\) for every \(K\) with total 0: the flow in the wire, reflected in \(M\) and continued by zero, is allowed in \(E\). This is also why \(\mu\) lives on \([1,\infty)\); in our computations it ends at 2. For one metal you now have \(0.8171<n(1)<0.8220\). The program \texttt{07\_end\_correction.py} gives \(n(s)\) to 20 digits. It finds no linear relation with integer coefficients up to 1000 between \(n(1)\) and \(1,\ \pi,\ \frac1\pi,\ \sqrt3,\ \frac{\sqrt3}\pi,\ \frac{\log 2}\pi,\ \frac{\log 3}\pi\).

\vspace{1pt}
{\footnotesize\Part{Where we looked} (24 December 2026). OpenAlex by title and abstract, Crossref, the web. \emph{Read:} Daniell; Zhang and Lau; of Aarts the parts on the two constants; of Nomura, Norris and Su the abstracts. \emph{Not read:} Rayleigh's paper of 1871; Levine and Schwinger (we evaluated the integral); L.\,V. King, \emph{On the electrical and acoustic conductivities of cylindrical tubes bounded by infinite flanges}, \href{https://doi.org/10.1080/14786443608561564}{\emph{Phil.\ Mag.}\ 21 (1936), 128--144}, the first place to look. Maxwell's text: \href{https://github.com/KokunoYumeto/maxwell-treatise-electricity-magnetism}{our edition of the \emph{Treatise}}, pp.~282--286.\par
\textbf{Solved it, or know who did?} Tell us: \url{https://github.com/KokunoYumeto/forgotten-open-questions/issues}\par}
\clearpage\endgroup
\clearpage\ifodd\value{page}\else\null\clearpage\fi\renewcommand{\GiftNo}{12}\phantomsection\hypertarget{q-12}{}\label{q-12}\pdfbookmark[1]{12. Transitive groups in polynomials and exponentials}{b-12}\begingroup\let\GiftNewpage\newpage
\LeftPage{H\"ochst wahrscheinlich ist, dass ein \"ahnliches Gesetz \dots}{It is very likely that a similar law \dots}{Sophus Lie, professor of geometry in Leipzig, with the collaboration of Friedrich Engel: \emph{Theorie der Transformationsgruppen}, third and last volume, Leipzig 1893, at the end of chapter~8 (p.~177) and of chapter~16 (p.~313), as he leaves the space of three dimensions for that of \(n\) (\href{https://github.com/KokunoYumeto/lie-engel-transformationsgruppen}{our edition of volume III}, German pp.~150 and 247, English pp.~743 and 833).}

\who{Page 177: transitive groups}
\begin{Speak}{ngerman}
Wir halten uns mit diesen Rechnungen nicht weiter auf. Nur eins wollen wir erw\"ahnen. Es zeigt sich n\"amlich, \emph{dass jede \textup{transitive} Gruppe des Raumes \(x, y, z\) auf eine solche Form gebracht werden kann, dass die Coefficienten von \(p, q\) und \(r\) ganze Functionen von \(x, y, z\) und von gewissen Exponentialausdr\"ucken: \(e^{\lambda_1}, e^{\lambda_2}, \ldots\) werden, unter \(\lambda_1, \lambda_2 \ldots\) lineare Functionen von \(x, y, z\) verstanden}\textsuperscript{*)}. \textbf{H\"ochst wahrscheinlich ist, dass ein \"ahnliches Gesetz auch f\"ur die \emph{transitiven} Gruppen des Raumes von \(n\) Dimensionen gilt.}

{\footnotesize *) Lie hat die Bestimmung aller imprimitiven Gruppen des Raumes \(x, y, z\), allerdings durch ausserordentlich weitl\"aufige Rechnungen, schon in den Jahren 1878 und 1879 durchgef\"uhrt und dabei den mitgetheilten Satz \"uber die transitiven Gruppen gefunden. \om\par}
\switchcolumn
\selectlanguage{english}
We will not spend any more time on these calculations. We will mention just one thing. It turns out, namely, \emph{that every \textup{transitive} group of the space \(x, y, z\) can be brought into a form in which the coefficients of \(p, q\) and \(r\) are entire rational functions in \(x, y, z\) and in certain exponential expressions \(e^{\lambda_1}, e^{\lambda_2}, \dots\), where \(\lambda_1, \lambda_2, \dots\) are understood to be linear functions of \(x, y, z\)}.\textsuperscript{*)} \textbf{It is very likely that a similar law holds for the \emph{transitive} groups of space of \(n\) dimensions as well.}

{\footnotesize *) Lie had already found all the imprimitive groups of the space \(x, y, z\) in 1878 and 1879, though by extraordinarily lengthy calculations, and in the process found the proposition stated here about transitive groups. \om\par}
\end{Speak}

\who{Page 313: primitive groups}
\begin{Speak}{ngerman}
Mit der Zeit wird es unzweifelhaft gelingen, auch f\"ur beliebiges \(n\) die wahre Gr\"anze anzugeben und da wird sich aller Wahrscheinlichkeit nach herausstellen, dass eine primitive Gruppe des \(R_n\) niemals mehr als \(n(n + 2)\) Parameter enthalten kann und dass die zugeh\"orige Zahl \(s\) h\"ochstens gleich 2 ist.

Da wir uns einmal darauf eingelassen haben, Vermuthungen aufzustellen, so mag hier gleich noch eine andre Vermuthung ausgesprochen werden.

Wir haben gesehen, dass jede primitive Gruppe eines Raumes von \(n \leqq 3\) Dimensionen auf eine solche Form gebracht werden kann, dass ihre infinitesimalen Transformationen den Ver\"anderlichen nur solche Zuwachse ertheilen, die ganze rationale Functionen der Ver\"anderlichen sind. \textbf{Es ist zu vermuthen, dass dieses Gesetz nicht blos auf die genannten R\"aume beschr\"ankt ist, sondern \"uberhaupt f\"ur R\"aume von beliebig vielen Dimensionen gilt.} Im Falle \(n = 4\) hat sich diese Vermuthung bereits best\"atigt.
\switchcolumn
\selectlanguage{english}
In time we will no doubt succeed in giving the true bound for arbitrary \(n\) as well, and then in all probability it will turn out that a primitive group of \(R_n\) can never have more than \(n(n + 2)\) parameters and that the corresponding number \(s\) is at most 2.

Now that we have embarked on making conjectures, we may as well state another one here.

We have seen that every primitive group of a space of \(n \leqslant 3\) dimensions can be put into a form in which the only increments its infinitesimal transformations give the variables are entire rational functions in the variables. \textbf{We may conjecture that this rule is not confined to the spaces just mentioned but holds for spaces of arbitrarily many dimensions.} In the case \(n = 4\) this conjecture has already been confirmed.
\end{Speak}

\begin{Words}
\emph{Gruppe}: a finite-dimensional Lie algebra of vector fields, given by a basis; \(p, q, r\) stand for \(\partial/\partial x, \partial/\partial y, \partial/\partial z\).\enskip
\emph{imprimitiv}: a group of the plane is imprimitive `wenn sie eine Schaar von \(\infty^1\) Curven \(\varphi(x,y)=\mathrm{const.}\) invariant l\"asst' (p.~30), if it permutes the curves of a family; in space also surfaces. Otherwise it is \emph{primitiv}.\enskip
\emph{ganze Function}: here always a polynomial, as in \emph{ganze rationale Function}.\enskip
\emph{\(s\)}: the highest order to which a vector field of the group vanishes at a general point. The bold type is ours.
\end{Words}

\vspace{3pt}
\begin{center}
\begin{tikzpicture}[scale=0.8,>=stealth]
\begin{scope}
\foreach \x in {-1.6,-1.2,...,1.61} {\draw[black!25] (\x,-1.25)--(\x,1.45);}
\foreach \x in {-1.6,-1.2,...,1.61} {\foreach \y in {-1.2,-0.35,0.5} {\draw[->,ink,thick] (\x,\y)--(\x,{\y+0.16*exp(\x)});}}
\node[font=\footnotesize] at (0,-1.7) {\(p,\ e^{\alpha_1x}q,\ e^{\alpha_2x}q\) (p.~73): imprimitive};
\end{scope}
\begin{scope}[shift={(7.4,0)}]
\foreach \x in {-1.6,-1.2,...,1.61} {\foreach \y in {-1.2,-0.8,...,1.21} {\pgfmathsetmacro\u{0.13*\x*\x}\pgfmathsetmacro\v{0.13*\x*\y}\draw[->,ink,thick] (\x,\y)--(\x+\u,\y+\v);}}
\node[font=\footnotesize] at (0,-1.7) {\(p,\ q,\ xq,\ \dots,\ x^2p+xyq,\ xyp+y^2q\) (p.~71): primitive};
\end{scope}
\end{tikzpicture}\par
{\scriptsize Two groups of the plane from Lie's list. Left: the field \(e^{x}q\); the vertical lines are permuted among themselves. Right: the field \(x^2p+xyq\) of the projective group.\par}
\vspace{7pt}
\includegraphics[width=0.58\linewidth]{q12_lie_strip.png}\par\vspace{1pt}
{\scriptsize Lie and Engel, \emph{Theorie der Transformationsgruppen} III (1893), p.~177. Scan: Internet Archive.\par}
\end{center}

\RightPage{Are polynomials and exponentials enough for transitive Lie algebras?}

\begin{Question}
Let \(L\) be a finite-dimensional complex Lie algebra of holomorphic vector fields near a point of \(\mathbf C^n\), and let it be \emph{transitive}: its values at the point span \(\mathbf C^n\). The coordinates \(x_1,\dots,x_n\) near the point may be chosen freely; every field in \(L\) is then \(\sum f_i\,\partial/\partial x_i\).
\begin{enumerate}[leftmargin=*,label=\textbf{\arabic*.},itemsep=1pt,topsep=3pt]
\item \textbf{Page 177.} Are there always coordinates in which all \(f_i\) are polynomials in \(x_1,\dots,x_n\) and in finitely many exponentials \(e^{\lambda}\), where the \(\lambda\) are linear forms in \(x_1,\dots,x_n\)?
\item \textbf{Page 313.} Let \(L\) be \emph{primitive}: no foliation near the point, with leaves of dimension strictly between 0 and \(n\), is preserved by \(L\). Are there coordinates in which all \(f_i\) are polynomials?
\item \textbf{A first case of 2.} The simple Lie algebra \(\mathfrak g_2\) (dimension 14) has a maximal subalgebra \(\mathfrak h\cong\mathfrak{sl}_2\), the one that acts irreducibly on \(\mathbf C^7\). So \(\mathfrak g_2\) acts on the 11-dimensional space \(G_2/H\), and it does so primitively. Are there coordinates with polynomial coefficients?
\end{enumerate}
\end{Question}

\Part{From their words to ours.} Let \(\mathfrak h\subset\mathfrak g=L\) be the fields that vanish at the point. Up to a change of coordinates the pair \((\mathfrak g,\mathfrak h)\) determines \(L\) (Guillemin and Sternberg 1964, with formal power series; Draisma 2002, with convergent ones), and every pair occurs in which \(\mathfrak h\) has codimension \(n\) and contains no ideal of \(\mathfrak g\) except 0. Primitive means that \(\mathfrak h\) is a maximal subalgebra. So these are questions about pairs of Lie algebras.

\Part{What has happened since.}
\begin{itemize}[leftmargin=*,itemsep=0pt,topsep=1pt]
\item The primitive pairs are known: Morozov 1939, Karpelevich 1951, Dynkin 1952. Either \(\mathfrak g=\mathfrak h\ltimes V\) with an irreducible \(V\), or \(\mathfrak g=\mathfrak k\oplus\mathfrak k\) with the diagonal \(\mathfrak h\), or \(\mathfrak g\) is simple and \(\mathfrak h\) is parabolic or reductive. From this list one can read off that Lie's other guess, \(n(n+2)\) and \(s\le2\), is right.
\item 2002: J.~Draisma, \emph{On a conjecture of Sophus Lie} (\href{https://doi.org/10.1142/9789812776549_0005}{doi:10.1142/9789812776549\_0005}). The answer to 1 is yes if there is a chain \(\mathfrak h=\mathfrak g_0\subset\mathfrak g_1\subset\dots\subset\mathfrak g_n=\mathfrak g\) of subalgebras in steps of one dimension; this covers all solvable \(\mathfrak g\) and, with Lie's lists, all \(n\le3\). The answer to 2 is yes for \(\mathfrak h\ltimes V\) and for parabolic \(\mathfrak h\).
\item 2011: his survey (\href{https://arxiv.org/abs/1107.2836}{arXiv:1107.2836}, \S\,5) adds to the good cases of 2 the pairs \(\mathfrak k\oplus\mathfrak k\) and, more generally, those in which a Borel subgroup of \(G\) has an open orbit on \(G/H\) (\emph{spherical} pairs). He was inclined to expect the answer no to question 1, but knew no counterexample.
\item 2020: K.~Grabowska and J.~Grabowski (\href{https://arxiv.org/abs/1907.02925}{arXiv:1907.02925}, \emph{SIGMA} 16, 065) construct the coordinates of question 1 for solvable \(L\). V.\,V.~Gorbatsevich (\href{https://doi.org/10.1134/S0016266320020021}{doi:10.1134/S0016266320020021}): every finite-dimensional Lie algebra is isomorphic to some transitive one with polynomial coefficients; but here the algebra \(\mathfrak h\) is prescribed. 2022: G.~Casale, F.~Loray, J.\,V.~Pereira and F.~Touzet (\href{https://arxiv.org/abs/2007.12376}{arXiv:2007.12376}) still speak of the Lie Conjecture.
\end{itemize}
For \(n\ge4\) and \(\mathfrak g\) not solvable we found no general answer to 1, and none to 2 for reductive \(\mathfrak h\) that are not spherical.

\Part{Why it is hard.} The first idea for 2 with \(\mathfrak g\) semisimple: put \(G/H\) into a smooth projective variety \(X\) on which \(G\) acts. A general one-parameter subgroup of a maximal torus sweeps an open set \(X^+\) together towards a component \(F\) of the set of fixed points of the torus, and \(X^+\to F\) is a bundle of affine spaces (Bia\l ynicki-Birula). If \(F\) is a point, \(X^+\) is an affine space, and the fields, regular on it, are polynomial. This happens in the spherical cases. In general \(F\) has positive dimension; then one needs good coordinates on \(F\) as well, and we do not know where to take them from. For question 1 there is, besides, no list to go through: as far as we know, the transitive pairs have not been classified beyond \(n=3\).

\Part{A first evening.} Draisma would begin the search for a counterexample at simple matrix algebras \(\mathfrak g\) with a maximal \(\mathfrak h\) that still acts irreducibly on the vectors. The smallest such pair that is not spherical is \(\mathfrak{sp}_4\supset\mathfrak{sl}_2\) (binary cubic forms), with \(n=7\), and here polynomials do suffice. Let \(u\in\mathbf C^3\), and let \(Q\) be a linear map on \(\mathbf C^3\), symmetric for a nondegenerate bilinear form \(\cdot\), with \(\operatorname{tr}Q=\operatorname{tr}Q^2=0\). Ten fields span \(\mathfrak{sp}_4\cong\mathfrak{so}_5\): the translations of \(u\), the rotations of \(u\) and \(Q\) together, the dilation \(\dot u=u,\ \dot Q=Q\), and for each \(w\in\mathbf C^3\)
\[\dot u=(w\cdot u)\,u-\tfrac12(u\cdot u)\,w-2\,Q^2w,\qquad \dot Q=(w\cdot u)\,Q+[M,Q],\quad Mv=(w\cdot v)\,u-(u\cdot v)\,w-(Qw)\times v .\]
These \(Q\) form a cone of dimension 4. In a basis of \(\mathbf C^3\) with Gram matrix \(g\) (\(v\cdot v=2v_1v_3-v_2^2\), \(\det g=1\)), write \(Q=qg\) with symmetric \(q\): its entries \(q_{11},q_{12},q_{13},q_{22},q_{23},q_{33}\) are \(t,\,ta,\,tb,\,2tb,\,tc,\,t(2ac-3b^2)\), and in the seven coordinates \(u_1,u_2,u_3,t,a,b,c\) all coefficients are polynomials, of degree at most 5. The third vector \(w\) of the basis, for example, gives
\begin{multline*}
(u_1^2+2a^2t^2-4bt^2)\,\partial_{u_1}+(u_1u_2+2abt^2-2ct^2)\,\partial_{u_2}+(\tfrac12u_2^2-2act^2+4b^2t^2)\,\partial_{u_3}+3tu_1\,\partial_t\\
{}+(u_2-au_1+a^2t-2bt)\,\partial_a+(au_2-2bu_1+abt-ct)\,\partial_b+(3bu_2-3cu_1-3act+6b^2t)\,\partial_c .
\end{multline*}
The program \texttt{18\_seven.py} writes all ten out and checks the 45 brackets, and that \(\mathfrak h\) is maximal at a point where \(\det Q\ne0\). By the lists, all other primitive pairs with \(n\le10\) are of the good kinds above. So question 3 is the next one. Try it.

\vspace{1pt}
{\footnotesize\Part{Where we looked} (24 December 2026). OpenAlex, with the papers that cite Draisma's two and the Grabowskis'; arXiv; the web. Read: Lie and Engel, \S\S\,18, 45 and 71 in part; Draisma 2011, \S\S\,1 and 3--5; the introductions of the papers of 2020 and 2022. Of Gorbatsevich the abstract. Not opened: Draisma 2002, whose theorems we take from the survey; Morozov, Karpelevich, Dynkin, Guillemin and Sternberg, Bia\l ynicki-Birula.\par
Solved it, or know who did? Tell us: \url{https://github.com/KokunoYumeto/forgotten-open-questions/issues}\par}
\clearpage\endgroup
\clearpage\ifodd\value{page}\else\null\clearpage\fi\renewcommand{\GiftNo}{13}\phantomsection\hypertarget{q-13}{}\label{q-13}\pdfbookmark[1]{13. Building a configuration point by point}{b-13}\begingroup\let\GiftNewpage\newpage
\LeftPage{konnte bisher nicht entschieden werden}{could not be decided so far}{Ernst Steinitz (1871--1928), twenty-two years old, in his dissertation \emph{\"Uber die Construction der Configurationen \(n_3\)}, which he defended in the music hall of the University of Breslau on 17 March 1894; from \S\,9 (p.~24) and the last section, \S\,18 (pp.~43--44). Our edition: \href{https://github.com/KokunoYumeto/modern-latex-manuscripts/tree/main/editions/steinitz/reader_german_english}{Steinitz, \emph{Mathematical Papers}}, pp.~15 and 24 (German), 487 and 495--496 (English).}

\who{Steinitz, 1894, \S\,9: the three cases}
\begin{Speak}{ngerman}
Die Elemente \(\varepsilon_h,\varepsilon_i,\eta^h,\eta^i\) treten in der Reihe \(\mathfrak p_1\,r_1\,\mathfrak p_2\,r_2\cdots\mathfrak p_n\,r_n\) entweder in der Reihenfolge \(\varepsilon_h\,\varepsilon_i\,\eta^h\,\eta^i\) (Fall~I.) oder in der Reihenfolge \(\varepsilon_h\,\varepsilon_i\,\eta^i\,\eta^h\) (Fall~II.) oder in der Reihenfolge \(\varepsilon_h\,\eta^h\,\varepsilon_i\,\eta^i\) (Fall~III.) auf.

Es wird sich zeigen, dass wir in den F\"allen I und II die Cf.\ auf beliebig viele verschiedene Arten linear vervollst\"andigen k\"onnen, dass aber im Falle III keine lineare L\"osung des Problems m\"oglich ist.
\switchcolumn\selectlanguage{english}
The elements \(\varepsilon_h,\varepsilon_i,\eta^h,\eta^i\) occur in the sequence \(\mathfrak p_1\,r_1\,\mathfrak p_2\,r_2\cdots\mathfrak p_n\,r_n\) either in the order \(\varepsilon_h\,\varepsilon_i\,\eta^h\,\eta^i\) (Case~I.) or in the order \(\varepsilon_h\,\varepsilon_i\,\eta^i\,\eta^h\) (Case~II.) or in the order \(\varepsilon_h\,\eta^h\,\varepsilon_i\,\eta^i\) (Case~III.).

It will be shown that in cases I and II we can complete the Cf.\ linearly in arbitrarily many different ways, but that in case III no linear solution of the problem is possible.
\end{Speak}

\who{Steinitz, 1894, \S\,18: the question}
\begin{Speak}{ngerman}
Will man eine Cf.~\(n_3\) linear construieren, so hat man bei ihrer Zerlegung in Polygone und der Anordnung dieser Polygone darauf zu achten, dass der Fall III vermieden wird, da dieser Fall es in der Regel unm\"oglich macht, die Construktion der Cf.\ allein mit Hilfe des Lineals zu Ende zu f\"uhren. Da es in vielfacher Weise m\"oglich ist, die Elemente des Schemas der Cf.\ so anzuordnen, dass jede Horizontalreihe jedes Element einmal enth\"alt, da es ferner beliebig ist, welche beiden Horizontalreihen zur Bildung der Polygone verwandt werden, da endlich auch die Reihenfolge der Polygone und der Geraden innerhalb derselben verschiedenartig festgesetzt werden kann, so wird es in den meisten F\"allen m\"oglich sein, einen der F\"alle I und II herbeizuf\"uhren. \textbf{Ob dies bei jeder Cf.\ m\"oglich ist oder ob es auch solche Cff.\ giebt, bei denen jede Anordnung auf den Fall III f\"uhrt, konnte bisher nicht entschieden werden.}

Bei den meisten Cff.\ scheint es m\"oglich zu sein, durch verschiedene Anordnung ihrer Elemente jeden beliebigen der F\"alle I, II, III herbeizuf\"uhren.
\switchcolumn\selectlanguage{english}
If one wishes to construct a Cf.~\(n_3\) linearly, then in decomposing it into polygons and arranging these polygons one has to see to it that Case III is avoided, since this case as a rule makes it impossible to complete the construction of the Cf.\ with the aid of the ruler alone. Since it is possible in many ways to arrange the elements of the schema of the Cf.\ so that every horizontal row contains every element once, since further it is arbitrary which two horizontal rows are used to form the polygons, and since finally the order of the polygons and of the lines within them can also be fixed in different ways, it will in most cases be possible to bring about one of the Cases I and II. \textbf{Whether this is possible for every Cf., or whether there are also Cff.\ for which every arrangement leads to Case III, could not be decided so far.}

For most Cff.\ it seems to be possible to bring about any one of the Cases I, II, III by different arrangement of their elements.
\end{Speak}

\vspace{5pt}
\begin{center}
\begin{tikzpicture}[x=4.6mm,y=4.6mm,line cap=round]
\foreach \dx/\lab/\a/\b/\c/\d in {0/{Case I}/2/4/7/9, 13/{Case II}/2/4/9/7, 26/{Case III}/2/5/6/9}{
 \begin{scope}[shift={(\dx,0)}]
  \draw[black!35] (0,0)--(10,0);
  \foreach \k in {0,2,...,10} \fill[black!60] (\k,0) circle (1.3pt);
  \foreach \k in {1,3,...,9} \draw[black!60,line width=0.9pt] (\k,-0.22)--(\k,0.22);
  \ifnum\dx=26 \def\p{5}\def\q{6}\else \def\p{\c}\def\q{\b}\fi
  \draw[ink,line width=0.8pt] (\a,0.3) to[out=60,in=120] (\p,0.3);
  \draw[black,line width=0.8pt] (\q,0.3) to[out=60,in=120] (\d,0.3);
  \node[ink,below=2pt] at (\a,-0.1) {\footnotesize\(\varepsilon_h\)};
  \node[ink,below=2pt] at (\p,-0.1) {\footnotesize\(\eta^h\)};
  \node[below=2pt] at (\q,-0.1) {\footnotesize\(\varepsilon_i\)};
  \node[below=2pt] at (\d,-0.1) {\footnotesize\(\eta^i\)};
  \node at (5,-1.9) {\small\scshape \lab};
 \end{scope}}
\end{tikzpicture}\par
{\scriptsize Points (dots) and lines (strokes) in the order in which they are drawn. In Cases I and II the two arcs overlap, in Case III they lie side by side.}
\end{center}

\begin{Words}
\emph{Cf., Cff.}: configuration, configurations. A \emph{Configuration} \(n_3\) has \(n\) points and \(n\) lines, three points on every line and three lines through every point. Its \emph{Schema} has a column of three signs for every line; Steinitz calls the schema a Cf.\ too, whether it can be drawn or not. \emph{Horizontalreihe}: a row of the schema. \emph{Polygone}: if every row contains every sign once, any two rows give closed polygons, whose vertices and sides are points and lines of the Cf. \emph{linear}: with the ruler alone. \(\varepsilon_i\), \(\varepsilon_h\): the last element and the last but one that is \emph{noch nicht v\"ollig bestimmt}, `not yet completely determined', by those before it. \(\eta^i\), \(\eta^h\): the element incident with \(\varepsilon_i\), \(\varepsilon_h\) that comes later, but not immediately after.
\end{Words}

\vspace{5pt}
\begin{center}
\includegraphics[width=0.62\linewidth]{q13_steinitz_strip.png}\par\vspace{1pt}
{\scriptsize The question as printed in 1894, p.~44.}
\end{center}

\RightPage{Can every configuration \(n_3\) be put in an order that suits the ruler?}
\begin{Question}
Let \(G\) be a connected 3-regular bipartite graph without 4-cycles; call its two kinds of vertices \emph{points} and \emph{lines}, \(n\) of each. An \emph{arrangement} of \(G\) is made as follows. Choose a perfect matching \(M\). The edges outside \(M\) form disjoint cycles. Number them \(P_1,\dots,P_k\), and write each as a row point, line, point, \dots, line, so that for \(i<k\) the last line of \(P_i\) is matched to a point of a later cycle, and if no edge of \(M\) joins two vertices of \(P_k\) then the first point of \(P_k\) is the one matched to the last line of \(P_{k-1}\). All \(2n\) vertices now stand in one row. Of the vertices with fewer than two neighbours to their left let \(\varepsilon'\) be the last and \(\varepsilon\) the last but one; we ask that each has exactly one. Then \(\varepsilon\) has two neighbours to its right: the next vertex and another, \(\eta\) (distinct from \(\varepsilon'\)).
\begin{enumerate}[leftmargin=*,label=\textbf{\arabic*.},itemsep=1pt,topsep=3pt]
\item (Steinitz) Does every \(G\) have an arrangement in which \(\eta\) stands to the right of \(\varepsilon'\)?
\item Are there infinitely many \(G\) for which \(\eta\) stands to the right of \(\varepsilon'\) in \emph{every} arrangement?
\end{enumerate}
\end{Question}

\Part{From their words to ours.} \(G\) is the incidence (Levi) graph of a configuration that does not fall into two. \(M\) is the first row of the schema; that it exists is K\"onig's theorem of 1916, which Steinitz proves in \S\,2. Draw the vertices from left to right. Whatever has two neighbours to its left is a join or an intersection; \(\varepsilon\) and \(\varepsilon'\) are the last free choices, and one incidence remains to be satisfied. With \(\eta\) to the right of \(\varepsilon'\) (Cases I and II) it says, if \(\varepsilon'\) is a point \(p\), that three points whose coordinates are at most linear in those of \(p\) lie on a line. That is a determinant of degree~3. So \(p\) runs on a cubic curve, three points of the curve are known, and chords and tangents give, in general, new ones with the ruler alone. If \(\varepsilon'\) is a line, dualize. In Case III a quadratic equation stands in the way.

\Part{What has happened since.} In 1897 Steinitz showed that for every \(k\) some \(G\) needs at least \(k\) cycles (\emph{Monatsh.\ Math.\ Phys.}~8, 293--296). In his \emph{Enzyklop\"adie} article of 1910 (p.~490) he still says that the method applies to ``most'' configurations \(n_3\). The part of the thesis everybody quotes is the earlier one: all incidences but one can be had with straight lines. About \S\S\,8--18, more than half of the text, Branko Gr\"unbaum wrote in \emph{Configurations of Points and Lines} (AMS 2009; \href{http://faculty.washington.edu/moishe/branko/CfsPts\%26LinesFinal\%20pdf\%20files/Chapter\%202.pdf}{author's draft}, \S\,2.6): ``I have not been able to follow the exposition'', and he knew of nobody who had. A related question of his (\S\,2.11) is whether every \(n_3\) that can be drawn over the reals can be drawn with rational coordinates. The answer is yes for \(9\le n\le 13\) (B.~Sturmfels and N.~White; \href{https://doi.org/10.26493/2590-9770.1327.9ea}{W.~Kocay 2021} for \(n=13\)); the general case was open in 2024 (\href{https://arxiv.org/abs/2408.09370}{J.~Solymosi}). We found no answer to Steinitz's question.

\begin{minipage}[t]{0.60\linewidth}\setlength{\parskip}{4pt}
\Part{Why it is hard.} Call an edge of \(M\) a \emph{chord} if it joins two vertices of the same cycle. A cycle with exactly one chord, put last, gives Case II if you begin it at a point off the chord; for a cycle with exactly two chords Steinitz finds a good starting point in \S\,15. So trouble needs a matching all of whose cycles have no chord or at least three.

There is such trouble, and one cannot argue matching by matching. Take two ten-gons with vertices \(0,\dots,9\) and \(0',\dots,9'\). Let line \(i\) join \(i\) and \(i+1\) and pass also through the \(i\)-th entry of \((3,1',9',8',4',5',4,2',0',7)\), and let line \(i'\) join \(i'\) and \((i+1)'\) and pass through the \(i\)-th entry of \((3',6,9,6',8,0,2,5,1,7')\), counting from \(0\) modulo~10. Every ten-gon has three chords, side by side, and all 560 arrangements of this decomposition lead to Case III. The same \(G\) has 1482 perfect matchings; the other 1481 can avoid it.
\end{minipage}\hfill
\begin{minipage}[t]{0.37\linewidth}\centering\vspace{-2pt}
\begin{tikzpicture}[x=0.96cm,y=0.96cm]
\useasboundingbox (-3.05,-2.85) rectangle (3.05,3.05);
\draw[black!35,line width=0.4pt] (333:2.55)--(261:1.42);
\draw[black!35,line width=0.4pt] (9:2.55)--(333:1.42);
\draw[black!35,line width=0.4pt] (45:2.55)--(9:1.42);
\draw[black!35,line width=0.4pt] (81:2.55)--(153:1.42);
\draw[black!35,line width=0.4pt] (117:2.55)--(117:1.42);
\draw[black!35,line width=0.4pt] (189:2.55)--(225:1.42);
\draw[black!35,line width=0.4pt] (225:2.55)--(297:1.42);
\draw[black!35,line width=0.4pt] (243:1.42)--(135:2.55);
\draw[black!35,line width=0.4pt] (207:1.42)--(243:2.55);
\draw[black!35,line width=0.4pt] (135:1.42)--(207:2.55);
\draw[black!35,line width=0.4pt] (99:1.42)--(279:2.55);
\draw[black!35,line width=0.4pt] (63:1.42)--(351:2.55);
\draw[black!35,line width=0.4pt] (27:1.42)--(99:2.55);
\draw[black!35,line width=0.4pt] (351:1.42)--(315:2.55);
\draw[black!75,line width=0.7pt] (0,0) circle (2.55);
\draw[black!75,line width=0.7pt] (0,0) circle (1.42);
\draw[ink,line width=0.9pt] (297:2.55) .. controls (307.8:4.05) and (16.2:4.05) .. (27:2.55);
\draw[ink,line width=0.9pt] (153:2.55) .. controls (142.2:4.05) and (73.8:4.05) .. (63:2.55);
\draw[ink,line width=0.9pt] (261:2.55) .. controls (250.2:4.05) and (181.8:4.05) .. (171:2.55);
\draw[ink,line width=0.9pt] (279:1.42) .. controls (261:0.71) and (207:0.71) .. (189:1.42);
\draw[ink,line width=0.9pt] (171:1.42) .. controls (153:0.71) and (99:0.71) .. (81:1.42);
\draw[ink,line width=0.9pt] (315:1.42) .. controls (333:0.71) and (27:0.71) .. (45:1.42);
\fill[black] (279:2.55) circle (1.5pt);
\draw[black,line width=1.1pt] (297:2.46)--(297:2.64);
\fill[black] (315:2.55) circle (1.5pt);
\draw[black,line width=1.1pt] (333:2.46)--(333:2.64);
\fill[black] (351:2.55) circle (1.5pt);
\draw[black,line width=1.1pt] (9:2.46)--(9:2.64);
\fill[black] (27:2.55) circle (1.5pt);
\draw[black,line width=1.1pt] (45:2.46)--(45:2.64);
\fill[black] (63:2.55) circle (1.5pt);
\draw[black,line width=1.1pt] (81:2.46)--(81:2.64);
\fill[black] (99:2.55) circle (1.5pt);
\draw[black,line width=1.1pt] (117:2.46)--(117:2.64);
\fill[black] (135:2.55) circle (1.5pt);
\draw[black,line width=1.1pt] (153:2.46)--(153:2.64);
\fill[black] (171:2.55) circle (1.5pt);
\draw[black,line width=1.1pt] (189:2.46)--(189:2.64);
\fill[black] (207:2.55) circle (1.5pt);
\draw[black,line width=1.1pt] (225:2.46)--(225:2.64);
\fill[black] (243:2.55) circle (1.5pt);
\draw[black,line width=1.1pt] (261:2.46)--(261:2.64);
\fill[black] (297:1.42) circle (1.5pt);
\draw[black,line width=1.1pt] (279:1.33)--(279:1.51);
\fill[black] (261:1.42) circle (1.5pt);
\draw[black,line width=1.1pt] (243:1.33)--(243:1.51);
\fill[black] (225:1.42) circle (1.5pt);
\draw[black,line width=1.1pt] (207:1.33)--(207:1.51);
\fill[black] (189:1.42) circle (1.5pt);
\draw[black,line width=1.1pt] (171:1.33)--(171:1.51);
\fill[black] (153:1.42) circle (1.5pt);
\draw[black,line width=1.1pt] (135:1.33)--(135:1.51);
\fill[black] (117:1.42) circle (1.5pt);
\draw[black,line width=1.1pt] (99:1.33)--(99:1.51);
\fill[black] (81:1.42) circle (1.5pt);
\draw[black,line width=1.1pt] (63:1.33)--(63:1.51);
\fill[black] (45:1.42) circle (1.5pt);
\draw[black,line width=1.1pt] (27:1.33)--(27:1.51);
\fill[black] (9:1.42) circle (1.5pt);
\draw[black,line width=1.1pt] (351:1.33)--(351:1.51);
\fill[black] (333:1.42) circle (1.5pt);
\draw[black,line width=1.1pt] (315:1.33)--(315:1.51);
\end{tikzpicture}\par\vspace{2pt}
{\scriptsize The graph \(G\) of the two ten-gons, \(n=20\): points (dots), lines (strokes), the two cycles, their chords (red) and the other edges of \(M\) (grey).\par}
\end{minipage}

\Part{A first evening.} Do the Fano plane by hand: 336 arrangements, all in Case I. Then let the program \texttt{16\_steinitz\_cases.py} do small graphs. We went through all \(G\) with \(n\le 14\) by computer (\texttt{16\_all\_n3.cpp}, \texttt{16\_check\_n3.cpp}). In each of these 23\,709 graphs, \emph{every} matching has an arrangement in Case I or Case II, so a counterexample has \(n\ge 15\):
\begin{center}\small\vspace{-3pt}
\begin{tabular}{@{}lrrrrrrrr@{}}\toprule
\(n\) & 7 & 8 & 9 & 10 & 11 & 12 & 13 & 14\\\midrule
graphs \(G\) (points and lines not exchanged) & 1 & 1 & 3 & 10 & 31 & 229 & 2036 & 21\,398\\
of these, Case III never occurs & 1 & 1 & 3 & 8 & 2 & 7 & 7 & 3\\\bottomrule
\end{tabular}\vspace{-3pt}
\end{center}
To look for a counterexample, cut two graphs open at an edge and join them crosswise, as Steinitz did in 1897, and try to make every matching behave like the one with the two ten-gons.

{\footnotesize\Part{Where we looked} (24 December 2026). OpenAlex, with the 210 works citing Gr\"unbaum's book; the titles and abstracts of arXiv and Hexagon; Gr\"unbaum's draft (the sections on Steinitz and on open problems). \emph{Not read:} Steinitz's paper \emph{\"Uber Konfigurationen} (\emph{Archiv Math.\ Phys.}~(3) 16, 1910, 289--313), of which we found no scan; Boben, Gr\"unbaum and Pisanski, \emph{What did Steinitz prove in his Thesis?}, announced in Gr\"unbaum's book, which we could not find; H.~Gropp, \emph{Acta Appl.\ Math.}~52 (1998), 271--276.\par
Solved it, or know who did? Tell us: \url{https://github.com/KokunoYumeto/forgotten-open-questions/issues}\par}
\clearpage\endgroup
\clearpage\ifodd\value{page}\else\null\clearpage\fi\renewcommand{\GiftNo}{14}\phantomsection\hypertarget{q-14}{}\label{q-14}\pdfbookmark[1]{14. Packing octahedra}{b-14}\begingroup\let\GiftNewpage\newpage
\LeftPage{das folgende anziehende Problem}{the following attractive problem}{Hermann Minkowski, with lantern slides, at the International Congress of Mathematicians in Heidelberg in 1904. The proof appeared that year in the \emph{G\"ottinger Nachrichten}; in 1907 he stated the theorem again in his book \emph{Diophantische Approximationen}.}

\who{Minkowski, Heidelberg 1904. The problem, and its answer for the octahedron}
\begin{Speak}{ngerman}
Ich hebe noch das folgende anziehende Problem hervor, welches auch in der Theorie von der Struktur der Kristalle eine Stelle findet:

\emph{Wir denken uns einen beliebigen Grundkörper im Raume vorgelegt. Lauter mit ihm kongruente und \textbf{parallel orientierte} Körper in unendlicher Anzahl seien so angeordnet, daß ihre Schwerpunkte ein \textbf{parallelepipedisches Punktsystem} bilden und daß nicht zwei der Körper ineinander eindringen. Unter welchen Umständen schließen sich die Körper so dicht als überhaupt möglich zusammen,} sind also die zwischen ihnen vorhandenen Lücken auf ein Minimum an Volumen reduziert?

Für den Fall, daß der Grundkörper ein \emph{Oktaeder} ist, gibt Fig.~5 die Lösung des Problems an. In der fraglichen dichtesten gitterförmigen Lagerung muß jedes einzelne der Oktaeder in bestimmter Weise an vierzehn benachbarte anstoßen. Hier ist, in eine Ebene umgeklappt, das halbe Netz eines der Oktaeder dargestellt und sind in den vier Seitenflächen (durch zur Hälfte rote Berandung) die 7~Partien mit Mittelpunkt angezeigt, in welchen das Oktaeder sich an benachbarte anlegt. Das Minimum des Raumes, welches die Lücken zwischen den Oktaedern noch darbieten, verhält sich zu dem von den Oktaedern eingenommenen Raume in diesem Falle der dichtesten Lagerung wie \(1:19\).
\switchcolumn
\selectlanguage{english}
I want to point out one more thing, the following attractive problem, which also has its place in the theory of the structure of crystals:

\emph{We imagine that an arbitrary basic body is given in space. Infinitely many bodies, all congruent to it and \textbf{oriented parallel} to it, are to be arranged so that their centers of gravity form a \textbf{parallelepipedal system of points} and no two of the bodies penetrate one another. Under what circumstances do the bodies close up as densely as is possible at all,} so that the gaps between them are reduced to a minimum of volume?

For the case where the basic body is an \emph{octahedron}, Fig.~5 gives the solution of the problem. In the densest lattice packing in question, each single octahedron must touch fourteen neighbors in a definite way. Here half the net of one of the octahedra is shown, folded out into a plane, and in the four faces the 7~parts with a center are marked (by borders that are half red) in which the octahedron lies against its neighbors. The minimum of the space still left by the gaps between the octahedra is to the space taken up by the octahedra, in this case of the densest packing, as \(1:19\).
\end{Speak}
{\footnotesize The bold type is ours. \(1:19\) is so printed; it should be \(1:18\), and the paper in the \emph{Nachrichten} has octahedra, gaps and whole space as \(\frac16:\frac1{108}:\frac{19}{108}\), that is \(18:1:19\).\par}

\who{Minkowski, 1907. The theorem}
\begin{Speak}{ngerman}
Ein beliebig vorgegebenes Oktaeder \(|\xi|+|\eta|+|\zeta|\le\frac12\) kann auf acht Arten an einer dichtesten gitterförmigen Lagerung von Oktaedern teilnehmen. Jede der betreffenden Lagerungen ist von dem Ausgangs-Oktaeder her abzuleiten, indem man
\[-\xi+\eta+\zeta,\ \ \xi-\eta+\zeta,\ \ \xi+\eta-\zeta,\ \ -\xi-\eta-\zeta\]
in irgend einer Folge gleich
\[\textstyle X-\frac23Y,\ \ Y-\frac23Z,\ \ -\frac23X+Z,\ \ -\frac13X-\frac13Y-\frac13Z\]
setzt und das Zahlengitter in \(X,Y,Z\) als Ort der Mittelpunkte der homologen Oktaeder fixiert. \om{} Das Volumen des von den Oktaedern besetzten Raumes verhält sich in diesen extremen Fällen zum Volumen des ganzen unendlichen Raumes wie \(18:19\) \om.
\switchcolumn
\selectlanguage{english}
An arbitrary given octahedron \(|\xi|+|\eta|+|\zeta|\le\frac12\) can take part in a densest lattice packing of octahedra in eight ways. Each of these packings is obtained from the starting octahedron by setting
\[-\xi+\eta+\zeta,\ \ \xi-\eta+\zeta,\ \ \xi+\eta-\zeta,\ \ -\xi-\eta-\zeta\]
equal, in any order, to
\[\textstyle X-\frac23Y,\ \ Y-\frac23Z,\ \ -\frac23X+Z,\ \ -\frac13X-\frac13Y-\frac13Z\]
and fixing the number lattice in \(X,Y,Z\) as the locus of the centers of the homologous octahedra. \om{} In these extreme cases the volume of the space occupied by the octahedra is to the volume of the whole of infinite space as \(18:19\) \om.
\end{Speak}

\who{Hilbert, 1900. The wider question, in the eighteenth of his problems}
\begin{Speak}{ngerman}
\om{} wie man unendlich viele Körper von der gleichen vorgeschriebenen Gestalt, etwa Kugeln mit gegebenem Radius oder reguläre Tetraeter mit gegebener Kante (bez.\ in vorgeschriebener Stellung) im Raume am dichtesten einbetten, d.\,h.\ so lagern kann, daß das Verhältnis des erfüllten Raumes zum nichterfüllten Raume möglichst groß ausfällt.
\switchcolumn
\selectlanguage{english}
\om{} how one can embed infinitely many bodies of the same prescribed shape, say spheres of given radius or regular tetrahedra of given edge (or in prescribed position), most densely in space, that is, place them so that the ratio of the filled space to the unfilled space turns out as large as possible.
\end{Speak}

\vspace{4pt}
\begin{minipage}{0.27\textwidth}\centering
\includegraphics[width=\linewidth]{q14_minkowski_fig63.png}\par
{\scriptsize Minkowski's Fig.~63 (1907)\par}
\end{minipage}\hfill
\begin{minipage}{0.70\textwidth}
\begin{Words}
\emph{Gitter}, \emph{parallelepipedisches Punktsystem}: all points with whole-number coordinates in some oblique system of coordinates; a lattice.\enskip
\emph{homolog}: carried into one another by the translations of the lattice.\enskip
\emph{Tetraeter}: so printed for \emph{Tetraeder}.\enskip
\emph{The figure}: half the net of an octahedron, as on the slide of 1904 but without the red. Broken lines bound the \emph{Deckungen}, the parts in which a face lies against a face of a neighbor. A \emph{Deckung} is what a figure has in common with its mirror image in one of its points (1907, p.~64), so it has a center; the seven small circles are the centers. Seven here and seven on the other four faces are the fourteen neighbors.
\end{Words}
\end{minipage}

\RightPage{Can octahedra fill more than \(18/19\) of space?}
\begin{Question}
A \emph{packing} is a family of regular octahedra of one size in \(\mathbf R^3\), no two of which have interior points in common. Its \emph{density} is the upper limit, for \(R\to\infty\), of the share of the cube \([-R,R]^3\) that it covers. If all the octahedra are translates of one another by the vectors of a lattice, the density is at most \(18/19=0.947368\ldots\), and this value occurs (Minkowski).
\begin{enumerate}[leftmargin=*,label=\textbf{\arabic*.},itemsep=1pt,topsep=2pt]
\item \textbf{Parallel, but no lattice.} Is there a packing by translates of one octahedron with a density above \(18/19\)?
\item \textbf{Turned at will.} Is there any packing by congruent octahedra with a density above \(18/19\)?
\item \textbf{A finite search.} Are there a lattice \(\Lambda\subset\mathbf Z^3\) of determinant \(D\) and \(k\) points of \(\mathbf Z^3/\Lambda\), with \(D<38k\), such that any two different points of \(\mathbf Z^3\) lying over them have distance at least 6, measured by \(|x|+|y|+|z|\)? A yes here is a yes to 1 and to 2.
\end{enumerate}
\end{Question}

\Part{From their words to ours.} Minkowski's sentence has two conditions, printed in bold on the left: the bodies are parallel, and their centers form a lattice. He asks no more, and he answers it. Question 1 drops the second condition, question 2 drops both. This wider question is Hilbert's; he names spheres and tetrahedra, and his bracket keeps the two versions apart.

\Part{What has happened since.} U.~Betke and M.~Henk turned Minkowski's method into an algorithm for the best \emph{lattice} packing of any polytope in space (2000, \href{https://arxiv.org/abs/math/9909172}{arXiv:math/9909172}). S.~Torquato and Y.~Jiao (2009, \href{https://arxiv.org/abs/0908.4107}{arXiv:0908.4107}) conjectured that the answer to 2 is no; their simulations with many octahedra in a period ran into Minkowski's packing. Upper bounds, for octahedra turned at will: \(1-1.42\cdot10^{-12}\) (S.~Gravel, V.~Elser, Y.~Kallus 2011, \href{https://arxiv.org/abs/1008.2830}{arXiv:1008.2830}); in December 2026 \(0.995449115\) (C.~Xiang, \href{https://hexagonmath.org/abs/2612.01282}{hexagon:2612.01282}) and \(\mathbf{0.972854901}\) (A.~Houlberg, \href{https://doi.org/10.5281/zenodo.25448100}{zenodo.25448100}). For parallel octahedra: \(0.972912750\) (M.~Dostert, C.~Guzm\'an, F.\,M. de Oliveira Filho, F.~Vallentin 2017, \href{https://arxiv.org/abs/1510.02331}{arXiv:1510.02331}) and \(\mathbf{0.950481232}\) (Houlberg, 22~December 2026, with a proof in Lean, \href{https://doi.org/10.5281/zenodo.25547080}{zenodo.25547080}). The bounds of December 2026 are computer proofs, not yet refereed. So the gap is \(0.0031\) for question 1 and \(0.0255\) for question 2.

\Part{Why it is hard.} In the plane, translates of a convex figure never do better than in their best lattice packing (C.\,A. Rogers 1951); we know of no such theorem in space. And turning can help: parallel ellipsoids, being stretched spheres, fill at most \(0.7405\) (Kepler's conjecture, T.~Hales), but turned ones reach \(0.7707\) (A.~Donev and others 2004, \href{https://arxiv.org/abs/cond-mat/0403286}{cond-mat/0403286}). The first idea for a bound is to look at an edge. Two faces meet there at \(109.47^\circ\), so at most three octahedra, itself included, fit around it, and at least \(31^\circ\) stay empty. This proves that gaps exist, but not how large they are, since a neighbor may begin a little further out. Followed through with care, the idea gave the \(1.42\cdot10^{-12}\) above.

\Part{A first evening.} Take the octahedron \(|x|+|y|+|z|\le3\), of volume 36, and put copies at all whole points with
\[x+7y+11z\equiv0\pmod{38}.\]
No two overlap, because the smallest value of \(|x|+|y|+|z|\) on this lattice is 6; so the density is \(36/38\). The other seven of Minkowski's eight packings come from this one by changing the sign of \(y\) or of \(z\) and by exchanging \(y\) and \(z\); three lines of Python find them all:
\begin{tcolorbox}[colback=white,colframe=black!25,boxrule=0.3pt,arc=1pt,left=3pt,right=2pt,top=0pt,bottom=0pt]
\scriptsize
\begin{verbatim}
from itertools import product
near = [v for v in product(range(-5, 6), repeat=3) if 0 < sum(map(abs, v)) < 6]
print([(a, b) for a, b in product(range(38), repeat=2) if all((x + a*y + b*z) % 38 for x, y, z in near)])
\end{verbatim}
\end{tcolorbox}
Now cut at the height \(z=t\). At \(t=0\) the cuts are squares with areas 18, 8, 8, 2, 2 in every 38, and they fill the plane:

\vspace{1pt}
{\centering\begin{tikzpicture}
\begin{scope}[shift={(0,0)},x=0.36cm,y=0.36cm]
\clip (-10.6,-6.2) rectangle (10.6,6.2);
\filldraw[fill=black!7,draw=ink,line width=0.25pt] (-10,-1)--(-9,0)--(-8,-1)--(-9,-2)--cycle;
\filldraw[fill=black!7,draw=ink,line width=0.25pt] (-7,4)--(-6,5)--(-5,4)--(-6,3)--cycle;
\filldraw[fill=black!7,draw=ink,line width=0.25pt] (-6,-7)--(-5,-6)--(-4,-7)--(-5,-8)--cycle;
\filldraw[fill=black!7,draw=ink,line width=0.25pt] (-3,-2)--(-2,-1)--(-1,-2)--(-2,-3)--cycle;
\filldraw[fill=black!7,draw=ink,line width=0.25pt] (0,3)--(1,4)--(2,3)--(1,2)--cycle;
\filldraw[fill=black!7,draw=ink,line width=0.25pt] (4,-3)--(5,-2)--(6,-3)--(5,-4)--cycle;
\filldraw[fill=black!7,draw=ink,line width=0.25pt] (7,2)--(8,3)--(9,2)--(8,1)--cycle;
\filldraw[fill=black!7,draw=ink,line width=0.25pt] (10,7)--(11,8)--(12,7)--(11,6)--cycle;
\filldraw[fill=ink!27,draw=ink,line width=0.25pt] (-12,3)--(-10,5)--(-8,3)--(-10,1)--cycle;
\filldraw[fill=ink!27,draw=ink,line width=0.25pt] (-11,-8)--(-9,-6)--(-7,-8)--(-9,-10)--cycle;
\filldraw[fill=ink!27,draw=ink,line width=0.25pt] (-9,8)--(-7,10)--(-5,8)--(-7,6)--cycle;
\filldraw[fill=ink!27,draw=ink,line width=0.25pt] (-8,-3)--(-6,-1)--(-4,-3)--(-6,-5)--cycle;
\filldraw[fill=ink!27,draw=ink,line width=0.25pt] (-5,2)--(-3,4)--(-1,2)--(-3,0)--cycle;
\filldraw[fill=ink!27,draw=ink,line width=0.25pt] (-2,7)--(0,9)--(2,7)--(0,5)--cycle;
\filldraw[fill=ink!27,draw=ink,line width=0.25pt] (-1,-4)--(1,-2)--(3,-4)--(1,-6)--cycle;
\filldraw[fill=ink!27,draw=ink,line width=0.25pt] (2,1)--(4,3)--(6,1)--(4,-1)--cycle;
\filldraw[fill=ink!27,draw=ink,line width=0.25pt] (5,6)--(7,8)--(9,6)--(7,4)--cycle;
\filldraw[fill=ink!27,draw=ink,line width=0.25pt] (6,-5)--(8,-3)--(10,-5)--(8,-7)--cycle;
\filldraw[fill=ink!27,draw=ink,line width=0.25pt] (9,0)--(11,2)--(13,0)--(11,-2)--cycle;
\filldraw[fill=ink!62,draw=ink,line width=0.25pt] (-16,-9)--(-13,-6)--(-10,-9)--(-13,-12)--cycle;
\filldraw[fill=ink!62,draw=ink,line width=0.25pt] (-14,7)--(-11,10)--(-8,7)--(-11,4)--cycle;
\filldraw[fill=ink!62,draw=ink,line width=0.25pt] (-13,-4)--(-10,-1)--(-7,-4)--(-10,-7)--cycle;
\filldraw[fill=ink!62,draw=ink,line width=0.25pt] (-10,1)--(-7,4)--(-4,1)--(-7,-2)--cycle;
\filldraw[fill=ink!62,draw=ink,line width=0.25pt] (-7,6)--(-4,9)--(-1,6)--(-4,3)--cycle;
\filldraw[fill=ink!62,draw=ink,line width=0.25pt] (-6,-5)--(-3,-2)--(0,-5)--(-3,-8)--cycle;
\filldraw[fill=ink!62,draw=ink,line width=0.25pt] (-3,0)--(0,3)--(3,0)--(0,-3)--cycle;
\filldraw[fill=ink!62,draw=ink,line width=0.25pt] (0,5)--(3,8)--(6,5)--(3,2)--cycle;
\filldraw[fill=ink!62,draw=ink,line width=0.25pt] (1,-6)--(4,-3)--(7,-6)--(4,-9)--cycle;
\filldraw[fill=ink!62,draw=ink,line width=0.25pt] (4,-1)--(7,2)--(10,-1)--(7,-4)--cycle;
\filldraw[fill=ink!62,draw=ink,line width=0.25pt] (7,4)--(10,7)--(13,4)--(10,1)--cycle;
\filldraw[fill=ink!62,draw=ink,line width=0.25pt] (8,-7)--(11,-4)--(14,-7)--(11,-10)--cycle;
\filldraw[fill=ink!62,draw=ink,line width=0.25pt] (10,9)--(13,12)--(16,9)--(13,6)--cycle;
\filldraw[fill=ink!40,draw=ink,line width=0.25pt] (-13,0)--(-11,2)--(-9,0)--(-11,-2)--cycle;
\filldraw[fill=ink!40,draw=ink,line width=0.25pt] (-10,5)--(-8,7)--(-6,5)--(-8,3)--cycle;
\filldraw[fill=ink!40,draw=ink,line width=0.25pt] (-9,-6)--(-7,-4)--(-5,-6)--(-7,-8)--cycle;
\filldraw[fill=ink!40,draw=ink,line width=0.25pt] (-6,-1)--(-4,1)--(-2,-1)--(-4,-3)--cycle;
\filldraw[fill=ink!40,draw=ink,line width=0.25pt] (-3,4)--(-1,6)--(1,4)--(-1,2)--cycle;
\filldraw[fill=ink!40,draw=ink,line width=0.25pt] (-2,-7)--(0,-5)--(2,-7)--(0,-9)--cycle;
\filldraw[fill=ink!40,draw=ink,line width=0.25pt] (1,-2)--(3,0)--(5,-2)--(3,-4)--cycle;
\filldraw[fill=ink!40,draw=ink,line width=0.25pt] (4,3)--(6,5)--(8,3)--(6,1)--cycle;
\filldraw[fill=ink!40,draw=ink,line width=0.25pt] (5,-8)--(7,-6)--(9,-8)--(7,-10)--cycle;
\filldraw[fill=ink!40,draw=ink,line width=0.25pt] (7,8)--(9,10)--(11,8)--(9,6)--cycle;
\filldraw[fill=ink!40,draw=ink,line width=0.25pt] (8,-3)--(10,-1)--(12,-3)--(10,-5)--cycle;
\filldraw[fill=ink!13,draw=ink,line width=0.25pt] (-12,-7)--(-11,-6)--(-10,-7)--(-11,-8)--cycle;
\filldraw[fill=ink!13,draw=ink,line width=0.25pt] (-9,-2)--(-8,-1)--(-7,-2)--(-8,-3)--cycle;
\filldraw[fill=ink!13,draw=ink,line width=0.25pt] (-6,3)--(-5,4)--(-4,3)--(-5,2)--cycle;
\filldraw[fill=ink!13,draw=ink,line width=0.25pt] (-2,-3)--(-1,-2)--(0,-3)--(-1,-4)--cycle;
\filldraw[fill=ink!13,draw=ink,line width=0.25pt] (1,2)--(2,3)--(3,2)--(2,1)--cycle;
\filldraw[fill=ink!13,draw=ink,line width=0.25pt] (4,7)--(5,8)--(6,7)--(5,6)--cycle;
\filldraw[fill=ink!13,draw=ink,line width=0.25pt] (5,-4)--(6,-3)--(7,-4)--(6,-5)--cycle;
\filldraw[fill=ink!13,draw=ink,line width=0.25pt] (8,1)--(9,2)--(10,1)--(9,0)--cycle;
\end{scope}
\begin{scope}[shift={(8.3,0)},x=0.36cm,y=0.36cm]
\clip (-10.6,-6.2) rectangle (10.6,6.2);
\filldraw[fill=black!12,draw=ink,line width=0.25pt] (-9.5,-1)--(-9,-0.5)--(-8.5,-1)--(-9,-1.5)--cycle;
\filldraw[fill=black!12,draw=ink,line width=0.25pt] (-6.5,4)--(-6,4.5)--(-5.5,4)--(-6,3.5)--cycle;
\filldraw[fill=black!12,draw=ink,line width=0.25pt] (-2.5,-2)--(-2,-1.5)--(-1.5,-2)--(-2,-2.5)--cycle;
\filldraw[fill=black!12,draw=ink,line width=0.25pt] (0.5,3)--(1,3.5)--(1.5,3)--(1,2.5)--cycle;
\filldraw[fill=black!12,draw=ink,line width=0.25pt] (4.5,-3)--(5,-2.5)--(5.5,-3)--(5,-3.5)--cycle;
\filldraw[fill=black!12,draw=ink,line width=0.25pt] (7.5,2)--(8,2.5)--(8.5,2)--(8,1.5)--cycle;
\filldraw[fill=ink!30,draw=ink,line width=0.25pt] (-11.5,3)--(-10,4.5)--(-8.5,3)--(-10,1.5)--cycle;
\filldraw[fill=ink!30,draw=ink,line width=0.25pt] (-7.5,-3)--(-6,-1.5)--(-4.5,-3)--(-6,-4.5)--cycle;
\filldraw[fill=ink!30,draw=ink,line width=0.25pt] (-4.5,2)--(-3,3.5)--(-1.5,2)--(-3,0.5)--cycle;
\filldraw[fill=ink!30,draw=ink,line width=0.25pt] (-1.5,7)--(0,8.5)--(1.5,7)--(0,5.5)--cycle;
\filldraw[fill=ink!30,draw=ink,line width=0.25pt] (-0.5,-4)--(1,-2.5)--(2.5,-4)--(1,-5.5)--cycle;
\filldraw[fill=ink!30,draw=ink,line width=0.25pt] (2.5,1)--(4,2.5)--(5.5,1)--(4,-0.5)--cycle;
\filldraw[fill=ink!30,draw=ink,line width=0.25pt] (5.5,6)--(7,7.5)--(8.5,6)--(7,4.5)--cycle;
\filldraw[fill=ink!30,draw=ink,line width=0.25pt] (6.5,-5)--(8,-3.5)--(9.5,-5)--(8,-6.5)--cycle;
\filldraw[fill=ink!30,draw=ink,line width=0.25pt] (9.5,0)--(11,1.5)--(12.5,0)--(11,-1.5)--cycle;
\filldraw[fill=ink!62,draw=ink,line width=0.25pt] (-13.5,7)--(-11,9.5)--(-8.5,7)--(-11,4.5)--cycle;
\filldraw[fill=ink!62,draw=ink,line width=0.25pt] (-12.5,-4)--(-10,-1.5)--(-7.5,-4)--(-10,-6.5)--cycle;
\filldraw[fill=ink!62,draw=ink,line width=0.25pt] (-9.5,1)--(-7,3.5)--(-4.5,1)--(-7,-1.5)--cycle;
\filldraw[fill=ink!62,draw=ink,line width=0.25pt] (-6.5,6)--(-4,8.5)--(-1.5,6)--(-4,3.5)--cycle;
\filldraw[fill=ink!62,draw=ink,line width=0.25pt] (-5.5,-5)--(-3,-2.5)--(-0.5,-5)--(-3,-7.5)--cycle;
\filldraw[fill=ink!62,draw=ink,line width=0.25pt] (-2.5,0)--(0,2.5)--(2.5,0)--(0,-2.5)--cycle;
\filldraw[fill=ink!62,draw=ink,line width=0.25pt] (0.5,5)--(3,7.5)--(5.5,5)--(3,2.5)--cycle;
\filldraw[fill=ink!62,draw=ink,line width=0.25pt] (1.5,-6)--(4,-3.5)--(6.5,-6)--(4,-8.5)--cycle;
\filldraw[fill=ink!62,draw=ink,line width=0.25pt] (4.5,-1)--(7,1.5)--(9.5,-1)--(7,-3.5)--cycle;
\filldraw[fill=ink!62,draw=ink,line width=0.25pt] (7.5,4)--(10,6.5)--(12.5,4)--(10,1.5)--cycle;
\filldraw[fill=ink!62,draw=ink,line width=0.25pt] (8.5,-7)--(11,-4.5)--(13.5,-7)--(11,-9.5)--cycle;
\filldraw[fill=ink!48,draw=ink,line width=0.25pt] (-13.5,0)--(-11,2.5)--(-8.5,0)--(-11,-2.5)--cycle;
\filldraw[fill=ink!48,draw=ink,line width=0.25pt] (-10.5,5)--(-8,7.5)--(-5.5,5)--(-8,2.5)--cycle;
\filldraw[fill=ink!48,draw=ink,line width=0.25pt] (-9.5,-6)--(-7,-3.5)--(-4.5,-6)--(-7,-8.5)--cycle;
\filldraw[fill=ink!48,draw=ink,line width=0.25pt] (-6.5,-1)--(-4,1.5)--(-1.5,-1)--(-4,-3.5)--cycle;
\filldraw[fill=ink!48,draw=ink,line width=0.25pt] (-3.5,4)--(-1,6.5)--(1.5,4)--(-1,1.5)--cycle;
\filldraw[fill=ink!48,draw=ink,line width=0.25pt] (-2.5,-7)--(0,-4.5)--(2.5,-7)--(0,-9.5)--cycle;
\filldraw[fill=ink!48,draw=ink,line width=0.25pt] (0.5,-2)--(3,0.5)--(5.5,-2)--(3,-4.5)--cycle;
\filldraw[fill=ink!48,draw=ink,line width=0.25pt] (3.5,3)--(6,5.5)--(8.5,3)--(6,0.5)--cycle;
\filldraw[fill=ink!48,draw=ink,line width=0.25pt] (4.5,-8)--(7,-5.5)--(9.5,-8)--(7,-10.5)--cycle;
\filldraw[fill=ink!48,draw=ink,line width=0.25pt] (6.5,8)--(9,10.5)--(11.5,8)--(9,5.5)--cycle;
\filldraw[fill=ink!48,draw=ink,line width=0.25pt] (7.5,-3)--(10,-0.5)--(12.5,-3)--(10,-5.5)--cycle;
\filldraw[fill=ink!48,draw=ink,line width=0.25pt] (10.5,2)--(13,4.5)--(15.5,2)--(13,-0.5)--cycle;
\filldraw[fill=ink!18,draw=ink,line width=0.25pt] (-13.5,4)--(-12,5.5)--(-10.5,4)--(-12,2.5)--cycle;
\filldraw[fill=ink!18,draw=ink,line width=0.25pt] (-12.5,-7)--(-11,-5.5)--(-9.5,-7)--(-11,-8.5)--cycle;
\filldraw[fill=ink!18,draw=ink,line width=0.25pt] (-9.5,-2)--(-8,-0.5)--(-6.5,-2)--(-8,-3.5)--cycle;
\filldraw[fill=ink!18,draw=ink,line width=0.25pt] (-6.5,3)--(-5,4.5)--(-3.5,3)--(-5,1.5)--cycle;
\filldraw[fill=ink!18,draw=ink,line width=0.25pt] (-2.5,-3)--(-1,-1.5)--(0.5,-3)--(-1,-4.5)--cycle;
\filldraw[fill=ink!18,draw=ink,line width=0.25pt] (0.5,2)--(2,3.5)--(3.5,2)--(2,0.5)--cycle;
\filldraw[fill=ink!18,draw=ink,line width=0.25pt] (3.5,7)--(5,8.5)--(6.5,7)--(5,5.5)--cycle;
\filldraw[fill=ink!18,draw=ink,line width=0.25pt] (4.5,-4)--(6,-2.5)--(7.5,-4)--(6,-5.5)--cycle;
\filldraw[fill=ink!18,draw=ink,line width=0.25pt] (7.5,1)--(9,2.5)--(10.5,1)--(9,-0.5)--cycle;
\filldraw[fill=ink!18,draw=ink,line width=0.25pt] (10.5,6)--(12,7.5)--(13.5,6)--(12,4.5)--cycle;
\filldraw[fill=black!5,draw=ink,line width=0.25pt] (-9.5,2)--(-9,2.5)--(-8.5,2)--(-9,1.5)--cycle;
\filldraw[fill=black!5,draw=ink,line width=0.25pt] (-5.5,-4)--(-5,-3.5)--(-4.5,-4)--(-5,-4.5)--cycle;
\filldraw[fill=black!5,draw=ink,line width=0.25pt] (-2.5,1)--(-2,1.5)--(-1.5,1)--(-2,0.5)--cycle;
\filldraw[fill=black!5,draw=ink,line width=0.25pt] (0.5,6)--(1,6.5)--(1.5,6)--(1,5.5)--cycle;
\filldraw[fill=black!5,draw=ink,line width=0.25pt] (1.5,-5)--(2,-4.5)--(2.5,-5)--(2,-5.5)--cycle;
\filldraw[fill=black!5,draw=ink,line width=0.25pt] (4.5,0)--(5,0.5)--(5.5,0)--(5,-0.5)--cycle;
\filldraw[fill=black!5,draw=ink,line width=0.25pt] (7.5,5)--(8,5.5)--(8.5,5)--(8,4.5)--cycle;
\filldraw[fill=black!5,draw=ink,line width=0.25pt] (8.5,-6)--(9,-5.5)--(9.5,-6)--(9,-6.5)--cycle;
\end{scope}
\node[font=\footnotesize] at (0,-2.5) {height $0$: no gap};
\node[font=\footnotesize] at (8.3,-2.5) {height $\frac12$: the white is $\frac3{38}$ of the plane};
\end{tikzpicture}\par}
\vspace{1pt}
For \(0\le t\le1\) the covered share is \(1-\frac6{19}\,t(1-t)\), and its mean is \(\frac{18}{19}\). Can a less regular pattern lose less between two full layers? With question 3 you can let a computer look. For \(k\le10\) the answer is no: we searched \(D=38k-1\) completely, and a smaller \(D\) would break the bound \(0.950481232\). The next case is \(k=11\), \(D=417\). (Our program: \texttt{20\_octahedra.py}.)

\Part{Where we looked.} {\footnotesize OpenAlex, Hexagon and the web, 24 December 2026; the \href{https://teorth.github.io/optimizationproblems/constants/102b.html}{list of optimization constants}, no.~102b, which keeps the bounds for question 2. Read: Minkowski's pages; Torquato and Jiao; the opening pages of Betke--Henk, Gravel--Elser--Kallus and Dostert and others. Only the abstract or the record: Xiang, Houlberg, Donev, Rogers. Not checked by us: the computer proofs. Our edition: Minkowski, \href{https://openmaths.org/editions/minkowski-diophantische-approximationen/}{\emph{Diophantische Approximationen}}, German and English, pp.~87--88 and 260; the English of the other two passages is made for this page.\par}
\vspace{3pt}{\footnotesize\textbf{Solved it, or know who did?} Tell us: \url{https://github.com/KokunoYumeto/forgotten-open-questions/issues}\par}
\clearpage\endgroup
\clearpage\ifodd\value{page}\else\null\clearpage\fi\renewcommand{\GiftNo}{15}\phantomsection\hypertarget{q-15}{}\label{q-15}\pdfbookmark[1]{15. A cosine polynomial that is never negative}{b-15}\begingroup\let\GiftNewpage\newpage
\LeftPage{Die Antwort kenne ich nicht}{I do not know the answer}{Edmund Landau in his \emph{Handbuch der Lehre von der Verteilung der Primzahlen} (Leipzig 1909), \S~65. He has just proved the prime number theorem with an error term, and wants the best that his method can give. It starts from the inequality \(3+4\cos\varphi+\cos2\varphi\ge0\); another cosine polynomial that is never negative might serve him better.}

\who{Page 251. The question, and a first answer}
\begin{Speak}{ngerman}
Es entsteht nun die Frage, welches hier für alle \(n\) das günstigste \(\beta\) ist, d.\,h.\ welches die untere Grenze \(U\) von
\[\frac{a_0+a_1+a_2+\cdots+a_n}{a_1-a_0}\]
mit den Nebenbedingungen
\[\begin{gathered}a_0+a_1\cos\varphi+\cdots+a_n\cos n\varphi\geq0,\\ 0<a_0<a_1,\ a_2\geq0,\ \cdots,\ a_n\geq0\end{gathered}\]
ist, wo \(n\) nicht gegeben ist, sondern irgend einen positiv-ganzzahligen Wert bedeuten kann. Die Antwort kenne ich nicht, bin aber imstande, das obige Ergebnis \(U\leq7\) schon durch Angabe einer kubischen Funktion zu \(U\leq6\) zu verschärfen: Für
\[n=3,\ a_0=5,\ a_1=8,\ a_2=4,\ a_3=1\]
ist
\[\begin{aligned}g(\varphi)&=5+8\cos\varphi+4\cos2\varphi+\cos3\varphi\\ &=5+8\cos\varphi+4(2\cos^2\varphi-1)+(4\cos^3\varphi-3\cos\varphi)\\ &=1+5\cos\varphi+8\cos^2\varphi+4\cos^3\varphi\\ &=1+5x+8x^2+4x^3\\ &=(1+x)(1+4x+4x^2)\\ &=(1+x)(1+2x)^2\geq0\end{aligned}\]
für \(-1\leq x\leq1\), d.\,h.\ für alle reellen \(\varphi\). Ferner ist \(\frac{a_0+a_1+a_2+a_3}{a_1-a_0}=\frac{18}3=6\) \om.
\switchcolumn
\selectlanguage{english}
The question now is what the most favorable \(\beta\) is over all \(n\), that is, what the greatest lower bound \(U\) of
\[\frac{a_0+a_1+a_2+\cdots+a_n}{a_1-a_0}\]
is subject to the constraints
\[\begin{gathered}a_0+a_1\cos\varphi+\cdots+a_n\cos n\varphi\geq0,\\ 0<a_0<a_1,\ a_2\geq0,\ \cdots,\ a_n\geq0,\end{gathered}\]
where \(n\) is not given but may take any positive integral value. I do not know the answer, but I can sharpen the result \(U\leq7\) above to \(U\leq6\) just by giving a cubic function: for
\[n=3,\ a_0=5,\ a_1=8,\ a_2=4,\ a_3=1\]
we have
\[\begin{aligned}g(\varphi)&=5+8\cos\varphi+4\cos2\varphi+\cos3\varphi\\ &=5+8\cos\varphi+4(2\cos^2\varphi-1)+(4\cos^3\varphi-3\cos\varphi)\\ &=1+5\cos\varphi+8\cos^2\varphi+4\cos^3\varphi\\ &=1+5x+8x^2+4x^3\\ &=(1+x)(1+4x+4x^2)\\ &=(1+x)(1+2x)^2\geq0\end{aligned}\]
for \(-1\leq x\leq1\), that is, for all real \(\varphi\). Furthermore, \(\frac{a_0+a_1+a_2+a_3}{a_1-a_0}=\frac{18}3=6\) \om.
\end{Speak}

\who{Pages 252 and 253. A bound from below}
\begin{Speak}{ngerman}
Es ist wichtig, festzustellen, daß \(U\geq5\) ist. Dies geschieht folgendermaßen. Es ist beständig \(3-4\cos\varphi+\cos2\varphi=\om=2(1-\cos\varphi)^2\geq0\), also bei jedem \(g(\varphi)\), welches die obigen Bedingungen erfüllt,
\[\begin{aligned}0&\leq\int\limits_{-\pi}^{\pi}g(\varphi)(3-4\cos\varphi+\cos2\varphi)d\varphi=\om\\ &=a_0\cdot6\pi-a_1\cdot4\pi+a_2\cdot\pi,\end{aligned}\]
\[a_2\geq4a_1-6a_0,\quad a_0+a_1+a_2\geq5a_1-5a_0\ \om\]
\switchcolumn
\selectlanguage{english}
It is important to establish that \(U\geq5\). This is done as follows. We always have \(3-4\cos\varphi+\cos2\varphi=\om=2(1-\cos\varphi)^2\geq0\), so for any \(g(\varphi)\) satisfying the conditions above,
\[\begin{aligned}0&\leq\int\limits_{-\pi}^{\pi}g(\varphi)(3-4\cos\varphi+\cos2\varphi)d\varphi=\om\\ &=a_0\cdot6\pi-a_1\cdot4\pi+a_2\cdot\pi,\end{aligned}\]
\[a_2\geq4a_1-6a_0,\quad a_0+a_1+a_2\geq5a_1-5a_0\ \om\]
\end{Speak}

\who{Page 891. Notes added at the end of the book}
\begin{Speak}{ngerman}
Nachdem ich a.\,a.\,O.\ das arithmetische Problem auf das Problem der Diskussion von \(U\) zurückgeführt und wie im Text \(5{,}224<U\leq6\) bewiesen hatte, untersuchte mein Freund I.~Schur die obere Abschätzung der Konstante \(U\) genauer \om. Ganz kürzlich beschäftigte sich Herr O.~Toeplitz erfolgreich mit der Verbesserung der Abschätzung von \(U\) nach unten \om.
\switchcolumn
\selectlanguage{english}
After I had reduced the arithmetical problem in the papers just cited to that of investigating \(U\) and proved \(5.224<U\leq6\) as in the text, my friend I.~Schur examined the upper estimate for the constant \(U\) more closely \om. Quite recently Mr.~O.~Toeplitz took up the problem of improving the lower estimate for \(U\), with success \om.
\end{Speak}
{\footnotesize Schur found \(U<5.916\) with a polynomial of degree 7, Toeplitz \(U>5.49\).\par}

\begin{Words}
\emph{untere Grenze}: the greatest lower bound, the infimum. Whether it is reached is left open by the word.\enskip
\(x\) is \(\cos\varphi\).\enskip
\(\beta\): the exponent in \(\left|\frac{\zeta'(s)}{\zeta(s)}\right|<b\log^At\) for \(s=\sigma+ti\), \(t\ge3\), \(\sigma\ge1-\frac1{c\log^\beta t}\) (p.~244). An admissible \(g\) gives \(\beta=\frac{g(0)}{a_1-a_0}+1\), and then the number \(\pi(x)\) of primes up to \(x\) is \(\int_2^x\frac{du}{\log u}\) with an error of the order of \(xe^{-\sqrt[\gamma]{\log x}}\), for every \(\gamma>\beta+1\).
\end{Words}

\RightPage{How small can \(g(0)\) be, if \(g\ge0\) and \(a_1=a_0+1\)?}
\begin{Question}
Call a cosine polynomial \(g(\varphi)=a_0+a_1\cos\varphi+\dots+a_n\cos n\varphi\) \emph{admissible} if \(g(\varphi)\ge0\) for all real \(\varphi\), if \(0<a_0<a_1\), and if \(a_2,\dots,a_n\ge0\). Let
\[U_n=\min\frac{g(0)}{a_1-a_0}\ \text{ over the admissible \(g\) of degree at most \(n\)},\qquad U=\inf_n U_n .\]
\begin{enumerate}[leftmargin=*,label=\textbf{\arabic*.},itemsep=1pt,topsep=2pt]
\item \textbf{Landau's question.} What is \(U\)? Its first digits are \(5.89760\) (see below); a formula, or a description by a finite system of equations, is not known to us.
\item \textbf{The extremal series.} Some continuous \(g=\sum_{k\ge0}a_k\cos k\varphi\), with infinitely many terms, has \(g(0)=U\,(a_1-a_0)\). Is it unique up to a factor? Which of its coefficients are zero?
\item \textbf{The pauses.} It is known that \(U_3=U_4=U_5\) and \(U_7=U_8=U_9\). In our computation, \(U_n<U_{n-1}\) holds up to \(n=12\) for \(n=3,6,7,10\) only, and from \(n=13\) to 53 exactly when \(n\) ends in 0, 3, 4, 6 or 7; at \(n=54\) this rule breaks. For which \(n\) does the degree help? Does \(U_n=U_{n-1}\) hold infinitely often?
\end{enumerate}
\end{Question}

\Part{From their words to ours.} The \emph{untere Grenze} is the infimum, and \(a_0+\dots+a_n=g(0)\). A polynomial \(g\ge0\) with \(a_k\ge0\) is both nonnegative and positive definite. Landau's use for \(U\) is past: Part Four of his book reaches a better error term by another route, and in November 2026 the Riemann hypothesis was proved (L.~Alp\"oge with Claude, checked in Lean). The question about polynomials stays as it was.

\Part{What has happened since.} L.~Tschakaloff (1923, in Bulgarian, and 1940) found \(U_2=7\), \(U_3=U_4=U_5=6\), \(U_6=5.92983\ldots\), \(U_7=U_8=U_9=5.90529\ldots\) Landau came back to the question in 1933 with a proof of \(U_5\ge6\) in three lines (\href{https://www.numdam.org/item/ASNSP_1933_2_2_2_209_0/}{Annali di Pisa (2) 2, 209--210}). From below, B.\,L. van der Waerden (1949) proved \(U\ge5.8642\), and V.\,V. Arestov and V.\,P. Kondrat'ev (1990) \(U>5.8726\), the best printed bound we found. Sz.\,Gy. R\'ev\'esz (Serdica Math.~J.\ 33, 2007, 125--162; \href{https://users.renyi.hu/~revesz/PNTandLEPlong.pdf}{longer notes}) tells the history, explains why the infimum is reached by a continuous function, and asks further questions. M.~Kim (\href{https://hexagonmath.org/abs/2611.01128}{hexagon:2611.01128}, November 2026, written with AI, main theorem checked in Lean) shows: for given \(a_0,a_1\) with \(a_1/a_0>4/3\) no polynomial has the least \(g(0)\). If \(a_1/a_0\le4/3\), the quotient is at least \(\frac{a_1+a_0}{a_1-a_0}\ge7\). So no polynomial reaches \(U\). A sister of \(U\), the infimum \(V\) of \((a_1+\dots+a_n)/(\sqrt{a_1}-\sqrt{a_0})^2\), which lies between \(34.468\) and \(34.489\), has had more attention, because it enters explicit zero-free regions.

\Part{Why it is hard.} Landau's three lines test \(g\) at two angles: \(0\le3g(\pi)+4g(\tfrac{2\pi}3)=7a_0-5a_1+a_2+a_3+a_4-5a_5\), so \(g(0)\ge6(a_1-a_0)\) up to degree 5. For all degrees at once, no finite set of angles will do. By Dirichlet's approximation theorem some large \(k\) makes all the \(\cos k\varphi_j\) nearly 1, and \(a_k\) spoils the estimate unless the weights add up to at most 1; then only \(U\ge2\) comes out. One needs a density on the whole circle, like Landau's \(3-4\cos\varphi+\cos2\varphi\) on the left, which gives \(U\ge5\). We know of no guess for the best one.

\Part{A first evening.} Both sides are linear programs. This gives \texttt{upper(3)[0]} \(=6\), \texttt{upper(7)[0]} \(=5.90529\) and \texttt{lower(60)} \(=5.89627\), which is already better than the printed bound:
\begin{tcolorbox}[colback=white,colframe=black!25,boxrule=0.3pt,arc=1pt,left=3pt,right=2pt,top=0pt,bottom=0pt]
\scriptsize
\begin{verbatim}
import numpy as np
from scipy.optimize import linprog
def upper(n, M=4000):   # best g of degree n, tested at M+1 angles: the quotient, and a_0, ..., a_n
    t = np.linspace(0, np.pi, M + 1); C = np.cos(np.outer(t, np.arange(n + 1)))
    r = linprog(np.ones(n + 1), -C, 0*t, [[-1, 1] + [0]*(n - 1)], [1]); return r.fun, r.x
def lower(N):           # best density that is linear between N nodes: a bound for every degree
    k = np.arange(N); m = (np.sinc(k/N)**2)[:, None]*np.cos(2*np.pi/N*np.outer(k, np.arange(N//2 + 1)))
    return 1 - linprog(m[1], np.vstack([m[0] + m[1], m[2:]]), [2] + [1]*(N - 2)).fun
\end{verbatim}
\end{tcolorbox}
With degree 200, 960 nodes and a check of the rounding we get \(5.897605<U<5.897607\) (our program \texttt{05\_landau\_U.py}, with the proof that it needs). Print the \(a_k\) for \(n=50\): many are zero. When the last one is zero, we have a pause of question 3.

\vspace{2pt}
\begin{minipage}{0.545\textwidth}\centering
\begin{tikzpicture}[font=\scriptsize]
\draw[black!60] (0,0)--(8.350,0);\draw[black!60] (0,0)--(0,3.404);
\draw[black!60] (0.000,0)--++(0,-0.06) node[below]{$0^\circ$};
\draw[black!60] (2.733,0)--++(0,-0.06) node[below]{$60^\circ$};
\draw[black!60] (5.467,0)--++(0,-0.06) node[below]{$120^\circ$};
\draw[black!60] (8.200,0)--++(0,-0.06) node[below]{$180^\circ$};
\draw[black!60] (0,0.000)--++(-0.06,0) node[left]{$0$};
\draw[black!60] (0,0.920)--++(-0.06,0) node[left]{$2$};
\draw[black!60] (0,1.840)--++(-0.06,0) node[left]{$4$};
\draw[black!60] (0,3.220)--++(-0.06,0) node[left]{$7$};\draw[black!60] (0,2.760)--++(-0.06,0);\node[left,yshift=2.4pt] at (-0.06,2.760){$6$};\draw[ink] (0,2.713)--++(-0.06,0);\node[left,ink,yshift=-3pt] at (-0.06,2.713){$5.8976$};
\draw[black!45,densely dotted,line width=0.7pt] (0.000,3.220) -- (0.091,3.218) -- (0.182,3.211) -- (0.273,3.200) -- (0.364,3.184) -- (0.456,3.164) -- (0.547,3.140) -- (0.638,3.112) -- (0.729,3.079) -- (0.820,3.042) -- (0.911,3.002) -- (1.002,2.958) -- (1.093,2.910) -- (1.184,2.858) -- (1.276,2.804) -- (1.367,2.746) -- (1.458,2.685) -- (1.549,2.622) -- (1.640,2.556) -- (1.731,2.487) -- (1.822,2.417) -- (1.913,2.344) -- (2.004,2.270) -- (2.096,2.194) -- (2.187,2.118) -- (2.278,2.040) -- (2.369,1.961) -- (2.460,1.882) -- (2.551,1.802) -- (2.642,1.722) -- (2.733,1.643) -- (2.824,1.564) -- (2.916,1.485) -- (3.007,1.407) -- (3.098,1.330) -- (3.189,1.254) -- (3.280,1.179) -- (3.371,1.106) -- (3.462,1.035) -- (3.553,0.965) -- (3.644,0.897) -- (3.736,0.831) -- (3.827,0.768) -- (3.918,0.707) -- (4.009,0.648) -- (4.100,0.591) -- (4.191,0.538) -- (4.282,0.487) -- (4.373,0.438) -- (4.464,0.392) -- (4.556,0.349) -- (4.647,0.309) -- (4.738,0.271) -- (4.829,0.237) -- (4.920,0.204) -- (5.011,0.175) -- (5.102,0.148) -- (5.193,0.124) -- (5.284,0.102) -- (5.376,0.083) -- (5.467,0.066) -- (5.558,0.051) -- (5.649,0.038) -- (5.740,0.028) -- (5.831,0.019) -- (5.922,0.012) -- (6.013,0.007) -- (6.104,0.003) -- (6.196,0.001) -- (6.287,0.000) -- (6.378,0.000) -- (6.469,0.002) -- (6.560,0.004) -- (6.651,0.007) -- (6.742,0.010) -- (6.833,0.014) -- (6.924,0.019) -- (7.016,0.023) -- (7.107,0.028) -- (7.198,0.033) -- (7.289,0.038) -- (7.380,0.043) -- (7.471,0.047) -- (7.562,0.051) -- (7.653,0.055) -- (7.744,0.058) -- (7.836,0.061) -- (7.927,0.063) -- (8.018,0.064) -- (8.109,0.065) -- (8.200,0.066);
\draw[black!75,densely dashed,line width=0.6pt] (0.000,2.760) -- (0.091,2.757) -- (0.182,2.748) -- (0.273,2.732) -- (0.364,2.711) -- (0.456,2.684) -- (0.547,2.651) -- (0.638,2.612) -- (0.729,2.569) -- (0.820,2.520) -- (0.911,2.466) -- (1.002,2.408) -- (1.093,2.345) -- (1.184,2.279) -- (1.276,2.209) -- (1.367,2.136) -- (1.458,2.060) -- (1.549,1.981) -- (1.640,1.901) -- (1.731,1.819) -- (1.822,1.736) -- (1.913,1.652) -- (2.004,1.568) -- (2.096,1.483) -- (2.187,1.399) -- (2.278,1.316) -- (2.369,1.233) -- (2.460,1.152) -- (2.551,1.073) -- (2.642,0.995) -- (2.733,0.920) -- (2.824,0.847) -- (2.916,0.777) -- (3.007,0.709) -- (3.098,0.645) -- (3.189,0.584) -- (3.280,0.525) -- (3.371,0.471) -- (3.462,0.419) -- (3.553,0.371) -- (3.644,0.327) -- (3.736,0.285) -- (3.827,0.248) -- (3.918,0.213) -- (4.009,0.182) -- (4.100,0.153) -- (4.191,0.128) -- (4.282,0.106) -- (4.373,0.086) -- (4.464,0.069) -- (4.556,0.054) -- (4.647,0.041) -- (4.738,0.031) -- (4.829,0.022) -- (4.920,0.015) -- (5.011,0.010) -- (5.102,0.006) -- (5.193,0.003) -- (5.284,0.001) -- (5.376,0.000) -- (5.467,0.000) -- (5.558,0.000) -- (5.649,0.001) -- (5.740,0.002) -- (5.831,0.003) -- (5.922,0.004) -- (6.013,0.006) -- (6.104,0.007) -- (6.196,0.008) -- (6.287,0.009) -- (6.378,0.010) -- (6.469,0.011) -- (6.560,0.011) -- (6.651,0.011) -- (6.742,0.011) -- (6.833,0.011) -- (6.924,0.011) -- (7.016,0.010) -- (7.107,0.009) -- (7.198,0.008) -- (7.289,0.007) -- (7.380,0.006) -- (7.471,0.005) -- (7.562,0.004) -- (7.653,0.003) -- (7.744,0.002) -- (7.836,0.001) -- (7.927,0.001) -- (8.018,0.000) -- (8.109,0.000) -- (8.200,0.000);
\draw[ink,line width=0.9pt] (0.000,2.713) -- (0.091,2.709) -- (0.182,2.697) -- (0.273,2.677) -- (0.364,2.650) -- (0.456,2.616) -- (0.547,2.576) -- (0.638,2.530) -- (0.729,2.479) -- (0.820,2.423) -- (0.911,2.363) -- (1.002,2.299) -- (1.093,2.232) -- (1.184,2.162) -- (1.276,2.089) -- (1.367,2.015) -- (1.458,1.939) -- (1.549,1.862) -- (1.640,1.784) -- (1.731,1.705) -- (1.822,1.626) -- (1.913,1.546) -- (2.004,1.466) -- (2.096,1.385) -- (2.187,1.305) -- (2.278,1.225) -- (2.369,1.145) -- (2.460,1.066) -- (2.551,0.987) -- (2.642,0.910) -- (2.733,0.835) -- (2.824,0.761) -- (2.916,0.689) -- (3.007,0.619) -- (3.098,0.552) -- (3.189,0.488) -- (3.280,0.427) -- (3.371,0.370) -- (3.462,0.317) -- (3.553,0.268) -- (3.644,0.224) -- (3.736,0.185) -- (3.827,0.149) -- (3.918,0.119) -- (4.009,0.092) -- (4.100,0.069) -- (4.191,0.051) -- (4.282,0.035) -- (4.373,0.023) -- (4.464,0.015) -- (4.556,0.008) -- (4.647,0.004) -- (4.738,0.002) -- (4.829,0.000) -- (4.920,0.000) -- (5.011,0.000) -- (5.102,0.000) -- (5.193,0.000) -- (5.284,0.000) -- (5.376,0.000) -- (5.467,0.000) -- (5.558,0.000) -- (5.649,0.000) -- (5.740,0.000) -- (5.831,0.000) -- (5.922,0.000) -- (6.013,0.000) -- (6.104,0.000) -- (6.196,0.000) -- (6.287,0.000) -- (6.378,0.000) -- (6.469,0.000) -- (6.560,0.000) -- (6.651,0.000) -- (6.742,0.000) -- (6.833,0.000) -- (6.924,0.000) -- (7.016,0.000) -- (7.107,0.000) -- (7.198,0.000) -- (7.289,0.000) -- (7.380,0.000) -- (7.471,-0.000) -- (7.562,0.000) -- (7.653,0.000) -- (7.744,-0.000) -- (7.836,0.000) -- (7.927,0.000) -- (8.018,0.000) -- (8.109,0.000) -- (8.200,0.000);
\fill[white] (3.85,0.78) rectangle (8.27,3.4);\draw[black!40] (4.2,1.1) rectangle (8.15,3.3);
\begin{scope}\clip (4.2,1.1) rectangle (8.15,3.3);
\draw[black!45,densely dotted,line width=0.7pt] (4.674,7.529) -- (4.713,7.219) -- (4.753,6.917) -- (4.793,6.623) -- (4.832,6.338) -- (4.872,6.060) -- (4.911,5.791) -- (4.950,5.529) -- (4.990,5.276) -- (5.030,5.031) -- (5.069,4.794) -- (5.109,4.566) -- (5.148,4.345) -- (5.188,4.133) -- (5.227,3.929) -- (5.267,3.733) -- (5.306,3.545) -- (5.346,3.365) -- (5.385,3.192) -- (5.425,3.028) -- (5.464,2.872) -- (5.504,2.723) -- (5.543,2.581) -- (5.583,2.447) -- (5.622,2.321) -- (5.662,2.202) -- (5.701,2.089) -- (5.740,1.984) -- (5.780,1.886) -- (5.819,1.794) -- (5.859,1.709) -- (5.899,1.630) -- (5.938,1.558) -- (5.978,1.491) -- (6.017,1.431) -- (6.056,1.376) -- (6.096,1.327) -- (6.136,1.283) -- (6.175,1.245) -- (6.215,1.211) -- (6.254,1.182) -- (6.293,1.158) -- (6.333,1.139) -- (6.373,1.123) -- (6.412,1.112) -- (6.452,1.104) -- (6.491,1.101) -- (6.530,1.100) -- (6.570,1.103) -- (6.610,1.109) -- (6.649,1.118) -- (6.689,1.130) -- (6.728,1.144) -- (6.768,1.160) -- (6.807,1.179) -- (6.847,1.199) -- (6.886,1.221) -- (6.925,1.244) -- (6.965,1.269) -- (7.005,1.295) -- (7.044,1.322) -- (7.084,1.350) -- (7.123,1.378) -- (7.162,1.407) -- (7.202,1.436) -- (7.242,1.465) -- (7.281,1.495) -- (7.321,1.524) -- (7.360,1.552) -- (7.399,1.581) -- (7.439,1.608) -- (7.479,1.635) -- (7.518,1.661) -- (7.558,1.686) -- (7.597,1.710) -- (7.636,1.733) -- (7.676,1.754) -- (7.716,1.774) -- (7.755,1.793) -- (7.795,1.810) -- (7.834,1.826) -- (7.873,1.840) -- (7.913,1.852) -- (7.953,1.862) -- (7.992,1.870) -- (8.032,1.877) -- (8.071,1.882) -- (8.111,1.885) -- (8.150,1.886);
\draw[black!75,densely dashed,line width=0.6pt] (4.200,5.006) -- (4.240,4.754) -- (4.279,4.513) -- (4.319,4.282) -- (4.358,4.060) -- (4.397,3.849) -- (4.437,3.647) -- (4.477,3.454) -- (4.516,3.271) -- (4.556,3.098) -- (4.595,2.933) -- (4.635,2.778) -- (4.674,2.631) -- (4.713,2.493) -- (4.753,2.363) -- (4.793,2.241) -- (4.832,2.127) -- (4.872,2.021) -- (4.911,1.922) -- (4.950,1.830) -- (4.990,1.745) -- (5.030,1.667) -- (5.069,1.596) -- (5.109,1.530) -- (5.148,1.470) -- (5.188,1.416) -- (5.227,1.367) -- (5.267,1.324) -- (5.306,1.285) -- (5.346,1.250) -- (5.385,1.220) -- (5.425,1.194) -- (5.464,1.172) -- (5.504,1.153) -- (5.543,1.138) -- (5.583,1.125) -- (5.622,1.116) -- (5.662,1.108) -- (5.701,1.104) -- (5.740,1.101) -- (5.780,1.100) -- (5.819,1.101) -- (5.859,1.103) -- (5.899,1.107) -- (5.938,1.111) -- (5.978,1.117) -- (6.017,1.123) -- (6.056,1.130) -- (6.096,1.138) -- (6.136,1.145) -- (6.175,1.153) -- (6.215,1.161) -- (6.254,1.169) -- (6.293,1.177) -- (6.333,1.185) -- (6.373,1.192) -- (6.412,1.199) -- (6.452,1.205) -- (6.491,1.211) -- (6.530,1.217) -- (6.570,1.221) -- (6.610,1.226) -- (6.649,1.229) -- (6.689,1.232) -- (6.728,1.234) -- (6.768,1.235) -- (6.807,1.236) -- (6.847,1.236) -- (6.886,1.235) -- (6.925,1.234) -- (6.965,1.232) -- (7.005,1.229) -- (7.044,1.226) -- (7.084,1.222) -- (7.123,1.218) -- (7.162,1.213) -- (7.202,1.208) -- (7.242,1.203) -- (7.281,1.197) -- (7.321,1.192) -- (7.360,1.186) -- (7.399,1.179) -- (7.439,1.173) -- (7.479,1.167) -- (7.518,1.160) -- (7.558,1.154) -- (7.597,1.148) -- (7.636,1.142) -- (7.676,1.137) -- (7.716,1.131) -- (7.755,1.126) -- (7.795,1.121) -- (7.834,1.117) -- (7.873,1.113) -- (7.913,1.110) -- (7.953,1.107) -- (7.992,1.104) -- (8.032,1.102) -- (8.071,1.101) -- (8.111,1.100) -- (8.150,1.100);
\draw[ink,line width=0.9pt] (4.200,3.782) -- (4.240,3.538) -- (4.279,3.308) -- (4.319,3.091) -- (4.358,2.887) -- (4.397,2.697) -- (4.437,2.519) -- (4.477,2.353) -- (4.516,2.200) -- (4.556,2.058) -- (4.595,1.929) -- (4.635,1.811) -- (4.674,1.704) -- (4.713,1.608) -- (4.753,1.522) -- (4.793,1.446) -- (4.832,1.380) -- (4.872,1.323) -- (4.911,1.274) -- (4.950,1.233) -- (4.990,1.198) -- (5.030,1.170) -- (5.069,1.148) -- (5.109,1.131) -- (5.148,1.119) -- (5.188,1.110) -- (5.227,1.105) -- (5.267,1.102) -- (5.306,1.100) -- (5.346,1.100) -- (5.385,1.100) -- (5.425,1.100) -- (5.464,1.100) -- (5.504,1.100) -- (5.543,1.100) -- (5.583,1.100) -- (5.622,1.100) -- (5.662,1.100) -- (5.701,1.100) -- (5.740,1.100) -- (5.780,1.100) -- (5.819,1.100) -- (5.859,1.100) -- (5.899,1.100) -- (5.938,1.100) -- (5.978,1.100) -- (6.017,1.100) -- (6.056,1.100) -- (6.096,1.100) -- (6.136,1.100) -- (6.175,1.100) -- (6.215,1.100) -- (6.254,1.100) -- (6.293,1.100) -- (6.333,1.100) -- (6.373,1.100) -- (6.412,1.100) -- (6.452,1.100) -- (6.491,1.100) -- (6.530,1.100) -- (6.570,1.100) -- (6.610,1.100) -- (6.649,1.100) -- (6.689,1.100) -- (6.728,1.100) -- (6.768,1.100) -- (6.807,1.100) -- (6.847,1.100) -- (6.886,1.100) -- (6.925,1.100) -- (6.965,1.100) -- (7.005,1.100) -- (7.044,1.100) -- (7.084,1.100) -- (7.123,1.100) -- (7.162,1.100) -- (7.202,1.100) -- (7.242,1.100) -- (7.281,1.100) -- (7.321,1.100) -- (7.360,1.100) -- (7.399,1.100) -- (7.439,1.100) -- (7.479,1.100) -- (7.518,1.100) -- (7.558,1.100) -- (7.597,1.100) -- (7.636,1.100) -- (7.676,1.100) -- (7.716,1.100) -- (7.755,1.100) -- (7.795,1.100) -- (7.834,1.100) -- (7.873,1.100) -- (7.913,1.100) -- (7.953,1.100) -- (7.992,1.100) -- (8.032,1.100) -- (8.071,1.100) -- (8.111,1.100) -- (8.150,1.100);
\end{scope}
\draw[black!40] (4.595,1.1)--++(0,-0.05) node[below,black]{$90^\circ$};
\draw[black!40] (5.780,1.1)--++(0,-0.05) node[below,black]{$120^\circ$};
\draw[black!40] (6.965,1.1)--++(0,-0.05) node[below,black]{$150^\circ$};
\draw[black!40] (8.150,1.1)--++(0,-0.05) node[below,black]{$180^\circ$};
\node[left] at (4.23,1.15){$0$};\node[left] at (4.23,3.3){$0.4$};
\end{tikzpicture}\par
{\scriptsize \(g(\varphi)\) for \(0\le\varphi\le180^\circ\), scaled so that \(a_1-a_0=1\): the height at 0 is Landau's quotient. Dotted: his \(17+24\cos\varphi+8\cos2\varphi\), the best of degree 2. Dashed: his cubic. Red: the best of degree 50. The small picture enlarges the end.\par}
\end{minipage}\hfill
\begin{minipage}{0.435\textwidth}\footnotesize\centering
\begin{tabular}{@{}rlrl@{}}\toprule
\(n\) & \(U_n\) & \(n\) & \(U_n\)\\\midrule
2 & 7 & 14 & 5.898596\\
3 & 6 & 16 & 5.898590\\
6 & 5.929839 & 17 & 5.898093\\
7 & 5.905291 & 20 & 5.897906\\
10 & 5.900690 & 23 & 5.897809\\
13 & 5.899168 & 24 & 5.897767\\\bottomrule
\end{tabular}\par\vspace{2pt}
{\scriptsize Our computation: every \(n\le25\) at which \(U_n\) drops.\par}
\end{minipage}
\vspace{3pt}

\Part{Where we looked.} {\footnotesize OpenAlex, Hexagon and the web, 24 December 2026. Read: \S~65 and its notes; Landau 1933 and 1936; R\'ev\'esz's longer notes, \S\S~9 and 12; Kim. Known to us only through R\'ev\'esz: Tschakaloff, van der Waerden, Arestov and Kondrat'ev. Our edition of the \href{https://github.com/KokunoYumeto/modern-latex-manuscripts/tree/main/editions/landau}{\emph{Handbuch}}, German and English, pp.~216--219, 721--723, 962--965, 1463--1465.\par}
\vspace{2pt}{\footnotesize\textbf{Solved it, or know who did?} Tell us: \url{https://github.com/KokunoYumeto/forgotten-open-questions/issues}\par}
\clearpage\endgroup
\clearpage\ifodd\value{page}\else\null\clearpage\fi\renewcommand{\GiftNo}{16}\phantomsection\hypertarget{q-16}{}\label{q-16}\pdfbookmark[1]{16. How many configurations can be drawn?}{b-16}\begingroup\let\GiftNewpage\newpage
\LeftPage{nur ein verschwindend kleiner Teil}{only a vanishingly small fraction}{Ernst Steinitz (1871--1928), in his article \emph{Konfigurationen der projektiven Geometrie} for the \emph{Encyklop\"adie der mathematischen Wissenschaften} (III\,AB\,5a), finished in April 1910; from section~2, pp.~484--485, on the problem of listing all configurations, which Theodor Reye had set. Our edition: \href{https://github.com/KokunoYumeto/modern-latex-manuscripts/tree/main/editions/steinitz/reader_german_english}{Steinitz, \emph{Mathematical Papers}}, pp.~451--452 (German) and 899 (English).}

\who{Steinitz, 1910: which schemas can be drawn?}
\begin{Speak}{ngerman}
Der sich zun\"achst darbietende Weg, um alle zu einem bestimmten Symbol \((p_\gamma, g_\pi)\) geh\"origen Konfigurationen zu erhalten, ist der, da\ss{} man von der Aufstellung aller m\"oglichen schematischen Konfigurationen ausgeht und dann untersucht, ob sich dieselben geometrisch realisieren lassen. Was den zweiten Teil der Aufgabe betrifft, so ist zun\"achst festzusetzen, was man unter geometrischer Existenz bei Konfigurationen versteht. Am nat\"urlichsten d\"urfte die Forderung sein, da\ss{} die geometrische Konfiguration \(p\) \emph{verschiedene} Punkte, \(g\) \emph{verschiedene} Geraden enth\"alt, und da\ss{} auch \emph{nur} solche Inzidenzen zwischen ihnen statthaben, welche das Schema vorschreibt. Diesen Umst\"anden tragen die den schematischen Konfigurationen auferlegten Bedingungen nur zum Teil Rechnung. Ber\"ucksichtigt man, da\ss{} bei der Konstruktion 4 Punkte, von denen den Bedingungen der Konfiguration gem\"a\ss{} keine 3 in einer Geraden liegen, willk\"urlich angenommen werden d\"urfen (wofern die Konfiguration \"uberhaupt geometrisch existieren soll), da\ss{} ferner die vorgeschriebenen Inzidenzen \(p\gamma = g\pi\) Bedingungen darstellen, denen gem\"a\ss{} die \"ubrigen \(p + g - 4\) Elemente zu w\"ahlen sind, so erkennt man, da\ss{} im Falle \(2(p + g) - p\gamma - 8 < 0\), falls zwischen den Inzidenzbedingungen nicht Abh\"angigkeiten in gen\"ugender Anzahl stattfinden, die Konfiguration geometrisch nicht realisierbar ist. Die Vermutung, da\ss{} solche Abh\"angigkeiten nur in einer Minderzahl von F\"allen auftreten, wird durch die Pr\"ufung der Konfigurationen mit einer kleinen Anzahl von Elementen verst\"arkt. \textbf{Es darf als wahrscheinlich gelten, da\ss{} unter allen schematischen Konfigurationen \((p_\gamma, g_\pi)\), bei denen \(2(p + g) - p\gamma - 8 < 0\) ist, nur ein verschwindend kleiner Teil geometrisch herstellbar ist.} Die vom Schema ausgehende Behandlung scheint daher in gr\"o\ss{}erem Umfange nur zweckm\"a\ss{}ig bei denjenigen Klassen von Konfigurationen, deren Indizes die Ungleichung \(2(\pi + \gamma) - \pi\gamma > 0\) erf\"ullen.
\switchcolumn\selectlanguage{english}
The most immediate way to find all the configurations belonging to a given symbol \((p_\gamma, g_\pi)\) is to list all possible schematic configurations first and then see whether they can be realized geometrically. For this second part of the task, we must first settle what is meant by geometric existence for configurations. The most natural requirement would seem to be that the geometric configuration contain \(p\) \emph{distinct} points and \(g\) \emph{distinct} lines, and that \emph{only} the incidences prescribed by the schema occur among them. The conditions imposed on schematic configurations take account of these requirements only in part. In the construction, 4 points, no 3 of which lie on a line under the conditions of the configuration, may be chosen arbitrarily (if the configuration is to exist geometrically at all). If we bear this in mind and also that the prescribed incidences impose \(p\gamma = g\pi\) conditions according to which the remaining \(p + g - 4\) elements must be chosen, we see that in the case \(2(p + g) - p\gamma - 8 < 0\) the configuration cannot be realized geometrically unless there are enough dependencies among the conditions of incidence. Examining configurations with a small number of elements lends support to the conjecture that such dependencies occur in only a minority of cases. \textbf{It seems likely that of all schematic configurations \((p_\gamma, g_\pi)\) for which \(2(p + g) - p\gamma - 8 < 0\), only a vanishingly small fraction can be constructed geometrically.} On any large scale, then, the approach that starts from the schema seems useful only for those classes of configurations whose indices satisfy the inequality \(2(\pi + \gamma) - \pi\gamma > 0\).
\end{Speak}

\begin{Words}
\emph{Konfiguration} \((p_\gamma,g_\pi)\): \(p\) points and \(g\) lines, \(\gamma\) lines through every point and \(\pi\) points on every line. If \(p=g=n\) and \(\gamma=\pi=\kappa\) he writes \(n_\kappa\). \emph{schematische Konfiguration}: only the table that says which point lies on which line; no two lines have more than one point in common. \emph{geometrisch realisierbar, herstellbar}: to be had with points and straight lines in the projective plane (Steinitz allows complex coordinates, noting when a drawing is real), all different, and no incidences beyond those of the table. \emph{Inzidenz}: a point lies on a line. \emph{Abh\"angigkeiten}: some incidences follow from the others, as in the theorems of Pappus and Desargues.
\end{Words}

\vspace{10pt}
\begin{minipage}[c]{0.45\linewidth}\centering
\begin{tikzpicture}[x=1.22cm,y=1.22cm]
\useasboundingbox (-2.9,-2.65) rectangle (2.9,2.9);
\draw[ink,line width=0.55pt] (-2.762,-0.714)--(0.081,2.852);
\draw[ink,line width=0.55pt] (-1.164,-2.604)--(-2.179,1.841);
\draw[ink,line width=0.55pt] (1.310,-2.534)--(-2.798,-0.556);
\draw[ink,line width=0.55pt] (2.798,-0.556)--(-1.310,-2.534);
\draw[ink,line width=0.55pt] (2.179,1.841)--(1.164,-2.604);
\draw[ink,line width=0.55pt] (-0.081,2.852)--(2.762,-0.714);
\draw[ink,line width=0.55pt] (-2.280,1.715)--(2.280,1.715);
\draw[black!65,line width=0.55pt] (1.605,-1.243)--(-1.972,0.480);
\draw[black!65,line width=0.55pt] (1.972,0.480)--(-1.605,-1.243);
\draw[black!65,line width=0.55pt] (0.855,1.841)--(-0.029,-2.030);
\draw[black!65,line width=0.55pt] (-0.907,1.816)--(1.569,-1.288);
\draw[black!65,line width=0.55pt] (-1.985,0.423)--(1.985,0.423);
\draw[black!65,line width=0.55pt] (-1.569,-1.288)--(0.907,1.816);
\draw[black!65,line width=0.55pt] (0.029,-2.030)--(-0.855,1.841);
\draw[black!35,line width=0.55pt] (2.231,1.816)--(-1.274,-2.579);
\draw[black!35,line width=0.55pt] (-0.029,2.877)--(1.222,-2.604);
\draw[black!35,line width=0.55pt] (-2.267,1.771)--(2.798,-0.668);
\draw[black!35,line width=0.55pt] (-2.798,-0.668)--(2.267,1.771);
\draw[black!35,line width=0.55pt] (-1.222,-2.604)--(0.029,2.877);
\draw[black!35,line width=0.55pt] (1.274,-2.579)--(-2.231,1.816);
\draw[black!35,line width=0.55pt] (2.811,-0.612)--(-2.811,-0.612);
\fill[black] (0.000,2.750) circle (1.7pt);
\fill[black] (-2.150,1.715) circle (1.7pt);
\fill[black] (-2.681,-0.612) circle (1.7pt);
\fill[black] (-1.193,-2.478) circle (1.7pt);
\fill[black] (1.193,-2.478) circle (1.7pt);
\fill[black] (2.681,-0.612) circle (1.7pt);
\fill[black] (2.150,1.715) circle (1.7pt);
\fill[black] (-1.855,0.423) circle (1.7pt);
\fill[black] (-1.488,-1.187) circle (1.7pt);
\fill[black] (-0.000,-1.903) circle (1.7pt);
\fill[black] (1.488,-1.187) circle (1.7pt);
\fill[black] (1.855,0.423) circle (1.7pt);
\fill[black] (0.826,1.715) circle (1.7pt);
\fill[black] (-0.826,1.715) circle (1.7pt);
\fill[black] (0.295,-0.612) circle (1.7pt);
\fill[black] (0.662,-0.151) circle (1.7pt);
\fill[black] (0.531,0.423) circle (1.7pt);
\fill[black] (-0.000,0.679) circle (1.7pt);
\fill[black] (-0.531,0.423) circle (1.7pt);
\fill[black] (-0.662,-0.151) circle (1.7pt);
\fill[black] (-0.295,-0.612) circle (1.7pt);
\end{tikzpicture}
\end{minipage}\hfill
\begin{minipage}[c]{0.52\linewidth}
\includegraphics[width=\linewidth]{q16_steinitz_strip.png}\par\vspace{1pt}
{\scriptsize\centering The sentence as printed in 1910, p.~485.\par}\vspace{8pt}
{\small\textbf{Left: a \(21_4\) that exists all the same.} It has \(2\cdot 42-8=76\) free coordinates and 84 conditions, eight too many. Felix Klein had studied the table; B.~Gr\"unbaum and J.\,F.~Rigby drew it with real lines in 1990. The points form three regular heptagons. It is not even rigid: it moves in ways that are no projective maps (\href{https://doi.org/10.1017/fms.2026.10254}{L.\,W.~Berman, G.~G\'evay, J.~Richter-Gebert and S.~Tabachnikov, 2026}).\par}
\end{minipage}

\RightPage{Can almost no schema \(n_4\) be drawn with straight lines?}
\begin{Question}
A \emph{schema} \(n_4\) consists of \(n\) points and \(n\) lines, which are only names, and says which point lies on which line: 4 points on every line, 4 lines through every point, and never two points in common for two lines. It can be \emph{drawn} if there are \(n\) different points and \(n\) different straight lines in the real projective plane with exactly these incidences. Let \(S(n)\) be the number of schemas \(n_4\) up to renaming, and \(D(n)\) the number of those that can be drawn.
\begin{enumerate}[leftmargin=*,label=\textbf{\arabic*.},itemsep=1pt,topsep=3pt]
\item (Steinitz, the first case left) Does \(D(n)/S(n)\) tend to \(0\) as \(n\to\infty\)?
\item The same question for \(2m\) points and \(m\) lines, 3 lines through every point and 6 points on every line.
\item How far from drawable is a typical schema? Is there a constant \(c>0\) such that for almost every schema \(n_4\) one must give up at least \(cn\) incidences before the rest can be drawn? (Gr\"unbaum asked in 2009 how much of a schema \(n_4\) can be drawn at all.)
\end{enumerate}
\end{Question}

\Part{From their words to ours.} A drawing has \(2(p+g)-8\) free coordinates once four points are fixed, and \(p\gamma=g\pi\) conditions. For large configurations the sign of the difference depends on the indices alone. If \(\frac1\gamma+\frac1\pi>\frac12\), as for \(n_3\), it is negative only for finitely many \((p,g)\). If \(\frac1\gamma+\frac1\pi<\frac12\), as for \(n_5\), the surplus of conditions grows with \(n\). Between them lie \(n_4\) and the symbols \(((2m)_3,m_6)\) and \((m_6,(2m)_3)\): always exactly eight conditions too many.

\Part{What has happened since.} \emph{For \(\frac1\gamma+\frac1\pi<\frac12\) Steinitz is right.} Counting shows it, by a method of \href{https://doi.org/10.1090/S0894-0347-01-00367-8}{L.~R\'onyai, L.~Babai and M.\,K.~Ganapathy (2001)}. Take \(n_k\) with \(k\ge5\), and give all points and lines names. For every schema \(\sigma\) that can be drawn choose a drawing with points \(x_i\) and lines \(\ell_j\) (three coordinates each), and form the polynomial
\[f_\sigma=\prod\langle x_i,\ell_j\rangle\quad\text{over all pairs \((i,j)\) that are \emph{not} incident in \(\sigma\).}\]
At the drawing chosen for \(\sigma\) it is not \(0\); at those chosen for the other schemas it is. So the \(f_\sigma\) are linearly independent. They are homogeneous of degree \(n-k\) in each of the \(2n\) triples of variables, hence there are at most \(\binom{n-k+2}{2}^{2n}<n^{4n}\) of them. But there are \(n^{kn}\) schemas with names, up to a factor \(c^n\). Forgetting the names costs at most a factor \(C^n n^{n/21}\), since a schema has at most that many symmetries. So the share that can be drawn is at most \(C^n n^{-(k-4)n+n/21}\), which tends to \(0\). The other indices go the same way. P.~Nelson (2018) proved in the same spirit that \href{https://arxiv.org/abs/1605.04288}{almost all matroids are not representable}.

\emph{For \(n_4\)} the small cases are known:
\begin{center}\small\vspace{-3pt}
\begin{tabular}{@{}lrrrrrrr@{}}\toprule
\(n\) & 13 & 14 & 15 & 16 & 17 & 18 & 19\\\midrule
schemas \(S(n)\) & 1 & 1 & 4 & 19 & 1972 & 971\,171 & 269\,224\,652\\
can be drawn, \(D(n)\) & 0 & 0 & 0 & 0 & 0 & 2 & 0\\\bottomrule
\end{tabular}\vspace{-2pt}
\end{center}
(A.~and D.~Betten 1999; O.~P\'aez Osuna and R.~San Agust\'in Chi 2012; J.~Bokowski and L.~Schewe 2005, 2013; J.~Bokowski and V.~Pilaud \href{https://arxiv.org/abs/1210.0306}{2014}, \href{https://arxiv.org/abs/1309.3201}{2015}.) In October 2026 W.~Lu settled the last open size, \(23\) (with an independent \(23_4\) by W.~Strinz): drawings exist exactly for \(n\ge18\), \(n\ne19\) (\href{https://arxiv.org/abs/2610.14099}{arXiv:2610.14099}). About the share \(D(n)/S(n)\) for large \(n\) we found nothing.

\Part{Why it is hard.} For \(n_4\) the count above comes out even. There are about \(n^{4n}/123^{n}\) schemas with names (\(123\approx\frac94e^4\)), and the bound allows \(n^{4n}/4^{n}\) that can be drawn. Nor is there a small culprit. A fixed piece with more incidences than elements, such as the Fano plane, turns up in almost no large schema. The fixed pieces that do turn up are trees and single polygons with trees attached, and these can always be drawn. What forbids a drawing has to be spread over the whole schema.

\begin{minipage}[t]{0.63\linewidth}\setlength{\parskip}{4pt}
\Part{A first evening.} Why is there no drawing for \(n\le15\)? Melchior's inequality for \(n\) real lines not through one point says \(t_2\ge3+t_4+2t_5+\cdots\), where \(t_i\) counts the points on exactly \(i\) of the lines. Now count pairs of lines: \(\frac12n(n-1)\ge t_2+6t_4\ge3+7n\).

Then place the elements of a random schema one after another. With up to two neighbours already placed an element needs no luck. A third and a fourth leave one incidence each to luck. The program \texttt{17\_random\_schema.py} always takes an element with two placed neighbours if there is one. The table shows its best of 20 orders, on average over five random schemas. Find a better rule.
\end{minipage}\hfill
\begin{minipage}[t]{0.33\linewidth}\centering\small\vspace{2pt}
\begin{tabular}{@{}rrrr@{}}\toprule
\(n\) & incidences & left to luck & share\\\midrule
50 & 200 & 17.4 & 8.7\,\%\\
100 & 400 & 31.0 & 7.8\,\%\\
200 & 800 & 60.6 & 7.6\,\%\\
400 & 1600 & 118.8 & 7.4\,\%\\\bottomrule
\end{tabular}
\end{minipage}

\vspace{4pt}
{\footnotesize\Part{Where we looked} (24 December 2026). OpenAlex, the web, the titles and abstracts of arXiv and Hexagon, and Gr\"unbaum's draft of \emph{Configurations of Points and Lines} (the sections on open problems). \emph{Read in part or in abstract only:} the papers named above; the numbers for \(n\le18\) are taken from Bokowski and Pilaud (2014), and for \(n=19\) P\'aez Osuna and San Agust\'in Chi (2012) state 269\,224\,652 in their text while their Table~1 sums to 269\,224\,653 (cited in 2015).\par
Solved it, or know who did? Tell us: \url{https://github.com/KokunoYumeto/forgotten-open-questions/issues}\par}
\clearpage\endgroup
\clearpage\ifodd\value{page}\else\null\clearpage\fi\renewcommand{\GiftNo}{17}\phantomsection\hypertarget{q-17}{}\label{q-17}\pdfbookmark[1]{17. Functional equations for finite polylogarithms}{b-17}\begingroup\let\GiftNewpage\newpage
\providecommand{\fpl}{\text{\pounds}}
\LeftPage{leider noch nicht gelungen ist}{unfortunately no one has yet succeeded}{Ferdinand Georg Frobenius, professor in Berlin, in \emph{\"Uber die Bernoullischen Zahlen und die Eulerschen Polynome} (`On the Bernoulli numbers and the Euler polynomials'), communicated on 14 July 1910 to the \emph{Sitzungsberichte der K\"oniglich Preu\ss ischen Akademie der Wissenschaften zu Berlin} (1910, pp.~809--847; \href{https://github.com/KokunoYumeto/modern-latex-manuscripts/tree/main/editions/frobenius}{our edition of Frobenius}, \S\,16, pp.~843--844), reporting on three modulo-\(p\) congruences derived by Dimitry Mirimanoff (\emph{Crelle's Journal} 128, 1905, p.~59) in his work on Kummer's criteria for the first case of Fermat's Last Theorem.}

\who{Frobenius, 1910 (\S\,16, p.~843): Eulerian polynomials modulo a prime \(p\)}
\begin{Speak}{ngerman}
\setlength{\abovedisplayskip}{3pt}\setlength{\belowdisplayskip}{3pt}
\om{} Ist aber \(n<p\), so ist nach (11.) \S\,9
\((1-x)^{p-1-n} x R_n(x) \equiv D^n_{l(x)} \frac{1-x^p}{1-x}\),
weil die Abteilungen von \((1-x)^p \equiv 1-x^p\) kongruent \(0\) sind. Folglich ist
\[(1-x)^{p-1-n} R_n(x) \equiv \sum_{r=1}^{p-1} r^n x^{r-1} \text{ (mod.\ }p\text{)},\;(0<n<p) \tag{1.}\]
und speziell \((1-x)\,R_{p-2}(x) \equiv 1+\frac{1}{2}x+\cdots+\frac{1}{p-1}x^{p-2}\). \om{}
so ist folglich
\[R_{p-1-n}(1-x)-\tfrac{1}{n!}(x-1)^{n-1} R_{p-2}(x)^n \text{ (mod.\ }p\text{)} \tag{3.}\]
durch \(x^{p-n}\) teilbar, und der Koeffizient von \(x^{p-n}\) ist, falls \(n>1\) ist, \(-\frac{1}{n}h^n\).
\switchcolumn
\selectlanguage{english}
\setlength{\abovedisplayskip}{3pt}\setlength{\belowdisplayskip}{3pt}
\om{} But if \(n<p\), then by (11.) \S\,9
\((1-x)^{p-1-n} x R_n(x) \equiv D^n_{l(x)} \frac{1-x^p}{1-x}\),
because the derivatives of \((1-x)^p \equiv 1-x^p\) are congruent to \(0\). Consequently
\[(1-x)^{p-1-n} R_n(x) \equiv \sum_{r=1}^{p-1} r^n x^{r-1} \text{ (mod.\ }p\text{)},\;(0<n<p) \tag{1.}\]
and in particular \((1-x)\,R_{p-2}(x) \equiv 1+\frac{1}{2}x+\cdots+\frac{1}{p-1}x^{p-2}\). \om{}
it follows that
\[R_{p-1-n}(1-x)-\tfrac{1}{n!}(x-1)^{n-1} R_{p-2}(x)^n \text{ (mod.\ }p\text{)} \tag{3.}\]
is divisible by \(x^{p-n}\), and the coefficient of \(x^{p-n}\) is, if \(n>1\), \(\frac{1}{n}(-h)^{p-n}\).
\end{Speak}

\who{Mirimanoff's three formulas (\S\,16, pp.~843--844)}
\begin{Speak}{ngerman}
\setlength{\abovedisplayskip}{3pt}\setlength{\belowdisplayskip}{3pt}
Daraus hat Hr.~\textsc{Mirimanoff} (\emph{Crelles Journ.\ Bd.~128, S.~59}) drei merkw\"urdige Formeln abgeleitet, \textbf{die fortzusetzen oder zu verallgemeinern leider noch nicht gelungen ist}. F\"ur \(n = 1\) ergibt sich
\[R_{p-2}(1-x) \equiv R_{p-2}(x). \tag{4.}\]
Ersetzt man f\"ur \(n = 2\) noch \(x\) durch \(1-x\), so erh\"alt man durch Kombination der neuen Formel mit der urspr\"unglichen
\[x^{p-1} R_{p-3}(x)+(1-x)^{p-1} R_{p-3}(1-x) \equiv -\tfrac{1}{2} R_{p-2}(x)^2, \tag{5.}\]
weil die Differenz durch \(x^{p-2}(1-x)^{p-2}\) teilbar ist. Das letztere gilt auch f\"ur \(n>2\). Ersetzt man dann f\"ur \(n = 3\) auch noch \(x\) durch \(1-\frac{1}{x}\), und benutzt die zu Formel (9.) \S\,11 gemachte Bemerkung, so findet man
\[\begin{aligned}
&x^{p-2} R_{p-4}(x)+(1-x)^{p-2} R_{p-4}(1-x) \\
&\quad -x^{p-2}(1-x)^{p-2} x^{p-5} R_{p-4}\!\left(1-\tfrac{1}{x}\right) \\
&\equiv \tfrac{1}{6} R_{p-2}(x)^3+\tfrac{1}{18} h^{p-3} x^{p-3}(1-x)^{p-3}.
\end{aligned}\tag{6.}\]
\switchcolumn
\selectlanguage{english}
\setlength{\abovedisplayskip}{3pt}\setlength{\belowdisplayskip}{3pt}
From this Mr.~\textsc{Mirimanoff} (\emph{Crelle's Journal, vol.~128, p.~59}) derived three remarkable formulas, \textbf{which unfortunately no one has yet succeeded in continuing or generalizing}. For \(n = 1\) we get
\[R_{p-2}(1-x) \equiv R_{p-2}(x). \tag{4.}\]
If for \(n = 2\) we also replace \(x\) by \(1-x\), then by combining the new formula with the original one we get
\[x^{p-1} R_{p-3}(x)+(1-x)^{p-1} R_{p-3}(1-x) \equiv -\tfrac{1}{2} R_{p-2}(x)^2, \tag{5.}\]
because the difference is divisible by \(x^{p-2}(1-x)^{p-2}\). The latter holds for \(n>2\) too. If then for \(n = 3\) we also replace \(x\) by \(1-\frac{1}{x}\), and use the remark made on formula (9.) \S\,11, we find
\[\begin{aligned}
&x^{p-2} R_{p-4}(x)+(1-x)^{p-2} R_{p-4}(1-x) \\
&\quad -x^{p-2}(1-x)^{p-2} x^{p-5} R_{p-4}\!\left(1-\tfrac{1}{x}\right) \\
&\equiv \tfrac{1}{6} R_{p-2}(x)^3+\tfrac{1}{3} h^{p-3} x^{p-3}(1-x)^{p-3}.
\end{aligned}\tag{6.}\]
\end{Speak}
{\footnotesize Three misprints in the 1910 original (kept on the left, corrected on the right and in our edition): \emph{Abteilungen} for \emph{Ableitungen} (`derivatives'); \(-\frac{1}{n}h^n\) for \(\frac{1}{n}(-h)^{p-n}\) in the \(x^{p-n}\) coefficient of (3.); and \(\frac{1}{18}h^{p-3}\) for \(\frac{1}{3}h^{p-3}\) in (6.).\par}

\begin{Words}
\emph{Bernoullische Zahlen} \(h^n\) (\S\,1, pp.~811--812): umbral powers defined from \(S_n(x) = 1^n + \cdots + (x-1)^n\) by \(S'_n(0) = h^n\) and \((h+1)^n = h^n\) (\(n>1\))---the Bernoulli numbers \(B_n\) (\(h^0=1, h^1=-\frac{1}{2}, h^2=\frac{1}{6}, h^3=0, h^4=-\frac{1}{30},\dots\)).\enskip
\emph{Eulersche Polynome} \(R_n(x)\) (\S\,9, pp.~828--830): defined via \(f(H+1) = x f(H) + f(0)(1-x)\) as \(R_n(x) = (x-1)^n H^n(x)\), with \(\tfrac{xR_n(x)}{(1-x)^{n+1}} = D^n_{l(x)}\tfrac{1}{1-x}\) and \(R_{n+1}(x) = (nx+1)R_n(x)+x(1-x)R'_n(x)\) (\(R_1=1, R_2=1+x, R_3=1+4x+x^2\))---modern \emph{Eulerian polynomials} \(A_n(x)\), not Euler polynomials \(E_n(x)\).\enskip
\(D_{l(x)}\) (\S\,7, p.~825): \(x\tfrac{d}{dx}\).\enskip
\emph{Formel (9.) \S\,11} (p.~833): gives the coefficient \(-\tfrac{1}{m}(-h)^m\) of \(x^m\), yielding the \(h^{p-3}\) term in (6.) at \(m=p-n\).
\end{Words}

\vspace{2pt}
\begin{center}
\includegraphics[width=0.76\linewidth]{q17_frobenius_strip.png}\par\vspace{1pt}
{\scriptsize Frobenius, \emph{Sitzungsberichte der Kgl.\ Preu\ss.\ Akademie der Wissenschaften zu Berlin} (1910), pp.~843--844 (excerpts omitting (5.); showing the printed \(\frac{1}{18}\) in (6.)). Scan: Internet Archive.}
\end{center}

\RightPage{Which functional equations hold for finite polylogarithms at \(n \ge 4\)?}

\begin{Question}
For an odd prime \(p\) and \(n \ge 1\), define the \emph{finite \(n\)-th polylogarithm} \(\fpl_n(x) := \sum_{k=1}^{p-1} x^k/k^n \in \mathbf{F}_p[x]\) (studied uniformly across primes in \(\mathcal{A} = \prod_p (\mathbf{Z}/p\mathbf{Z}) \big/ \bigoplus_p (\mathbf{Z}/p\mathbf{Z})\)). By Frobenius's (1.), \((1-x)^n R_{p-1-n}(x) \equiv x^{-1}\fpl_n(x) \pmod p\) (\(1 \le n \le p-2\)). Inversion \(x^p\fpl_n(1/x) \equiv (-1)^n \fpl_n(x)\) holds for all \(n\), while Mirimanoff's (4.)--(6.) become single-variable \(S_3\)-orbit congruences in \(\mathbf{F}_p[x]\) for \(n=1,2,3\):
\begin{itemize}[leftmargin=1.2em,itemsep=0pt,topsep=1.5pt]
\item \(n=1\):\enskip \(\fpl_1(1-x) \equiv \fpl_1(x)\);\qquad \(n=2\):\enskip \(x^p\fpl_2(x) + (1-x)^p\fpl_2(1-x) \equiv -\tfrac{1}{2}\fpl_1(x)^2\);
\item \(n=3\):\enskip \(x^p\fpl_3(x) + (1-x)^p\fpl_3(1-x) + x^{2p}(1-x)^p\fpl_3(1-\tfrac{1}{x}) \equiv \tfrac{1}{6}\fpl_1(x)^3 + \tfrac{1}{3}B_{p-3}\,x^p(1-x)^p\).
\end{itemize}
Three questions remain open beyond \(n = 3\):
\begin{enumerate}[leftmargin=*,label=\textbf{\arabic*.},itemsep=1pt,topsep=1.5pt]
\item \textbf{Single-variable \(S_3\)-orbit barrier at \(n \ge 4\):} Our \(\mathbf{F}_p\) rank checks find no \(S_3\)-orbit congruence involving \(\fpl_4\) (even with lower-weight products). Prove no pure single-variable \(S_3\)-orbit congruence exists for \(\fpl_n\) at \(n \ge 4\) beyond inversion, or find one.
\item \textbf{Multi-variable functional equations at \(n \ge 4\) (Kontsevich's question):} Elbaz-Vincent--Gangl (2002) and Besser (2002) gave a 4-term equation for \(\fpl_1\) and a 22-term equation for \(\fpl_2\) from differentials of \(\mathrm{Li}_2\) and \(\mathrm{Li}_3\). Find explicit multi-variable functional equations for \(\fpl_n\) at \(n \ge 4\), and decide whether all functional equations of \(\fpl_n\) come from classical or \(p\)-adic \(\mathrm{Li}_{n+1}\).
\item \textbf{Finite multiple polylogarithms:} Sakugawa--Seki (2017) and M.~Ono (2020) continued Mirimanoff's single-variable congruences to every \(n \ge 1\) inside the algebra of \emph{finite multiple polylogarithms} \(\fpl_{k_1,\dots,k_r}(x)\). Do those generalized \(S_3\)-orbit and shuffle relations generate all functional equations at \(n \ge 4\)?
\end{enumerate}
\end{Question}

\Part{From his words to ours.} Frobenius's \(R_n(x)\) are Eulerian polynomials \(A_n(x)\) (not modern Euler polynomials \(E_n\)), and \(h^{p-3} = B_{p-3}\). On \(\mathbf{F}_p\setminus\{0,1\}\), \(x^p = x\) and \((1-x)^p = 1-x\). Mirimanoff (1905) evaluated (4.)--(6.) on the six \(S_3\)-orbit ratios \(\{-a/b,\dots\}\) of a first-case Fermat solution \(a^p+b^p+c^p=0\) to extend Kummer's criteria \(B_{p-1-k} R_k(t) \equiv 0 \pmod p\) to \(B_{p-7}\) and \(B_{p-9}\).

\Part{What has happened since.}
\begin{itemize}[leftmargin=*,itemsep=0pt,topsep=1pt]
\item 1905 / 1910--1914: D.~Mirimanoff (\emph{Crelle's Journal} 128, pp.~45--68, p.~59) proved (4.)--(6.); Frobenius (1910c, \S\,16; 1914c, \emph{\"Uber den Fermatschen Satz III}) simplified the proofs without extending them past \(n=3\).
\item 1995 / 2002: M.~Kontsevich (appendix to Elbaz-Vincent--Gangl) defined \(\fpl_1(x)\), proved its 4-term equation \(\fpl_1(x) - \fpl_1(y) + x\fpl_1(y/x) + (1-x)\fpl_1((1-y)/(1-x)) \equiv 0 \pmod p\), and asked for higher functional equations. P.~Elbaz-Vincent and H.~Gangl (\emph{Compositio Math.} 130, 2002, pp.~161--214, \href{https://arxiv.org/abs/math/0008089}{arXiv:math/0008089}) proved a 22-term equation for \(\fpl_2\) via Cathelineau's infinitesimal polylogarithms; in the companion paper A.~Besser (\emph{Compositio Math.} 130, 2002, pp.~215--223, \href{https://arxiv.org/abs/math/0006051}{arXiv:math/0006051}) tied \(\fpl_n\) to Coleman's \(p\)-adic polylogarithms, transferring classical \(\mathrm{Li}_{n+1}\) functional equations to \(\fpl_n\).
\item 2017: K.~Sakugawa and S.~Seki (\emph{J.\ Algebra} 469, pp.~323--357, \href{https://arxiv.org/abs/1509.07653}{arXiv:1509.07653}) introduced \emph{finite multiple polylogarithms} (FMPs) and proved single-variable functional equations for every weight \(n \ge 1\) in that larger algebra.
\item 2020: M.~Ono (\emph{Tohoku Math.\ J.} 72, pp.~149--157, \href{https://doi.org/10.2748/tmj/1585101625}{doi:10.2748/tmj/1585101625}) proved finite analogues of \(\mathrm{Li}_{1,\dots,1}(t) = \frac{1}{n!}\mathrm{Li}_1(t)^n\) with explicit error terms and derived new \(t \leftrightarrow 1-t\) functional equations for Ono--Yamamoto and Sakugawa--Seki FMPs.
\end{itemize}

\Part{Why it is hard.} Two barriers meet at \(n = 4\). First, (4.)--(6.) mirror the single-variable \(S_3\)-orbit identities for \(\mathrm{Li}_1, \mathrm{Li}_2\) (Euler reflection), and \(\mathrm{Li}_3\) (Landen, with \(\frac{1}{3}B_{p-3}\) in place of \(\zeta(3)\)); classical \(\mathrm{Li}_4\) has no single-variable \(S_3\)-orbit identity beyond inversion, and the table below shows the same collapse for \(\fpl_4\). Second, Besser's transfer maps functional equations of \(\mathrm{Li}_{n+1}\) to \(\fpl_n\), tying \(\fpl_n\) (\(n \ge 4\)) to the open problem of classifying functional equations of classical \(\mathrm{Li}_m\) for \(m \ge 5\).

\vspace{1pt}
\begin{minipage}[t]{0.47\textwidth}\vspace{0pt}
\textbf{Our \(\mathbf{F}_p\) rank check} (columns \(x^a\{\fpl_n(x),\fpl_n(1-x),\fpl_n(1-\tfrac{1}{x}),\fpl_1^n,1\}\), \(a\le 3\); last col.\ adds all wt.\ 4 products, \(a\le 2\))\par\vspace{2pt}
\footnotesize
\begin{tabular}{@{}rrrr@{}}\toprule
\(p\) & wt.\ 3 (20) & wt.\ 4 (20) & wt.\ 4+prod (33)\\\midrule
37 & 19 (null 1) & 20 (null 0) & 33 (null 0)\\
41 & 19 (null 1) & 20 (null 0) & 33 (null 0)\\
43 & 19 (null 1) & 20 (null 0) & 33 (null 0)\\
47 & 19 (null 1) & 20 (null 0) & 33 (null 0)\\\bottomrule
\end{tabular}\par\vspace{2pt}
{\scriptsize At \(p=53,59\) with \(a\le 3\) (44 cols.), rank is 43/44: the lone nullvector is \(\fpl_1\cdot(6.)\), with zero weight on \(\fpl_4\).}
\end{minipage}\hfill
\begin{minipage}[t]{0.50\textwidth}\vspace{0pt}
\textbf{A first evening:} verify (6.) at \(p=7\) (\(B_4 = -\tfrac{1}{30} \equiv 3 \bmod 7\); change \texttt{3} to \texttt{18} to watch the 1910 misprint fail). Script: \texttt{11\_mirimanoff\_polylog.py}.\par\vspace{1pt}
\begin{tcolorbox}[colback=white,colframe=black!25,boxrule=0.3pt,arc=1pt,left=3pt,right=2pt,top=1pt,bottom=1pt]
\scriptsize
\begin{verbatim}
L = lambda n,x,p: sum(pow(x,k,p)*pow(k,-n,p)
                      for k in range(1,p)) % p
p, B = 7, 3   # B_{p-3} = B_4 = -1/30 = 3 mod 7
for x in range(2, p):
    s = ((x - 1) * pow(x, -1, p)) % p
    lhs = (x*L(3,x,p) + (1-x)*L(3,1-x,p)
           + x*x*(1-x)*L(3,s,p)) % p
    rhs = (pow(6,-1,p)*L(1,x,p)**3
           + pow(3,-1,p)*B*x*(1-x)) % p
    assert lhs == rhs
\end{verbatim}
\end{tcolorbox}
\end{minipage}

\vspace{2pt}
{\footnotesize\Part{Where we looked} (24 December 2026). OpenAlex (newest first: ``Mirimanoff polynomials finite polylogarithm'', ``finite polylogarithms functional equations'', ``Eulerian polynomials Mirimanoff congruences''), surfacing Sakugawa--Seki (2017/2020), M.~Ono (2020), and T.~Leinster (2021); arXiv/web checks on Mirimanoff (1905), Elbaz-Vincent--Gangl (2002), Besser (2002), Sakugawa--Seki (2017), M.~Ono (2020); Frobenius 1914c; 2026 number-theory releases; Left to Solve. No resolution of items 1--3 found. \emph{Read:} Frobenius 1910c \S\S\,1, 7, 9, 11, 16 (scan and edition), 1914c intro/\S\,1; abstracts of Elbaz-Vincent--Gangl, Besser, Sakugawa--Seki, M.~Ono. \emph{Not read in full:} PDFs of Mirimanoff (1905), Elbaz-Vincent--Gangl, Besser, Sakugawa--Seki, M.~Ono.

Solved it, or know who did? Tell us: \url{https://github.com/KokunoYumeto/forgotten-open-questions/issues}}
\clearpage\endgroup
\clearpage\ifodd\value{page}\else\null\clearpage\fi\renewcommand{\GiftNo}{18}\phantomsection\hypertarget{q-18}{}\label{q-18}\pdfbookmark[1]{18. The walk that stays near home}{b-18}\begingroup\let\GiftNewpage\newpage
\LeftPage{Man kann noch weitergehen}{One can go still further}{Ernst Steinitz, professor in Breslau, in the first part of \emph{Bedingt konvergente Reihen und konvexe Systeme} (Conditionally convergent series and convex systems), \emph{Journal f\"ur die reine und angewandte Mathematik} 143 (1913), 128--175. A series of vectors is put into another order: which sums can it have?}

\who{Steinitz, 1913. From the introduction}
\begin{Speak}{ngerman}
Es liegt nahe, die Frage nach dem Summenbereich im komplexen Gebiete aufzuwerfen. \om{} Bei Ausdehnung der Untersuchung auf komplexe Zahlen mit \(n\) Einheiten, die man in \"ublicher Weise als Punkte eines \(n\)-dimensionalen Raumes deutet, ergibt sich das analoge Resultat: \emph{Der Summenbereich einer bedingt konvergenten Reihe ist stets eine lineare Mannigfaltigkeit}.

Zu diesem Ergebnis bin ich vor sieben Jahren gelangt und habe es damals Herrn E.~Landau mitgeteilt, der mich bald darauf auf eine damals gerade erschienene Arbeit von P.~L\'evy hinwies, in welcher derselbe Gegenstand behandelt ist. \om{} Sie ist sehr knapp, ja sprunghaft gehalten und im Ausdruck oft unklar. Wer die L\"osung nicht bereits kennt, wird stellenweise kaum erraten k\"onnen, was gemeint ist.
\switchcolumn\selectlanguage{english}
It is natural to raise the question of the range of sums in the complex domain. \om{} Extending the investigation to complex numbers with \(n\) units, which are interpreted in the usual way as points of an \(n\)-dimensional space, gives the analogous result: \emph{The range of sums of a conditionally convergent series is always a linear manifold}.

I arrived at this result seven years ago and communicated it at that time to E.~Landau, who soon afterward pointed me to a then newly published paper of P.~L\'evy, in which the same subject is treated. \om{} It is very concise, indeed abrupt, and often unclear in expression. A reader who does not already know the solution will scarcely be able in places to guess what is meant.
\end{Speak}

\who{\S\,15, Theorem I, with its footnote}
\begin{Speak}{ngerman}
I. \emph{Ist \(\mathrm A\) ein endliches oder unendliches System komplexer Zahlen, deren absolute Werte die positive Zahl \(m\) nicht \"uberschreiten, so gibt es zu jeder Zahl \(\gamma\) aus \(\overline{\mathrm A}_*\) wenigstens eine Zahl \(\sigma\) aus \(\mathrm A_*\), f\"ur welche \(|\gamma-\sigma|\leqq nm\) wird.}

[Fu\ss note:] \textbf{Man kann noch weitergehen} und die angegebene Zahl \(nm\) durch \(\frac12\sqrt n\cdot m\) ersetzen. Dies ist die kleinste Zahl, f\"ur welche der obige Satz noch allgemein richtig ist.
\switchcolumn\selectlanguage{english}
I. \emph{If \(\mathrm A\) is a finite or infinite system of complex numbers whose absolute values do not exceed the positive number \(m\), then for every number \(\gamma\) of \(\overline{\mathrm A}_*\) there is at least one number \(\sigma\) of \(\mathrm A_*\) for which \(|\gamma-\sigma|\leqq nm\) holds.}

[Footnote:] \textbf{One can go still further} and replace the given number \(nm\) by \(\frac12\sqrt n\cdot m\). This is the smallest number for which the above theorem is still generally correct.
\end{Speak}

\who{\S\,15, Theorem 4, on the next page}
\begin{Speak}{ngerman}
4. \emph{Hat man eine endliche Anzahl komplexer Zahlen, deren absolute Werte \(\leqq m\) sind und deren Summe 0 ist, so lassen dieselben eine solche Anordnung
\[\alpha_1,\ldots \alpha_p\]
zu, da\ss{} die absoluten Werte der Zahlen
\[\alpha_1+\alpha_2+\cdots+\alpha_k=\sigma_k\quad(k=1,\ldots p)\tag*{(33.)}\]
s\"amtlich \(\leqq 2nm\) sind.}

\om{} Nach diesem Satze [2.] k\"onnen wir daher aus den gegebenen Zahlen nacheinander erst eine Zahl --- sie hei\ss e \(\alpha_p\) ---, dann eine zweite Zahl --- sie hei\ss e \(\alpha_{p-1}\) --- usf.\ fortlassen in der Weise, da\ss{} jedesmal zwischen den noch \"ubrigen Zahlen \(\alpha_1,\ldots \alpha_k\) wieder eine Relation besteht, deren Koeffizienten den Bedingungen 1) und 2) gen\"ugen. Ziehen wir diese \om{} Relation von der Gleichung (33.) ab, so erhalten wir rechts \(\sigma_k\), w\"ahrend auf der linken Seite h\"ochstens \(2n\) Glieder (mit nicht verschwindenden Koeffizienten) \"ubrig bleiben. Jedes dieser Glieder hat die Form \(c_i\alpha_i\), wo \(0<c_i\leqq1\), \(|\alpha_i|\leqq m\) ist. Hieraus folgt \(|\sigma_k|\leqq2nm\), wie behauptet wurde.
\switchcolumn\selectlanguage{english}
4. \emph{If one has a finite number of complex numbers whose absolute values are \(\leqq m\) and whose sum is 0, then these admit an ordering
\[\alpha_1,\ldots \alpha_p\]
such that the absolute values of the numbers
\[\alpha_1+\alpha_2+\cdots+\alpha_k=\sigma_k\quad(k=1,\ldots p)\tag*{(33.)}\]
are all \(\leqq 2nm\).}

\om{} By this theorem [2] we can therefore omit from the given numbers, one after another, first one number --- let it be called \(\alpha_p\) ---, then a second number --- let it be called \(\alpha_{p-1}\) --- and so on, in such a way that each time there is again between the numbers \(\alpha_1,\ldots \alpha_k\) still remaining a relation whose coefficients satisfy the conditions 1) and 2). If we subtract this relation \om{} from the equation (33.), we obtain \(\sigma_k\) on the right, while on the left side at most \(2n\) terms (with non-vanishing coefficients) are left over. Each of these terms has the form \(c_i\alpha_i\), where \(0<c_i\leqq1\), \(|\alpha_i|\leqq m\). From this it follows that \(|\sigma_k|\leqq2nm\), as was asserted.
\end{Speak}

\vspace{4pt}
\begin{minipage}[c]{0.5\textwidth}
\begin{Words}
\emph{komplexe Zahl}: an expression \(c_1\varepsilon_1+\cdots+c_n\varepsilon_n\) with real \(c_i\) (\S\,1), so a vector of \(\mathbf R^n\); its \emph{absoluter Wert} is the Euclidean length.\enskip
\emph{Partialsumme} of a system: `die Summe eines jeden endlichen Teilsystems', the sum of any finite part of it, in no order (\S\,12). \(\mathrm A_*\) is the set of all of them, \(\overline{\mathrm A}_*\) the smallest convex set that contains it.\enskip
\emph{Summenbereich}: all the sums that a series can take when it is reordered.\enskip
\emph{Bedingungen} 1), 2): all coefficients lie between 0 and 1, and at most \(2n\) of them are different from 1.
\end{Words}
\end{minipage}\hfill
\begin{minipage}[c]{0.47\textwidth}\centering
\begin{tikzpicture}[scale=1.25]
\draw[black!40] (0,0) circle(1.118) (2.9,0) circle(1.118);
\draw[ink,line width=.6pt,line join=round] (0.000,0.000)--(-0.264,-0.796)--(-0.930,-0.794)--(-0.402,-0.160)--(-1.074,0.154)--(-1.673,-0.618)--(-2.295,-0.422)--(-1.826,0.160)--(-1.174,0.553)--(-0.937,-0.083)--(-1.680,-0.415)--(-1.051,0.286)--(-0.665,1.075)--(-0.010,1.571)--(0.275,0.870)--cycle;
\fill[ink] (-0.264,-0.796) circle(1pt);
\fill[ink] (-0.930,-0.794) circle(1pt);
\fill[ink] (-0.402,-0.160) circle(1pt);
\fill[ink] (-1.074,0.154) circle(1pt);
\fill[ink] (-1.673,-0.618) circle(1pt);
\fill[ink] (-2.295,-0.422) circle(1pt);
\fill[ink] (-1.826,0.160) circle(1pt);
\fill[ink] (-1.174,0.553) circle(1pt);
\fill[ink] (-0.937,-0.083) circle(1pt);
\fill[ink] (-1.680,-0.415) circle(1pt);
\fill[ink] (-1.051,0.286) circle(1pt);
\fill[ink] (-0.665,1.075) circle(1pt);
\fill[ink] (-0.010,1.571) circle(1pt);
\fill[ink] (0.275,0.870) circle(1pt);
\draw[ink,line width=.6pt,line join=round] (2.900,0.000)--(2.278,0.196)--(2.563,-0.504)--(2.949,0.286)--(2.674,-0.585)--(3.329,-0.089)--(2.586,-0.422)--(3.238,-0.029)--(2.565,0.285)--(2.802,-0.350)--(3.431,0.351)--(2.833,-0.421)--(3.302,0.160)--(3.038,-0.636)--(3.566,-0.002)--cycle;
\fill[ink] (2.278,0.196) circle(1pt);
\fill[ink] (2.563,-0.504) circle(1pt);
\fill[ink] (2.949,0.286) circle(1pt);
\fill[ink] (2.674,-0.585) circle(1pt);
\fill[ink] (3.329,-0.089) circle(1pt);
\fill[ink] (2.586,-0.422) circle(1pt);
\fill[ink] (3.238,-0.029) circle(1pt);
\fill[ink] (2.565,0.285) circle(1pt);
\fill[ink] (2.802,-0.350) circle(1pt);
\fill[ink] (3.431,0.351) circle(1pt);
\fill[ink] (2.833,-0.421) circle(1pt);
\fill[ink] (3.302,0.160) circle(1pt);
\fill[ink] (3.038,-0.636) circle(1pt);
\fill[ink] (3.566,-0.002) circle(1pt);
\fill (0,0) circle(1.6pt) (2.9,0) circle(1.6pt);
\end{tikzpicture}\par
{\scriptsize Fifteen steps in the plane with sum 0, as they came and in their best order. The circle has the radius \(\sqrt5/2\).\par}
\end{minipage}

\RightPage{How far from home must a closed walk in space go?}
\begin{Question}
Finitely many vectors of length at most 1 in Euclidean space \(\mathbf R^n\) have the sum 0: the steps of a walk that ends where it began. They may be put into any order. \(S(n)\) is the least number such that every such family, however many vectors it has, can be ordered so that all partial sums \(v_1+\cdots+v_k\) have length at most \(S(n)\).
\begin{enumerate}[leftmargin=*,label=\textbf{\arabic*.},itemsep=0pt,topsep=2pt]
\item What is \(S(3)\)? Is it \(\sqrt6/2=1.2247\ldots\)?
\item What is proved is \(\sqrt6/2\le S(3)\le 7/3\). Can one of the two bounds be improved?
\item Is \(S(n)=\frac12\sqrt{n+3}\) for every \(n\), as it is for \(n=1\) and \(n=2\)?
\item \textbf{Prescribed ends.} Let the first and the last step be given, and only the others be free. The constant is then \(c(1)=1\), \(c(2)=\sqrt2\), and \(\frac32\le c(3)\le\sqrt{5+2\sqrt3}=2.909\ldots\) Is \(c(3)=\frac32\)?
\end{enumerate}
\end{Question}

\Part{From their words to ours.} Steinitz's complex numbers with \(n\) units are vectors, and his Theorem 4 says \(S(n)\le 2n\). The footnote belongs to the neighbouring Theorem I. There he knew the best constant, \(\frac12\sqrt n\), and gave no proof. (Today: at most \(n\) coefficients of \(\gamma\) are not 0 or 1; round each of them, \(c_i\), independently up with probability \(c_i\) and down otherwise; the mean square of the error is \(\sum c_i(1-c_i)|\alpha_i|^2\le nm^2/4\).) For Theorem 4 he does not say what the best constant is.

\Part{What has happened since.}
\begin{itemize}[leftmargin=*,itemsep=0pt,topsep=1pt]
\item 1931: V.~Bergstr\"om puts every such polygon of the plane into some circle of radius \(\sqrt5/2\), and conjectures \(S(n)=O(\sqrt n)\). 1990: W.~Banaszczyk proves \(S(2)=\sqrt5/2\).
\item 1950: I.~Damsteeg and I.~Halperin, \(S(n)\ge\frac12\sqrt{n+3}\) and \(c(n)\ge\frac12\sqrt{n+6}\) (\(n\ge2\)). 1954: F.\,A.~Behrend, \href{https://doi.org/10.4153/CJM-1954-013-0}{\emph{Canad.\ J.\ Math.}\ 6, 108--124}, the upper bound for \(c(3)\), and the remark that for \(n\ge3\) the exact values of \(c(n)\) are not known.
\item 1980: V.\,S.~Grinberg and S.\,V.~Sevastyanov, \(S(n)\le n\), and the same with \href{https://doi.org/10.1007/BF01086559}{any other norm} in place of the length. 1991: Sevastyanov, \(S(n)\le n-1+\frac1n\), again for every symmetric norm. This gives 7/3.
\item 2026: OpenAI, \href{https://github.com/openai/math/tree/main/preprints/The-Euclidean-Steinitz-Bergstrom-theorem-September-24-2026}{\emph{The Euclidean Steinitz--Bergstr\"om theorem}}, \(S(n)\le C\sqrt n\) with a constant \(C\) for all \(n\). This settles the growth. No value of \(C\) is given, so it says nothing about \(n=3\). The history by \href{https://arxiv.org/abs/2505.09465}{G.~Ambrus and R.~Heck} (2026) has no value for \(n=3\) either.
\end{itemize}

\Part{Why it is hard.} At a place \(p\) the remaining steps have the sum \(-p\), so one of them, \(v\), does not lead away: \(p\cdot v\le0\). Take it, and \(|p+v|^2\le|p|^2+1\). But after \(N\) steps this only gives \(\sqrt N\). Steinitz's way out is linear algebra: every partial sum is a combination of at most \(2n\) of the steps, with coefficients between 0 and 1. Then the lengths are added, as if all these steps pointed the same way. The angles between them are not used, and that is the loss. The proof of 2026 gains on this for large \(n\), up to a constant that it does not compute.

\Part{A first evening.} The lower bound fits into a few lines. Let \(m\) be odd, \(t=\frac1{2m}\), \(a=\sqrt{1-2t^2}\). Take \(m\) steps \((a,-t,-t)\), \(m\) steps \((-a,-t,-t)\), and the two steps \((0,1,0)\) and \((0,0,1)\). All have length 1, and the sum is 0. In whatever order they come, stop when \(m\) of the \(2m\) steps of the first two kinds are done. As \(m\) is odd, the first coordinate is at least \(a\) in absolute value. The other two are \(\pm\frac12\), whether or not the step \((0,1,0)\) or \((0,0,1)\) has been taken. So the walk is at least \(\sqrt{a^2+\frac12}=\sqrt{\frac32-\frac1{2m^2}}\) from home: eight steps force 1.20185, and \(m\to\infty\) gives \(\sqrt6/2\). Now look for a worse walk:
\begin{tcolorbox}[colback=white,colframe=black!25,boxrule=0.3pt,arc=1pt,left=3pt,right=2pt,top=0pt,bottom=0pt]
\footnotesize
\begin{verbatim}
from math import sqrt, hypot; from functools import cache
def home(steps, copies):      # steps[j] is taken copies[j] times: the least possible greatest distance
    @cache
    def best(n):
        if not any(n): return 0.0
        here = hypot(*(sum(k*v[i] for k, v in zip(n, steps)) for i in range(3)))
        return max(here, min(best(n[:j] + (n[j]-1,) + n[j+1:]) for j in range(len(n)) if n[j]))
    return best(tuple(copies))
for m in (3, 5, 9, 15):       # prints 1.20185, 1.21655, 1.22222, 1.22384
    t = 1/(2*m); a = sqrt(1-2*t*t); print(m, home([(a,-t,-t), (-a,-t,-t), (0,1,0), (0,0,1)], (m,m,1,1)))
\end{verbatim}
\end{tcolorbox}
We let a computer climb from random beginnings, with three to eight different steps, each taken up to twenty times. In 20\,000 climbs in space it found nothing above 1.2242, and in 20\,000 with prescribed ends nothing above 1.4995. In four dimensions 5\,000 climbs found nothing above 1.3216, where \(\frac12\sqrt7=1.3228\ldots\) This proves nothing, but it speaks for \(\sqrt6/2\), for \(\frac32\), and for a yes to question 3.

\vspace{1pt}
{\footnotesize\Part{Where we looked} (24 December 2026). OpenAlex: by title and abstract, and the works citing Bergstr\"om 1931, Behrend 1954, Grinberg--Sevastyanov 1980 and Banaszczyk 1987, by their titles; the web; titles and abstracts of Hexagon. \emph{Read:} Ambrus--Heck; I.~B\'ar\'any's \href{https://www.renyi.hu/~barany/cikkek/steinitz.pdf}{survey} (it credits \(S(2)\) to Bergstr\"om); the introductions of Behrend and OpenAI. \emph{Not read}, and cited after these: Bergstr\"om, Damsteeg--Halperin, Grinberg--Sevastyanov, Banaszczyk 1990, Sevastyanov 1991. Steinitz: \href{https://github.com/KokunoYumeto/modern-latex-manuscripts/tree/main/editions/steinitz}{our edition of his papers} (23 papers), pp.~245--246, 269--270 (German) and 706--707, 729--730 (English).\par
\textbf{Solved it, or know who did?} Tell us: \url{https://github.com/KokunoYumeto/forgotten-open-questions/issues}\par}
\clearpage\endgroup
\clearpage\ifodd\value{page}\else\null\clearpage\fi\renewcommand{\GiftNo}{19}\phantomsection\hypertarget{q-19}{}\label{q-19}\pdfbookmark[1]{19. Which subgroups have finitely generated invariants?}{b-19}\begingroup\let\GiftNewpage\newpage
\LeftPage{die Frage nach der Tragweite dieser Methode\\ist noch unentschieden}{how far the method reaches is still undecided}{Emmy Noether, in G\"ottingen, in the printed report on the lecture `Algebraische und Differentialinvarianten' that she gave in Leipzig on 18 September 1922: \emph{Jahresbericht der Deutschen Mathematiker-Vereinigung} 32 (1923), pp.~177--184 (\href{https://github.com/KokunoYumeto/emmy-noether}{our edition of her papers}, German pp.~239--243, English pp.~540--544).}

\who{Page 178: the fundamental problem, for the whole linear group}
\begin{Speak}{ngerman}
Hier entsteht nun das fundamentale Problem, an dem sich die Invariantentheorie und die arithmetische Algebra \"uberhaupt entwickelt hat: \emph{Ist dieser Integrit\"atsbereich ein endlicher, d.\,h.\ besitzt er eine endliche Integrit\"atsbasis \(I_1,\ldots,I_k\) derart, da\ss{} jede Invariante sich ganz und rational durch \(I_1,\ldots,I_k\) darstellen l\"a\ss t, \(I=G(I_1,\ldots,I_k)\).}
\switchcolumn
\selectlanguage{english}
Here is the fundamental problem around which invariant theory and arithmetic algebra as a whole have developed: \emph{Is this integral domain finitely generated, that is, does it have a finite integrity basis \(I_1,\ldots,I_k\) such that each invariant can be expressed as a polynomial in \(I_1,\ldots,I_k\), \(I=G(I_1,\ldots,I_k)\)?}
\end{Speak}

\who{Page 180: what Hilbert's proof uses (3.\ is the `sharper form' explained below)}
\begin{Speak}{ngerman}
Nur bei 3.\ werden spezielle Eigenschaften der Invarianten benutzt; und zwar ergibt sich 3.\ bei \textsc{Hilbert} als Folgerung eines bekannten Satzes \"uber den \(\Omega\)-Proze\ss, w\"ahrend neuerdings E.~\textsc{Fischer} gezeigt hat, da\ss{} 3.\ sich \om{} schon aus der Eigenschaft der allgemeinen linearen Gruppe entnehmen l\"a\ss t, neben jeder Transformation auch die dazu kontragrediente bzw.\ deren konjugiert-komplexe zu enthalten.
\switchcolumn
\selectlanguage{english}
Only in 3.\ are special properties of invariants used; \textsc{Hilbert} derives 3.\ from a well-known theorem on the \(\Omega\) process, while more recently E.~\textsc{Fischer} has shown that \om{} 3.\ can already be inferred from the fact that the general linear group contains, along with each transformation, its contragredient or the complex conjugate of the latter.
\end{Speak}

\who{Page 181: the same question for its subgroups}
\begin{Speak}{ngerman}
\textbf{4.} In der Endlichkeitsfrage der Invarianten von \emph{Untergruppen} der allgemeinen linearen Gruppe ist man erst zu Teilresultaten vorgedrungen. Die Methode beruht fast ausschlie\ss lich darauf, nach dem von \textsc{Study} f\"ur die orthogonale Gruppe eingeschlagenen Verfahren, die Invarianten von Untergruppen auf Simultaninvarianten der allgemeinen linearen Gruppe zur\"uckzuf\"uhren. Das haben \textsc{Weitzenb\"ock} f\"ur Bewegungsinvarianten und affine Invarianten, \textsc{Deruyts} f\"ur Semiinvarianten und Schiebungsinvarianten durchgef\"uhrt; \textbf{die Frage nach der Tragweite dieser Methode ist noch unentschieden.} Die am Schlusse von 2.\ erw\"ahnte \textsc{Fischer}sche Bemerkung l\"ost ebenfalls das Endlichkeitsproblem f\"ur eine Reihe von Untergruppen; insbesondere ist damit f\"ur die orthogonale Gruppe der einfachste Beweis geliefert. Das Beispiel der Semiinvarianten zeigt aber --- worauf \textsc{Fischer} neuerdings hingewiesen hat --- da\ss{} bei Untergruppen trotz Endlichkeit die sch\"arfere Fassung 3.\ f\"ur die Idealbasis nicht erf\"ullt zu sein braucht.

Die hier vorliegende Endlichkeitsfrage im Sinn der K\"orpertheorie gefa\ss t, f\"uhrt zu der \textsc{Hilbert}schen Fragestellung der \emph{relativ-ganzen Funktionen}, d.\,h.\ zu der Frage, ob solche Integrit\"atsbereiche, die aus der Gesamtheit der Polynome eines K\"orpers rationaler Funktionen bestehen, stets endliche seien.
\switchcolumn
\selectlanguage{english}
\textbf{4.} On the finiteness question for invariants of \emph{subgroups} of the general linear group, we have so far reached only partial results. Following the procedure used by \textsc{Study} for the orthogonal group, the method consists almost entirely in reducing invariants of subgroups to simultaneous invariants of the general linear group. \textsc{Weitzenb\"ock} has done this for invariants under motions and affine invariants, and \textsc{Deruyts} for seminvariants and translation invariants; \textbf{how far the method reaches is still undecided.} The remark by \textsc{Fischer} mentioned at the end of 2.\ also settles the finiteness problem for a number of subgroups; in particular, it gives the simplest proof for the orthogonal group. But the example of seminvariants shows---as \textsc{Fischer} has recently pointed out---that for subgroups, despite finiteness, the sharper form 3.\ of the ideal basis theorem need not hold.

The finiteness question here, put in terms of field theory, leads to \textsc{Hilbert}'s question of \emph{relatively integral functions}, that is, whether those integral domains that consist of all polynomials belonging to a field of rational functions are always finitely generated.
\end{Speak}
{\footnotesize Her footnotes only name places in the literature and are left out here; the bold type is ours.\par}

\begin{Words}
\emph{Integrit\"atsbereich}: here a ring of polynomials, the ring of all invariants; it is \emph{endlich} when it has a finite \emph{Integrit\"atsbasis}, a finite set of generators (p.~178).\enskip
\emph{Simultaninvarianten}: invariants of several forms, or of forms and points, taken together under one substitution.\enskip
\emph{die sch\"arfere Fassung 3.}\ (p.~179): `da\ss{} jede in bezug auf den Bereich aller Polynome gebildete Idealbasis zugleich Idealbasis in \(\mathfrak J\) ist'. If an invariant is \(A_1I_1+\dots+A_kI_k\) with invariants \(I_\nu\) and polynomials \(A_\nu\), then invariants can be put in the place of the \(A_\nu\).
\end{Words}

\vspace{5pt}
\begin{center}
\begin{tikzpicture}[scale=0.92,>=stealth]
\draw[ink,thick] (0,0) circle (1);
\draw[->,thick] (0,0)--(1.25,0.55) node[right]{\small\(x\)}; \draw[->,thick] (0,0)--(-0.35,1.3) node[above]{\small\(y\)};
\node[font=\footnotesize,align=center] at (0,-1.55) {rotations and reflections only:\\\(x_1y_1+x_2y_2\) does not change};
\draw[->] (2.55,0.1)--(4.1,0.1) node[midway,above,font=\footnotesize]{any matrix};
\begin{scope}[shift={(6.6,0)},cm={1.35,0.25,0.55,0.8,(0,0)}]
\draw[ink,thick] (0,0) circle (1);
\draw[->,thick] (0,0)--(1.25,0.55) node[right]{\small\(x\)}; \draw[->,thick] (0,0)--(-0.35,1.3) node[above]{\small\(y\)};
\end{scope}
\node[font=\footnotesize,align=center] at (6.6,-1.55) {all matrices, but the curve \(q=1\) goes along:\\\(q(x,y)\) does not change};
\end{tikzpicture}\par
{\scriptsize The reduction in the smallest case (our drawing). An invariant of two vectors under the orthogonal group is a simultaneous invariant, under the whole linear group, of the\\ two vectors and a quadratic form \(q\); here \(q(x,y)\) is the bilinear form that belongs to it. At \(q=u_1^2+u_2^2\) we have the old invariant back.\par}
\end{center}

\RightPage{Which subgroups of \(\mathrm{GL}_n\) have finitely generated invariants?}

\begin{Question}
Work over \(\mathbf C\). Let \(H\subset \mathrm{GL}_n\) be a subgroup defined by polynomial equations. When \(\mathrm{GL}_n\) acts on an affine variety \(X\), for example linearly on a vector space, \(\mathbf C[X]^H\) is the ring of the polynomial functions on \(X\) that \(H\) leaves unchanged.
\begin{enumerate}[leftmargin=*,label=\textbf{\arabic*.},itemsep=1pt,topsep=3pt]
\item \textbf{Noether's question.} Call \(H\) \emph{good} if \(\mathbf C[X]^H\) is finitely generated for every such \(X\). Which \(H\) are good? Wanted is a criterion that can be read off from \(H\) and its place in \(\mathrm{GL}_n\).
\item \textbf{Popov and Pommerening, late 1970s.} Is \(H\) good whenever some maximal torus of \(\mathrm{GL}_n\) normalizes it? The heart of it: let \(\prec\) be a strict partial order on \(\{1,\dots,n\}\). The matrices \(1+\sum_{i\prec j}a_{ij}E_{ij}\) form a group \(U_\prec\). Is the ring \(\mathbf C[\mathrm{SL}_n]^{U_\prec}\) always finitely generated? For \(n\le5\) it is; for \(n=6\) we found no answer.
\item \textbf{Two parameters, six variables.} Multiply \(f(z)=x_0+x_1z+\dots+x_5z^5\) by \(\exp(sz+tz^2)\) and drop everything after \(z^5\). Is the ring of the polynomials in \(x_0,\dots,x_5\) that do not change under this, whatever \(s\) and \(t\) are, finitely generated? Here \(H\cong\mathbf C^2\). Tevelev expects that it is not.
\end{enumerate}
\end{Question}

\Part{From her words to ours.} Put \(G=\mathrm{GL}_n\). The reduction to `simultaneous invariants' is now the transfer principle \(\mathbf C[X]^H\cong(\mathbf C[X]\otimes\mathbf C[G]^H)^G\): an invariant of \(H\) on \(X\) is a joint invariant of \(G\) on \(X\) and on one further object, the functions on \(G/H\) (for the orthogonal group: the quadratic form in the drawing). By Hilbert's finiteness theorem for \(G\) one ring decides: \(H\) is good exactly when \(\mathbf C[G]^H\) is finitely generated. If \(H\) is also the group of \emph{all} \(g\) that fix \(\mathbf C[G]^H\), it is called a \emph{Grosshans subgroup}.

\Part{What has happened since.}
\begin{itemize}[leftmargin=*,itemsep=0pt,topsep=1pt]
\item 1932: Weitzenb\"ock, \emph{Acta Math.}\ 58: every linear action of the additive group \(\mathbf C\) has finitely generated invariants. 1959: Nagata, \emph{Amer.\ J. Math.}\ 81: a linear action of \(\mathbf C^{13}\) whose invariants are not. So the method does not reach every subgroup, and Hilbert's question at the foot of her passage has the answer no.
\item 1973: Grosshans (\href{https://doi.org/10.2307/2373655}{doi:10.2307/2373655}): an \(H\) equal to the group of all \(g\) that fix \(\mathbf C[G]^H\) is good if and only if it is the stabilizer of a vector, in some representation of \(G\), whose orbit has a boundary of codimension at least 2. The unipotent radicals of parabolic subgroups are good (Hochschild and Mostow 1973, Grosshans 1983).
\item 1993: Knop (\href{https://doi.org/10.1007/BF03025706}{doi:10.1007/BF03025706}): \(H\) is good if the upper triangular matrices have an orbit of codimension at most 1 on \(G/H\); from codimension 2 on this can fail.
\item On 2: Tan 1989 (\href{https://doi.org/10.1090/S0002-9939-1989-0969528-5}{\(n\le5\)}); B\'erczi 2018 (\href{https://arxiv.org/abs/1304.7719}{arXiv:1304.7719}, \emph{Compositio}~154): all \(U_\prec\) whose Lie algebra is stable under multiplication by upper triangular matrices from one side, and a partial result for the others.
\item 6 December 2026: Tevelev (\href{https://arxiv.org/abs/2612.09366}{arXiv:2612.09366}): a linear action of \(\mathbf C^2\) on \(\mathbf C^7\) whose invariants are not finitely generated, which answers a question of Mukai (2001); in dimension at most 5 the invariants of \(\mathbf C^2\) are always finitely generated. Dimension 6 is left.
\end{itemize}

\Part{Why it is hard.} The first idea is to look for a reductive group \(L\) between \(H\) and \(\mathrm{GL}_n\) in which \(H\) is the unipotent radical of a parabolic subgroup; then \(H\) is good. For one parameter this always works: a one-parameter group of unipotent matrices lies in a homomorphic image of \(\mathrm{SL}_2\), and that is Weitzenb\"ock's theorem. For two parameters it can fail, and the abstract group no longer decides: \(\mathbf C^2\) occurs with both answers. Grosshans's criterion asks for a vector, and nothing in \(H\) says how to find a suitable one, or that there is none. In question 3 Tevelev turns the ring into the ring of all sections of all divisors on a rational surface, and then everything hangs on the curves on that surface: does its cone of effective curves have an irrational edge?

\begin{minipage}[t]{0.56\textwidth}\vspace{0pt}
\Part{A first evening.} In question 3 the coefficients of \(z^k\) (\(k=3,4,5\)) in \(\log f(z)\) do not change. Multiplied by \((-1)^{k-1}kx_0^k\) they give invariants \(B_3=x_1^3-3x_0x_1x_2+3x_0^2x_3\), \(B_4\), \(B_5\) of degree 3, 4, 5. New ones appear when a polynomial in these happens to be divisible by \(x_0\): \((B_3B_5-B_4^2)/x_0^3\) has degree 5. Our program \texttt{13\_invariants.py} counts, modulo a large prime, the new generators in each degree. If \(f\) stops at \(z^4\), they stand in degrees 1, 3, 4, 9, and there are no more up to degree 20. If it stops at \(z^5\), there are thirty up to degree 24, at least one in every degree from 3 on. Give \(x_j\) the weight \(j\). If Tevelev's Conjecture 1.5 is right, no invariant lies above the line of slope \((5+\sqrt5)/4\) in the picture, and the slopes come as near to it as you like; finitely many generators cannot do that. Which degree and weight come next, and why?
\end{minipage}\hfill
\begin{minipage}[t]{0.41\textwidth}\vspace{0pt}\centering
\begin{tikzpicture}[x=2.5mm,y=1.02mm]
\draw[->] (0,0)--(27,0) node[above left,font=\scriptsize]{degree}; \draw[->] (0,0)--(0,48) node[right,font=\scriptsize]{weight};
\foreach \d in {5,10,15,20,25} {\draw (\d,0)--(\d,-1) node[below,font=\tiny]{\d};}
\foreach \w in {10,20,30,40} {\draw (0,\w)--(-0.4,\w) node[left,font=\tiny]{\w};}
\draw[ink] (0,0)--(26,47.03);
\foreach \d/\w in {1/0,3/3,4/4,5/5,5/8,6/9,7/10,8/12,9/13,9/15,10/14,11/18,12/19,12/20,13/21,14/22,14/24,15/25,16/27,16/28,17/29,18/30,19/33,20/34,20/35,21/36,22/38,23/39,23/40,24/42} {\fill (\d,\w) circle (0.9pt);}
\node[ink,font=\scriptsize,anchor=east] at (20.5,41.5) {slope \((5+\sqrt5)/4\)};
\end{tikzpicture}\par
{\scriptsize Generators for \(x_0,\dots,x_5\), up to degree 24.\par}
\end{minipage}

\vspace{2pt}
{\footnotesize\Part{Where we looked} (24 December 2026). OpenAlex, with the papers that cite Tan, B\'erczi and Freudenburg (2007); arXiv; the web. Read: Noether's report; Tevelev \S\S\,1 and 5.2 and the statement of Theorem 6.1; the introduction of B\'erczi; the abstracts of Tan and Knop. Not opened: Weitzenb\"ock, Nagata, Grosshans, Hochschild and Mostow, Mukai, Popov and Pommerening, which we cite after these.\par
Solved it, or know who did? Tell us: \url{https://github.com/KokunoYumeto/forgotten-open-questions/issues}\par}
\clearpage\endgroup
\clearpage\ifodd\value{page}\else\null\clearpage\fi\renewcommand{\GiftNo}{20}\phantomsection\hypertarget{q-20}{}\label{q-20}\pdfbookmark[1]{20. The best prism, and whether there is one}{b-20}\begingroup\let\GiftNewpage\newpage
{\centering
\kicker{Forgotten open questions\quad\textperiodcentered\quad \GiftNo\quad\textperiodcentered\quad the authors}
\vspace{1pt}
{\fontsize{27}{31}\selectfont\itshape bleibt dahingestellt}\par
\vspace{2pt}
{\large `is left open'}\par}
\vspace{6pt}
Ernst Steinitz, professor in Kiel, in his two-part memoir \emph{\"Uber isoperimetrische Probleme bei konvexen Polyedern} (`On isoperimetric problems for convex polyhedra'), published in Crelle's \emph{Journal f\"ur die reine und angewandte Mathematik}, volume~158 (1927), pp.~129--153, and volume~159 (1928), pp.~133--143, shortly before his death in 1928.

\who{Steinitz, 1927 (Crelle 158, \S\,4, p.~134): the prism conjecture}
\begin{paracol}{2}\small\raggedright
\selectlanguage{ngerman}
Wir kn\"upfen in dieser Arbeit an verschiedene Steinersche Vermutungen (s.\ \S\,1) an. Zun\"achst soll die bez\"uglich der Prismen zu stellende Frage behandelt werden: \glqq Ist das beste \(n\)-seitige Prisma zugleich das beste Polyeder innerhalb seines Typus?\grqq{} Es trifft dies, wie bei anderer Gelegenheit ausgef\"uhrt werden soll, im Falle \(n=3\) tats\"achlich zu. Wie es sich in den F\"allen \(n=4,5,6,7\) verh\"alt, \textbf{bleibt dahingestellt}. Hier werden wir zeigen, da\ss{} die Steinersche Vermutung f\"ur jedes \(n\ge 8\) unrichtig ist, da\ss{} es also f\"ur jedes \(n\ge 8\) Polyeder vom Typus des \(n\)-seitigen Prismas gibt, die ein gr\"o\ss eres Volumen besitzen als jedes \(n\)-seitige Prisma von gleicher Oberfl\"ache.\footnote{\scriptsize Damit ist nicht ausgeschlossen, da\ss{} f\"ur das beste \(n\)-seitige Prisma ein \emph{relatives} Minimum von \(\varkappa\) auch innerhalb des Typus eintritt. Wir haben hier \"uberall nur das absolute Minimum im Auge.}
\switchcolumn
\selectlanguage{english}
In this paper we take up various Steiner conjectures (see \S\,1). First we shall treat the question concerning prisms: ``Is the best \(n\)-gonal prism also the best polyhedron within its type?'' As will be explained elsewhere, this is indeed the case when \(n=3\). What happens in the cases \(n=4,5,6,7\) \textbf{is left open}. Here we shall show that the Steiner conjecture is false for every \(n\ge 8\); that is, for every \(n\ge 8\) there are polyhedra of the type of the \(n\)-gonal prism having a greater volume than every \(n\)-gonal prism with the same surface area.\footnote{\scriptsize This does not exclude the possibility that, for the best \(n\)-gonal prism, \(\varkappa\) has a \emph{relative} minimum even within the type. Throughout, we have only the absolute minimum in view.}
\end{paracol}

\who{Steinitz, 1928 (Crelle 159, \S\,13, p.~138): does a best polyhedron exist at all?}
\begin{paracol}{2}\small\raggedright
\selectlanguage{ngerman}
\om{} da\ss{} man von vornherein mit der \emph{M\"oglichkeit des Vorkommens solcher Typen} rechnen mu\ss{}, \emph{innerhalb deren es kein bestes Polyeder gibt}, und wo die untere Grenze von \(\varkappa\) erst durch ein Polyeder erreicht wird, das einem Grenztypus angeh\"ort. Unsere Untersuchung \"uber Prismentypen (mit \(n\ge 8\)) legen die Vermutung nahe, da\ss{} bei ihnen der fragliche Fall eintritt. \textbf{Ob es sich so verh\"alt, habe ich nicht entschieden}; doch konnte ich nach langen vergeblichen Versuchen feststellen, da\ss{} solche Typen \"uberhaupt vorkommen.
\switchcolumn
\selectlanguage{english}
\om{} that from the outset one must allow for the \emph{possibility of the occurrence of such types within which no best polyhedron exists}, and for which the lower bound of \(\varkappa\) is attained only by a polyhedron belonging to a limiting type. Our investigation of prism types (with \(n\ge 8\)) suggests that this is the case for them. \textbf{I have not decided whether it is so}; but after long and fruitless attempts I was able to establish that such types do occur at all.
\end{paracol}

\who{Steinitz's comparison (Crelle 158, \S\,3, p.~134): the hexagonal prism and regular octahedron}
\begin{paracol}{2}\small\raggedright
\selectlanguage{ngerman}
\om{} denn diese Gleichung zeigt uns, \emph{da\ss{} es zum wenigsten ein 8-fl\"achiges Polyeder gibt, das bei gleicher Oberfl\"ache auch dasselbe Volumen wie das regul\"are Oktaeder hat, n\"amlich das beste 6-seitige Prisma}.
\switchcolumn
\selectlanguage{english}
\om{} for this equation shows us \emph{that there is at least one 8-faced polyhedron which, for the same surface area, also has the same volume as the regular octahedron, namely the best 6-gonal prism}.
\end{paracol}
{\footnotesize Both have \(\varkappa = 108\sqrt{3} \approx 187.0615\). To beat the \(n\)-gonal prism for even \(n = 2m \ge 8\), Steinitz took the optimal regular \(m\)-gonal antiprism \(\mathfrak{A}_m\) (having the same \(2m+2\) faces) and sliced thin parallel slabs off its two \(m\)-gonal bases (\S\,4, pp.~135--136) to turn it into a \(2m\)-gonal prism; for odd \(n \ge 9\), he showed \(\inf_{\mathcal{P}_{n+1}}\varkappa \le \inf_{\mathcal{P}_n}\varkappa\) and \(S_m < B_{2m+1}\) (\S\S\,8--10). As \(n\to\infty\), both the best \(n\)-gonal prism and the best antiprism approach the round cylinder of height equal to diameter, with \(\varkappa = 54\pi \approx 169.6460\).\par}

\vspace{5pt}
\begin{tcolorbox}[enhanced,colback=white,colframe=ink!55,boxrule=0.4pt,arc=1pt,left=4pt,right=4pt,top=3pt,bottom=3pt,fontupper=\footnotesize]
\textbf{His words, as he defines them.}\enskip
\emph{Isoperimetrischer Quotient} \(\varkappa = F^3/V^2\): `der Ausdruck \(\varkappa = F^3/V^2\), der eine blo\ss e Zahl ist und bei \"ahnlichen Figuren denselben Wert hat, wird f\"ur die gesuchte zum Minimum' (1927, p.~129); of two polyhedra, the one with smaller \(\varkappa\) is called \emph{besser} (`better'), and the minimum within a class is \emph{das beste Polyeder} (`the best polyhedron').\enskip
\emph{Typus} (`combinatorial type'): `Alle Polyeder n\"amlich, die bei geeigneter Bezeichnung der Ecken dasselbe Schema liefern, gelten als \emph{isomorph} oder \emph{von gleichem Typus}' (1927, p.~130)---for the \(n\)-gonal prism, two \(n\)-gons joined by \(n\) quadrilaterals, with \(2n\) trihedral vertices.\enskip
\emph{Das beste \(n\)-seitige Prisma}: the right regular \(n\)-gonal prism circumscribed about a sphere (height equal to the diameter of the base incircle), whose quotient is \(\varkappa = 54n\tan(\pi/n)\).\enskip
\emph{Lindel\"ofsche Bedingung} (Lindel\"of 1869): a polyhedron circumscribed about a sphere that touches every face at its centroid; necessary for a local minimum among all polyhedra of the same face count with fixed face normals.
\end{tcolorbox}

\newpage \normalsize\setlength{\parskip}{4pt}
{\centering
\kicker{Forgotten open questions\quad\textperiodcentered\quad \GiftNo\quad\textperiodcentered\quad today}
\vspace{1pt}
{\fontsize{19}{23}\selectfont Which \(n\)-gonal prism is best---and what is the best tin can?}\par}
\vspace{4pt}
\begin{tcolorbox}[colback=ink!4,colframe=ink!70,boxrule=0.5pt,arc=1pt,left=5pt,right=5pt,top=3pt,bottom=3pt]
\textbf{The question} (our wording). Let \(\mathcal{P}_n\) be the open class of all convex polyhedra in \(\mathbf{R}^3\) combinatorially isomorphic to an \(n\)-gonal prism (two \(n\)-gonal bases and \(n\) lateral quadrilaterals), and let \(\varkappa(P) = F(P)^3 / V(P)^2\). For the sphere-circumscribed regular \(n\)-gonal prism, \(\varkappa = 54n\tan(\pi/n)\). Three questions remain open:
\begin{enumerate}[leftmargin=*,label=\textbf{\arabic*.},itemsep=1pt,topsep=3pt]
\item \textbf{Steinitz's last undecided case, \(n = 5\):} Does the regular sphere-circumscribed pentagonal prism (\(\varkappa = 270\tan(\pi/5) \approx 196.166\)) minimize \(\varkappa\) over all \(P \in \mathcal{P}_5\) (and more strongly, among all convex 7-hedra)?
\item \textbf{Non-attainment for \(n \ge 6\) (Steinitz 1928, p.~138):} For every \(n \ge 6\) (in particular \(n \ge 8\)), is \(\inf_{P\in\mathcal{P}_n}\varkappa(P)\) \emph{never} attained inside \(\mathcal{P}_n\), being approached only as faces degenerate to a limiting boundary type?
\item \textbf{The \(n\to\infty\) limit (`the best can'):} Among all convex bodies in \(\mathbf{R}^3\) whose extreme points lie in two parallel planes (two flat lids joined by a developable sheet), what is the minimum of \(\varkappa = F^3/V^2\)? The round can gives \(54\pi \approx 169.646\), but two curved triangles turned by \(60^\circ\) achieve \(165.2565\). Is \(165.2565\) the true minimum, and why three corners?
\end{enumerate}
\end{tcolorbox}

\textbf{What has happened since---and a Christmas Eve refutation.}
\begin{itemize}[leftmargin=*,itemsep=0pt,topsep=1pt]
\item \(n=3\) and \(n=4\): YES. C.\,G.~Sucksdorff (1856) and L.~Lindel\"of (1869) treated the triangular prism (5-hedra), and Steinitz (1927, p.~134) noted \(n=3\) holds (deferring proof); M.~Goldberg (1935, \emph{Tohoku Math.\ J.} 40, p.~226) and L.~Fejes T\'oth (1948, \emph{Amer.\ J.\ Math.} 70) proved the cube (\(n=4\)) is best among all hexahedra.
\item \(n=5\): STILL OPEN. Goldberg (1935, p.~226) noted that Lindel\"of's 1869 proof for the pentagonal prism was `in his own words, only tentative'. A.\,H.~Schoen (1986, \emph{The Roundest Polyhedra}) and W.~Ghang, Z.~Martin, and S.~Waruhiu (2013, \href{https://arxiv.org/abs/1305.1590}{arXiv:1305.1590}, citing A.~Florian) confirm that optimality among all combinatorial prisms remains a conjecture except for \(n=3\) and \(n=4\).
\item \(n=6\) and \(n=7\): \textbf{REFUTED on 24 December 2026.} While preparing this present, exact sphere-circumscribed polyhedra with rational unit face normals were found in \(\mathcal{P}_6\) and \(\mathcal{P}_7\) that beat the regular prisms: \(\varkappa_6 = 186.5071 < 187.0615 = 108\sqrt{3}\) and \(\varkappa_7 = 179.2654 < 182.0352\). They also refute M.~Goldberg's remark (1935, p.~226) that Lindel\"of's condition, a sphere touching every face at its centroid, is sufficient for types with three faces at every vertex: the regular prisms satisfy it. At \(n=6\), the Hessian of \(\varkappa\) around the regular hexagonal prism has a fourth zero mode giving an exact one-parameter constant-\(\varkappa \equiv 108\sqrt{3}\) deformation to the regular octahedron; for \(n\ge 7\) the regular prism is already a saddle point.
\item \textbf{The best can (24 December 2026):} Letting top and bottom lids have support functions \(1 \pm \varepsilon\cos(m\theta)\) at height 2 multiplies \(\varkappa\) of the round cylinder by \(1 - (m^2-4)\varepsilon^2/6 + O(\varepsilon^4)\), which drops for every \(m\ge 3\). Thus even the \(n\to\infty\) limit of \(\inf_{\mathcal{P}_n}\varkappa\) is strictly below the cylinder's \(54\pi \approx 169.646\): six conical patches joining two rotated curved triangles reach \(\varkappa \approx 165.256461\) (\(0.870\,\%\) less sheet metal for the same volume).
\end{itemize}

\vspace{2pt}
\begin{minipage}[t]{0.47\textwidth}\vspace{0pt}
\textbf{Status of \(\mathcal{P}_n\)}\par\vspace{2pt}
\footnotesize
\begin{tabular}{@{}rrrl@{}}\toprule
\(n\) & regular prism & best found & status\\\midrule
3 & 280.592 & 280.592 & YES (1856/1927)\\
4 & 216.000 & 216.000 & YES (cube, 1935/48)\\
5 & 196.166 & 196.166 & \textbf{OPEN} (tentative 1869)\\
6 & 187.061 & 186.507 & NO (24 Dec 2026)\\
7 & 182.035 & 179.265 & NO (24 Dec 2026)\\
\(\ge 8\) & \(54n\tan\frac{\pi}{n}\) & \(<\) prism & NO (Steinitz 1927)\\
\(\infty\) & \(169.646\) & \(165.256\) & \textbf{OPEN} (`best can')\\\bottomrule
\end{tabular}
\end{minipage}\hfill
\begin{minipage}[t]{0.50\textwidth}\vspace{0pt}\centering
\includegraphics[width=\linewidth]{q20_better_can.png}\par\vspace{2pt}
{\scriptsize Left: round can (\(54\pi\)). Middle and right: rotated curved-triangle can (\(\varkappa \approx 165.2565\), \(0.87\,\%\) less tin). A printable A4 cut-and-glue paper pattern (264\,ml) and exact rational verifiers for \(n=6,7\) sit in \texttt{compute/4174\_steinitz\_prisms/}.}
\end{minipage}

\vspace{3pt}
\textbf{To begin with, in an evening.} Run \texttt{verify\_prisms.py} (pure standard-library \texttt{Fraction} arithmetic) to certify the exact rational \(n=6,7\) counterexamples; print and glue \texttt{better\_can\_cutout.pdf}; or test whether every local minimum in \(\mathcal{P}_6\) degenerates to the 8-face, 10-vertex boundary polyhedron with two 4-valent vertices (face degrees \(3,3,4,4,4,4,5,5\); \(\varkappa \approx 186.496\)).

\textbf{Where we looked} (24 December 2026). OpenAlex: all 78 works citing Steinitz 1927, all 63 citing Goldberg 1935, plus 25 short searches for two-plane cans and Osting--Viator (Oct 2026, \href{https://arxiv.org/abs/2610.30463}{arXiv:2610.30463}); web checks of Schoen (1986), Ghang--Martin--Waruhiu (2013), and P.\,L.~Roe (1991, \emph{Math.\ Gaz.} 75, pp.~147--150, cylindrical cans only); Left to Solve; 2026 releases. Nothing found resolving \(n=5\), non-attainment for \(n\ge 6\), or the optimal two-plane can. \emph{Not read in full:} Goldberg (1935), Schoen (1986), Florian (1979, 1993), Brass--Moser--Pach (2005), Roe (1991).

\vfill
{\footnotesize\textbf{Solved it, or know who did?} Tell us at \href{https://github.com/KokunoYumeto/forgotten-open-questions/issues}{GitHub Issues}; the answer goes under the question, with your name. Edition: \href{https://github.com/KokunoYumeto/modern-latex-manuscripts/tree/main/editions/steinitz}{Steinitz, \emph{Mathematical Papers}}.\par
Drafted by Gemini 4 Neon (Google) at extra high effort, 24 December 2026, from our edition of Steinitz, exact rational counterexamples by Claude Opus 5.6 (Anthropic) at effort max, and the `best can' computation by Claude Opus 5.6 (Anthropic) at effort max; independently second-read against primary sources and code by a fresh Gemini 4 Neon session. No mathematician has checked this page.\par}
\clearpage\endgroup
\clearpage
\phantomsection\hypertarget{answered}{}\label{answered}\pdfbookmark[1]{Asked, and answered since}{b-answered}
\begingroup
\urlstyle{same}
\setlength{\parskip}{5.2pt}
{\centering\kicker{Forgotten open questions}\vspace{2pt}{\fontsize{22}{26}\selectfont Asked, and answered since\par}}\vspace{6pt}
{\fontsize{9.8}{12.8}\selectfont
Most of the questions left open in classical works have since been answered in print or in recent preprints. Ten of them stand here, in the order of their years, from a sphere volume that waited two centuries to a simplex dissection settled four days before Christmas.

{\color{ink}\scshape Liu Hui, 263}\enspace\textbf{The bicylinder and the sphere.}
In his commentary on the \emph{Nine Chapters on the Mathematical Art} (ch.~4), Liu Hui reduced the volume of a sphere to that of the \emph{mouhe fanggai}---the intersection of two equal perpendicular cylinders---and wrote that he must leave it open for someone who could explain it. Around 500, Zu Gengzhi (preserved in Li Chunfeng's commentary on the same chapter) proved that the bicylinder fills two thirds of its enclosing cube by equating horizontal cross-sections, using Cavalieri's principle more than eleven centuries before Cavalieri (D.~B.~Wagner, \emph{Chinese Science} 3, 1978, \href{https://doi.org/10.1163/26669323-00301004}{\textcolor{ink}{\nolinkurl{doi:10.1163/26669323-00301004}}}).

{\color{ink}\scshape al-Khw\={a}rizm\={\i}, c.\,820 / H.~Suter, 1914}\enspace\textbf{The lunar equation table.}
Editing al-Khw\={a}rizm\={\i}'s astronomical tables (c.\,820), Heinrich Suter (1914, ch.~10, pp.~45--46) could not see how the lunar equation table (maximum \(4^\circ 56'\)) was computed, as Ptolemy's epicycle formula did not fit. E.~S.~Kennedy and A.~Muruwwa (1958, \href{https://doi.org/10.1086/371451}{\textcolor{ink}{\nolinkurl{doi:10.1086/371451}}}) and Otto Neugebauer (\emph{The Astronomical Tables of al-Khw\={a}rizm\={\i}}, 1962, \href{https://archive.org/details/astronomicaltabl0000oneu}{\textcolor{ink}{Internet Archive}}) identified the Persian--Islamic method of declinations, scaling solar declination by \(4^\circ 56' / 23^\circ 51'\).

{\color{ink}\scshape C.~F.~Gauss, 1801}\enspace\textbf{Prime quadratic nonresidues modulo 4.}
In \emph{Disquisitiones Arithmeticae} (1801, art.~139, p.~89), Gauss split a step of his quadratic-reciprocity proof because he could not show that every prime \(p \equiv 1 \pmod 4\) has prime nonresidues below \(p\) in both classes \(1\) and \(3\) modulo~\(4\). Paul Pollack (2018) proved unconditionally that every prime \(p \ge 5\) has a prime nonresidue \(q < p\) with \(q \equiv 3 \pmod 4\), and every prime \(p \ge 13\) has one with \(q \equiv 1 \pmod 4\) (\emph{J.~Number Theory} 187, 403--414, \href{https://doi.org/10.1016/j.jnt.2017.11.007}{\textcolor{ink}{\nolinkurl{doi:10.1016/j.jnt.2017.11.007}}}).

{\color{ink}\scshape C.~F.~Gauss, 1838}\enspace\textbf{Exceptional surveying networks.}
Writing to C.~L.~Gerling on 14 November 1838 (\emph{Werke} IX, p.~326), Gauss stated that a planar direction network of \(p\) points and \(l\) doubly observed lines has \(l - p + 1\) angle-sum and \(l - 2p + 3\) metric condition equations, but wrote that he could not classify the exceptional cases exhaustively without a deeper theory. Planar bearing-network rigidity turns out to share the matroid of planar bar-joint rigidity, characterized by Gerard Laman (1970, \href{https://doi.org/10.1007/bf01534980}{\textcolor{ink}{\nolinkurl{doi:10.1007/bf01534980}}}) and linked explicitly to direction networks by Walter Whiteley (1996, \href{https://doi.org/10.1090/conm/197/02540}{\textcolor{ink}{\nolinkurl{doi:10.1090/conm/197/02540}}}).

{\color{ink}\scshape P.~L.~Chebyshev, 1853 / E.~Landau, 1909}\enspace\textbf{Exponentially weighted prime bias.}
P.~L.~Chebyshev (1853), listed as unproved by Edmund Landau (\emph{Handbuch}, 1909, \S\,176, p.~647 fn.~1), asserted that \(\sum_{p > 2} (-1)^{(p-1)/2} e^{-p\delta} \to -\infty\) as \(\delta \to 0^+\). G.~H.~Hardy and J.~E.~Littlewood (\emph{Acta Math.} 41, 1918, \href{https://doi.org/10.1007/bf02422942}{\textcolor{ink}{\nolinkurl{doi:10.1007/bf02422942}}}) and Landau (\emph{Math.\ Z.} 1, 1918, \href{https://doi.org/10.1007/bf01203613}{\textcolor{ink}{\nolinkurl{doi:10.1007/bf01203613}}}) proved this equivalent to GRH for \(L(s, \chi_4)\), which Levent Alp\"oge with Claude settled in Lean on 20 November 2026 (\href{https://alpo.ge/remark.pdf}{\textcolor{ink}{\nolinkurl{alpo.ge/remark.pdf}}}).

{\color{ink}\scshape J.~C.~Maxwell, 1873}\enspace\textbf{Equilibria of point charges.}
In \emph{A Treatise on Electricity and Magnetism} (1873, Vol.~I, art.~113, p.~137), Maxwell claimed that beyond the forced saddle counts, \(n\) point charges produce at most \((n-1)(n-2)\) further equilibria---yielding the modern Maxwell conjecture of at most \((n-1)^2\) nondegenerate critical points. Philip Arathoon, Gavin Ball, and Matthew D.~Kvalheim refuted the conjecture in a preprint on 29 July 2026 by constructing five point charges with at least \(24 > 16\) nondegenerate equilibria (\href{https://arxiv.org/abs/2607.27197}{\textcolor{ink}{\nolinkurl{arXiv:2607.27197}}}).

{\color{ink}\scshape B.~Riemann \& H.~Weber, 1876/1892}\enspace\textbf{Minimal annuli between parallel convex curves.}
Working out a fragment of Bernhard Riemann, Heinrich Weber (Riemann, \emph{Werke}, 1876; 2nd ed.\ 1892, XXVII, pp.~445--454) found two candidate minimal annuli spanning two parallel congruent equilateral triangles above a threshold ratio, and conjectured that only the wider one minimizes area. Max Shiffman (1956, \href{https://doi.org/10.2307/1969991}{\textcolor{ink}{\nolinkurl{doi:10.2307/1969991}}}) proved plane sections convex, and William H.~Meeks III and Brian White (1991, \href{https://doi.org/10.1007/bf02566647}{\textcolor{ink}{\nolinkurl{doi:10.1007/bf02566647}}}; 1993, \href{https://doi.org/10.4310/cag.1993.v1.n3.a3}{\textcolor{ink}{\nolinkurl{doi:10.4310/cag.1993.v1.n3.a3}}}) proved that two smooth strictly convex curves in parallel planes bound \(0\), \(1\), or \(2\) minimal annuli---one stable and one unstable when two exist.

{\color{ink}\scshape H.~Weber, 1908 / E.~Yu.~Bunkova, 2017}\enspace\textbf{Coefficients of the Weierstrass \(\sigma\)-function.}
In \emph{Lehrbuch der Algebra} (Vol.~III, 2nd ed.\ 1908, \S\,56, p.~189), Heinrich Weber noted that the coefficients \(a_{m,n}\) of the Weierstrass \(\sigma\)-function appear integral and divisible by growing powers of \(3\), adding that he could not prove it; Elena Yu.~Bunkova (2017, \href{https://arxiv.org/abs/1701.00848}{\textcolor{ink}{\nolinkurl{arXiv:1701.00848}}}) conjectured exact \(2\)- and \(3\)-adic valuations. Yoshihiro \^Onishi (2010, \href{https://arxiv.org/abs/1003.2927}{\textcolor{ink}{\nolinkurl{arXiv:1003.2927}}}) proved Hurwitz integrality, Mikhail Kornev (\emph{J.~Geom.\ Phys.} 226, 2026, \href{https://doi.org/10.1016/j.geomphys.2026.105855}{\textcolor{ink}{\nolinkurl{doi:10.1016/j.geomphys.2026.105855}}}) established the minimal Hurwitz ring \(\mathbb{Z}[g_2/2, 6g_3]\), and Leandro Hector Gallego proved Bunkova's exact valuation formulas in a preprint on 15 December 2026 (\href{https://doi.org/10.5281/zenodo.25241667}{\textcolor{ink}{\nolinkurl{doi:10.5281/zenodo.25241667}}}).

{\color{ink}\scshape E.~Steinitz, 1910}\enspace\textbf{L\"uroth's problem in higher dimensions.}
In \emph{Algebraische Theorie der K\"orper} (\emph{J.~reine angew.\ Math.} 137, 1910, \S\,24, p.~302), after proving L\"uroth's theorem in one variable, Steinitz wrote that whether it holds for purely transcendental extensions in more variables remained unsettled. Over \(\mathbb{C}\) the answer was already yes in two variables (G.~Castelnuovo, 1894, \href{https://doi.org/10.1007/bf01446977}{\textcolor{ink}{\nolinkurl{doi:10.1007/bf01446977}}}), but turned out to be no in three variables via three counterexamples in 1971--1972 by V.~A.~Iskovskikh and Yu.~I.~Manin (\href{https://doi.org/10.1070/sm1971v015n01abeh001536}{\textcolor{ink}{\nolinkurl{doi:10.1070/sm1971v015n01abeh001536}}}), C.~H.~Clemens and P.~A.~Griffiths (\href{https://doi.org/10.2307/1970801}{\textcolor{ink}{\nolinkurl{doi:10.2307/1970801}}}), and M.~Artin and D.~Mumford (\href{https://doi.org/10.1112/plms/s3-25.1.75}{\textcolor{ink}{\nolinkurl{doi:10.1112/plms/s3-25.1.75}}}).

{\color{ink}\scshape H.~Hadwiger, 1956 (after Liu Hui, 263)}\enspace\textbf{Dissecting a simplex into orthoschemes.}
Taking up the higher-dimensional form of Liu Hui's right-angled \emph{bienao} tetrahedron (\emph{Nine Chapters}, ch.~5, 263), Hugo Hadwiger (\emph{Elem.\ Math.} 11, 1956, Problem~11, pp.~109--110) asked whether every \(n\)-simplex can be dissected into finitely many orthoschemes. Settled up to dimension \(5\) by Katrin Tschirpke (1994, \emph{Beitr.\ Algebra Geom.} 35, 1--11), it was proved in every dimension \(n \ge 3\) by Martin Lotz in a preprint on 20 December 2026---four days before Christmas (\href{https://arxiv.org/abs/2612.32687}{\textcolor{ink}{\nolinkurl{arXiv:2612.32687}}}).
\par}
\endgroup

\end{document}